\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=2.7cm]{geometry}
\usepackage{tikz}
\usepackage{array}
\usepackage{hyperref}
\usetikzlibrary{arrows.meta,patterns,calc}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\numberwithin{figure}{section}
\numberwithin{table}{section}
\allowdisplaybreaks[1]

\newcommand{\R}{\mathbb{R}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cE}{\mathbf{e}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cN}{\mathcal{N}}

\newcommand{\cT}{\mathcal{T}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\sg}{\mathsf{g}}
\newcommand{\sT}{\mathsf{T}}
\newcommand{\sP}{\mathsf{P}}
\newcommand{\gM}{g_{\mathrm{Min}}}
\newcommand{\bg}{\bar g}
\newcommand{\bth}{\bar\theta}
\newcommand{\bphi}{\bar\varphi}
\newcommand{\bw}{\bar w}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\grad}{\operatorname{grad}}
\newcommand{\dive}{\operatorname{div}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Sym}{\mathrm{S}^2}
\newcommand{\ret}{\mathrm{ret}}
\newcommand{\adv}{\mathrm{adv}}
\newcommand{\E}{\mathcal{E}}
\newcommand{\D}{\mathcal{D}}
\newcommand{\Lret}{L^{\ret}}
\newcommand{\Ladv}{L^{\adv}}
\newcommand{\inte}{\operatorname{int}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\Ehor}{E}

\begin{document}

\title[Lorentzian Calder\'on problem]{The Lorentzian Calder\'on problem}

\author[M. Lassas]{Matti Lassas}
\address{Matti Lassas, Department of Mathematics and Statistics, University of Helsinki, P.O. Box 68 (Pietari Kalmin katu 5), FI-00014 University of Helsinki, Finland}
\email{matti.lassas@helsinki.fi}

\author[L. Oksanen]{Lauri Oksanen}
\address{Lauri Oksanen, Department of Mathematics and Statistics, University of Helsinki, P.O. Box 68 (Pietari Kalmin katu 5), FI-00014 University of Helsinki, Finland}
\email{lauri.oksanen@helsinki.fi}

\author[M. Salo]{Mikko Salo}
\address{Mikko Salo, Department of Mathematics and Statistics, University of Jyv\"askyl\"a, P.O. Box 35, 40014 Jyv\"askyl\"a, Finland}
\email{mikko.j.salo@jyu.fi}

\date{25 November 2026}


\begin{abstract}
{ 
We prove uniqueness for Calder\'{o}n's inverse problem on Lorentzian manifolds. 
More precisely, if two globally hyperbolic Lorentzian metrics agree with the Minkowski metric outside a compact set and have the same exterior measurements for waves, we prove that the metrics are equal up to a diffeomorphism that is the identity in the exterior. A similar result was proved in \cite{ORS26} if one of the metrics was close to Minkowski. More generally, we prove that the Minkowski exterior condition can be replaced by another geometric condition when recovering a metric or a potential. We also give counterexamples showing that some geometric condition is needed. The proof is based on a layer stripping approach, where the local uniqueness step is provided by a localized version of the weighted $L^2$ estimates for plane waves in \cite{ORS26}. The localization is made possible by a geometric reduction adapted from \cite{KLU18}.}
\end{abstract}

\maketitle

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The problem}
Let $\Box_g$ be the wave operator of a Lorentzian metric $g$. The Lorentzian Calder\'on problem asks whether measurements of
the solutions of $\Box_gu=0$ on the boundary, or in the exterior, of a region determine $g$ in the region up to a
diffeomorphism. For metrics which are independent of time or real-analytic in time the problem is solved by the Boundary
Control method \cite{Bel88,BK92,KKL01,Esk07}, which uses the unique continuation theorem of Tataru \cite{Tat95}. For
metrics depending smoothly on time, unique continuation across timelike hypersurfaces can fail \cite{Ali83}. {  However, partial results for smooth metrics have recently begun to appear. A version of the Boundary Control method valid under Lorentzian curvature conditions was implemented in \cite{AFO22, AFO25}.} Oksanen, Rakesh
and Salo proved rigidity when one of the two metrics is the Minkowski metric \cite{ORS26b}, uniqueness when one of the two
metrics is $C^2$-close to the Minkowski metric \cite[Theorem~1.2]{ORS26}, and uniqueness from finitely many families of
distorted plane waves when one metric satisfies a directional simplicity condition, a global eikonal coordinate condition
and a spanning condition \cite[Theorem~1.4]{ORS26}. Reconstruction of the conformal type of a Lorentzian metric from the source-to-solution map for a nonlinear wave equation has been considered in \cite{KLU18,Las18}.
We point out that nonlinearity of the equation gives a much richer data set for the inverse problem
for the nonlinear wave equation than for the corresponding linear wave equation, and thus inverse 
problems for nonlinear wave equations are surprisingly easier to solve than the corresponding 
problems for linear equations.

We consider two globally hyperbolic metrics which coincide outside a compact set $W$ of the space-time. The data are the
restrictions to $M\setminus W$ of the solutions of the wave equation near $W$. We prove uniqueness without smallness or
simplicity assumptions (Theorem~\ref{thm:main}), derive the corresponding statement for the Cauchy data sets of
\cite{ORS26} (Corollary~\ref{cor:ORS}), and determine a potential on a known background (Theorem~\ref{thm:pot}). The proofs
are outlined in Section~\ref{sec:idea}.

\subsection{Setting, data and assumptions}\label{ssec:setting}
All Lorentzian metrics in this paper have the signature $(-,+,+,\dots,+)$: a vector $v\ne0$ is timelike, null or
spacelike according as $g(v,v)<0$, $g(v,v)=0$ or $g(v,v)>0$, and the Minkowski metric is $\gM=-dt^2+|dx|^2$. The wave
operator of a Lorentzian metric $g$ is
\[
\Box_g u=-|\det g|^{-1/2}\,\partial_j\bigl(|\det g|^{1/2}g^{jk}\,\partial_k u\bigr),
\]
so that $\Box_{\gM}=\partial_t^2-\Delta_x$. Curvature is normalised so that the unit sphere $\mathbb S^n$ has scalar curvature
$n(n-1)$.
A time-oriented Lorentzian manifold is \emph{globally hyperbolic} if it satisfies the strong causality condition and
all sets $J^+(p)\cap J^-(q)$ are compact \cite[p.~411]{ONeill}, \cite[Definition~1.3.8]{BGP}; see Section~\ref{ssec:conv} for the notation.

\begin{itemize}
\item[\textup{(S)}] \emph{Setting.} $M$ is a connected smooth manifold without boundary of dimension $1+n$, $n\ge1$. The set
$W\subset M$ is compact and $O=M\setminus W$ is the \emph{exterior}. $g$ and $g'$ are smooth time-oriented Lorentzian metrics
on $M$ such that $(M,g)$ and $(M,g')$ are globally hyperbolic, $g=g'$ on $O$, and the time orientations of $g$ and $g'$
coincide on $O$.
\item[\textup{(D)}] \emph{Equal exterior data.} $C_g(O)=C_{g'}(O)$, where the \emph{exterior solution set} of a metric $g$ is
\[
C_g(O)=\bigl\{u|_O:\ u\in C^\infty(M),\ \Box_gu=0\ \text{in a neighbourhood of }W\bigr\}.
\]
\end{itemize}
We note that uniqueness in the inverse problem may fail if $W$ is noncompact, see Example \ref{ex:invisible-pocket} for a counterexample.

By Proposition~\ref{prop:data}, \textup{(D)} is equivalent to the equality of the source-to-solution maps
$f\mapsto(G^\ret_gf)|_O$ and $f\mapsto(G^\ret_{g'}f)|_O$, $f\in C_c^\infty(O)$, where $G^\ret_g$ is the retarded Green operator of
$\Box_g$. 

The geometric assumption concerns only the exterior, where the metric is known.

\begin{definition}\label{def:shadow}
Let $(M,\sg)$ be a time-oriented Lorentzian manifold, $W\subset M$ compact and $O=M\setminus W$. A curve
$c\colon[0,T)\to M$, $0<T\le\infty$, is \emph{future-inextendible} if it is future-directed causal and $c(t)$ has no
limit in $M$ as $t\to T$. Let $O_+$ be the set of all $x\in O$ for which there is a future-inextendible timelike curve
$c\colon[0,T)\to O$ with $c(0)=x$, and let
\[
S_+=O\setminus O_+,\qquad W_+=W\cup S_+=M\setminus O_+ .
\]
Thus $S_+$, the \emph{future-trapped part of the exterior}, consists of the exterior points from which every
future-inextendible timelike curve meets $W$. The sets $O_-$, $S_-$ and $W_-$ are defined in the same way with
past-inextendible past-directed timelike curves.
\end{definition}

The sets $O_\pm$, $S_\pm$ depend only on $M$, $W$ and on the metric and its time orientation on $O$; in the setting
\textup{(S)} they are the same for $g$ and $g'$. Inextendibility refers to $M$ and not to $O$: a timelike curve
in $O$ which converges to a point of $W$ is not future-inextendible. With inextendibility understood within $O$,
Lemma~\ref{lem:reach}(a) is false (Example~\ref{ex:ambient}). If $W=\emptyset$, then $O=M$ and $g=g'$.

We consider the following assumptions:
\begin{itemize}
\item[\textup{(E)}] \emph{No future-trapped exterior points:} $S_+=\emptyset$, that is, every $x\in O$ is the initial point of
a future-inextendible timelike curve contained in $O$; see Figure~\ref{fig:condition-E-curves}, 
\end{itemize}
and the weaker assumption
\begin{itemize}
\item[\textup{(H)}] \emph{One of the two trapped parts of the exterior is bounded:} $S_+$ is relatively compact in $M$, or
$S_-$ is relatively compact in $M$.
\end{itemize}

Observe that the condition \textup{(E)} implies \textup{(H)}. We have $S_+\subset J^-(W)$ and $S_-\subset J^+(W)$, and \textup{(H)} can be checked on
a single Cauchy hypersurface (Lemma~\ref{lem:hull}). It holds if $M=\R^{1+n}$ and $g=g'=\gM$ on $O$
(Section~\ref{ssec:proofMink}), {  or more generally if $g = g' = -dt^2 + g_0(t,x)$ on $O$ where $g_0(t,\,\cdot\,)$ is a Riemannian metric depending smoothly on $t$ and satisfying an upper bound for large negative times (Lemma \ref{lem:product})}. It fails if $W$ contains a Cauchy hypersurface; see Section~\ref{ssec:examplesH} for examples. Theorem \ref{thm:main} is stated in terms of \textup{(H)}, but its proof reduces to a situation where \textup{(E)} holds.

\begin{remark}
Condition \textup{(E)} requires that, for every exterior point
$p\in O=M\setminus W$, there exists at least one future-directed
timelike curve starting at $p$ which 
is
future-inextendible in the ambient manifold $M$ and does not intersect the unknown part $W$ of the space time.
Other future-directed timelike curves from the same point may
intersect $W$; see Figure~\ref{fig:condition-E-curves}. Roughly speaking, an observer starting at a point $p$ in the known part $O$
of the space-time can choose a path that avoids the unknown part $W$ of the space-time.
\end{remark}

\begin{figure}[htbp]
\centering
\includegraphics[width=0.85\textwidth]
  {condition_E_2_choice_of_curve.pdf}
\caption{%
Illustration of condition \textup{(E)} in
$(M,-dt^2+dx^2)$ with $M = \mathbb R^{1+1}$, with the compact causal diamond
\[
W=\{(t,x): |t|+|x|\leq 1\}.
\]
Time increases upwards. From the exterior point $p$, the solid
timelike curve $\gamma$ remains in $O=M\setminus W$, whereas
the dashed timelike curve $\eta$ intersects $W$.
The upper arrows indicate continuation to $t\to+\infty$,
so both curves are future-inextendible in $M$.
Condition \textup{(E)} requires the existence of a curve of
the type $\gamma$ from every point of $O$; curves of the
type $\eta$ are also allowed.%
}
\label{fig:condition-E-curves}
\end{figure}

\subsection{Main results}

\begin{theorem}[Determination of the metric]\label{thm:main}
Let $n\ge2$ and assume \textup{(S)}, \textup{(D)} and \textup{(H)}. Then there is a diffeomorphism $\Psi\colon M\to M$ such that
\[
\Psi^*g'=g\qquad\text{and}\qquad \Psi=\id\ \text{ on }O .
\]
Moreover, $\Psi$ preserves the time orientation, $\Psi(W)=W$, and $v=v'\circ\Psi$ for all $v,v'\in C^\infty(M)$ with
$\Box_gv=0$, $\Box_{g'}v'=0$ on $M$ and $v=v'$ on $O$.
\end{theorem}

Conversely, if $\Psi$ is a diffeomorphism of $M$ with $\Psi=\id$ on $O$, then $C_{\Psi^*g'}(O)=C_{g'}(O)$, so the
conclusion cannot be improved. For $n=1$ the wave operator is conformally covariant,
which implies that the statement of Theorem \ref{thm:main} fails. See Example \ref{ex: 2D} below.

\begin{corollary}[Minkowski exterior]\label{cor:Mink}
Let $n\ge2$ and let $g,g'$ be smooth globally hyperbolic Lorentzian metrics on $\R^{1+n}$ which are equal to the Minkowski
metric $\gM=-dt^2+|dx|^2$ outside a compact set $W$ and are time-oriented so that $\partial_t$ is future-directed on
$O=\R^{1+n}\setminus W$. If $C_g(O)=C_{g'}(O)$, then $g=\Psi^*g'$ for a diffeomorphism $\Psi$ of $\R^{1+n}$ with $\Psi=\id$ on
$O$.
\end{corollary}

\begin{corollary}[Cauchy data sets; the setting of {\cite[Theorems~1.1 and 1.2]{ORS26}}]\label{cor:ORS}
Let $n\ge2$ and let $M_0\subset\R^{1+n}$ be either the closure of $Q_T=(-T,T)\times B$, where $T>0$ and $B\subset\R^n$ is the
open unit ball, or a compact domain with smooth boundary such that $\R^{1+n}\setminus M_0$ is connected. Let $g,g'$ be
smooth globally hyperbolic Lorentzian metrics on $\R^{1+n}$ which are equal to $\gM$ outside $M_0$. If the Cauchy data sets
\[
C^{\mathrm{Hyp}}_g=\bigl\{(u|_{\partial M_0},\partial_\nu u|_{\partial M_0}):\ u\in C^\infty(M_0),\ \Box_gu=0\text{ in }M_0\bigr\}
\]
of $g$ and $g'$ coincide, then $g=\Psi^*g'$ for a diffeomorphism $\Psi$ of $\R^{1+n}$ with $\Psi=\id$ outside $M_0$.
\end{corollary}

Here $\partial_\nu$ is the Euclidean normal derivative on the smooth part of $\partial M_0$. For $M_0=\overline{Q_T}$ this is
the statement of \cite[Theorem~1.2]{ORS26} without the hypothesis $\|g'-\gM\|_{C^2}\le\varepsilon$; the other hypotheses of
that theorem, namely that $g$ and $g'$ are smooth on $\R^{1+n}$, equal to $\gM$ outside $\overline{Q_T}$ and globally
hyperbolic \cite[(1.1), (1.2)]{ORS26}, are the hypotheses made here. For a domain with smooth
boundary it is the statement of \cite[Theorem~1.1]{ORS26} with the hypothesis that both metrics are $C^2$-close to $\gM$
replaced by the hypothesis that their extensions by $\gM$ are globally hyperbolic.

The second main result concerns the operator $\Box_g+q$ on a known background. For $q\in C^\infty(M)$ let
\[
C_{g,q}(O)=\bigl\{u|_O:\ u\in C^\infty(M),\ (\Box_g+q)u=0\ \text{in a neighbourhood of }W\bigr\}.
\]

\begin{theorem}[Determination of a potential]\label{thm:pot}
Let $(M,g)$ be a connected, time-oriented, globally hyperbolic Lorentzian manifold of dimension $1+n$, $n\ge1$, let
$W\subset M$ be compact, $O=M\setminus W$, and let $q,q'\in C^\infty(M)$ be real-valued with $q=q'$ on $O$. Assume that
\begin{itemize}
\item[\textup{(N)}] for every $p\in W$ the set $J^-(p)\setminus I^-(p)$ meets $O$, or for every $p\in W$ the set
$J^+(p)\setminus I^+(p)$ meets $O$.
\end{itemize}
If $C_{g,q}(O)=C_{g,q'}(O)$, then $q=q'$. Condition \textup{(N)} holds if the Cauchy hypersurfaces of $(M,g)$ are not
compact, and it holds if \textup{(H)} holds.
\end{theorem}

\subsection{Remarks}\label{ssec:discussion}
\begin{itemize}
\item[\textup{(i)}] Theorem~\ref{thm:main} makes no assumption on $g$ and $g'$ in $W$ other than smoothness and global
hyperbolicity. The hypotheses \textup{(1.3)}, \textup{(1.4)}, \textup{(1.5)} of \cite[Theorem~1.4]{ORS26} are not needed.
\item[\textup{(ii)}] The proof uses the full data \textup{(D)}: at each point it uses waves of exterior sources which depend
on the point and on $g'$. It does not apply to the formally determined data of \cite[Theorem~1.4]{ORS26}. On non-compact
domains there are counterexamples, see \cite{OS26} and Example \ref{ex:invisible-pocket}.
\item[\textup{(iii)}] Hypothesis \textup{(H)} is used, in the form \textup{(E)} for the pair $(W_+,O_+)$, in
Lemmas~\ref{lem:noescape}, \ref{lem:causal}, \ref{lem:frontier}(b), \ref{lem:reach}(a) and in the proof of
Proposition~\ref{prop:trapped}. We do not know whether Theorem~\ref{thm:main} holds without \textup{(H)}.
\item[\textup{(iv)}] Condition \textup{(N)} cannot be dropped in Theorem~\ref{thm:pot}: for $M=\R\times S^3$,
$W=[-T,T]\times S^3$ and $T>\pi/2$, Example~\ref{ex:nonunique} gives $q\ne q'$ with $C_{g,q}(O)=C_{g,q'}(O)$. For
$T<\pi/2$ condition \textup{(N)} holds (Example~\ref{ex:cauchy}).
\item[\textup{(v)}] For $n\ge2$ and $W$ with non-empty interior, the pair $(g,q)$ is not determined by $C_{g,q}(O)$ up to
a diffeomorphism since there is a conformal gauge (Remark~\ref{rem:gauge}).
\item[\textup{(vi)}] Let $n\ge2$. If only the restrictions to $O$ of the solutions on all of $M$ are given, and
\textup{(H)} holds for the causal hull $J^+(W)\cap J^-(W)$ of $W$, then the metric is determined up to an isometry which
is the identity outside the causal hull (Proposition~\ref{prop:global}).
\end{itemize}

\subsection{Lean formalization}
We have produced a Lean 4 formalization of the Cauchy data set formulation of Corollary \ref{cor:Mink}, which is a representative result for the method. The Lean comparator challenge file has been human curated, and the Lean code is available on GitHub \cite{LOS26} and will be made available on the Palomar registry.

\subsection{Organization}
Section~\ref{sec:idea} outlines the proofs. Section~\ref{sec:earlier} reviews earlier results. Section~\ref{sec:data}
contains preliminaries. Section~\ref{sec:geom} studies first-arrival geodesics. Section~\ref{sec:waves} constructs
one-sided waves. Section~\ref{sec:local} contains the weighted energy inequality and the local continuation step.
Sections~\ref{sec:cont}, \ref{sec:conseq} and \ref{sec:pot} contain the proofs of Theorem~\ref{thm:main}, of the
corollaries and of Theorem~\ref{thm:pot}. Section~\ref{sec:remarks} contains examples.

\subsection*{Acknowledgements}
The authors would like to express their deep gratitude to Rakesh and to Gunther Uhlmann for many discussions and collaboration around topics related to hyperbolic inverse problems. Our local uniqueness step involving plane waves and weighted $L^2$ estimates is based on collaboration of the last two authors with Rakesh \cite{ORS26}, and the geometric reduction is based on work of the first author with Kurylev and Uhlmann \cite{KLU18}.

\section{Outline of the proofs}\label{sec:idea}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.0,>=Stealth]
\fill[gray!18] (5.2,3.4) ellipse [x radius=2.3,y radius=1.7];
\begin{scope}
\clip (5.2,3.4) ellipse [x radius=2.3,y radius=1.7];
\fill[gray!50] (0,3.9) rectangle (11,6);
\end{scope}
\draw[thick] (5.2,3.4) ellipse [x radius=2.3,y radius=1.7];
\draw (0.4,3.9) -- (10.3,3.9) node[right] {\small $\{ \psi = \tau \}$};
\fill[pattern=north east lines] (3.8,3.9) .. controls (4.1,3.45) and (4.7,3.45) .. (5.0,3.9) -- cycle;
\draw (3.8,3.9) .. controls (4.1,3.45) and (4.7,3.45) .. (5.0,3.9);
\draw[very thick] (0.9,0.4) -- (5.3,4.8);
\draw[dashed] (3.8,3.05) -- (5.2,4.45);
\draw[densely dotted] (4.4,3.9) -- (7.6,0.7);
\node[right] at (7.6,0.75) {\small $\Ehor^-(p_0)$};
\fill (4.4,3.9) circle (1.6pt);
\node at (4.05,4.15) {\small $p_0$};
\fill (0.9,0.4) circle (1.6pt) node[below right=-1pt] {\small $y_0$};
\fill (5.3,4.8) circle (1.2pt);
\node[right] at (5.33,4.86) {\small $\sigma(b)$};
\node[below right] at (2.55,2.05) {\small $\sigma$};
\draw[->] (0.82,-0.2) .. controls (0.86,0.2) and (0.94,0.6) .. (1.0,1.05);
\node[left] at (0.95,1.0) {\small $\mu$};
\draw[line width=3pt] (1.55,1.05) -- (1.95,1.45);
\node[left] at (1.6,1.5) {\small $F_s$};
\node at (6.6,2.9) {$W$};
\node at (6.4,4.25) {\small $A_\tau\cap W$};
\node at (2.2,5.3) {\small $q=q'$ on $A_\tau\cup O$};
\node at (9.6,5.3) {$O$};
\node at (9.6,2.2) {$O$};
\draw[->] (4.78,3.72) -- (5.7,3.25) node[right=-1pt] {\small $L$};
\draw[->] (0.3,4.6) -- (0.3,5.8) node[above] {\small time};
\end{tikzpicture}
\caption{The setting for the proof of Theorem~\ref{thm:pot}. The metric $g$ is the same for both
operators, and $q=q'$ on the exterior $O$ of the compact set $W$. We assume that we have already proved that  $q=q'$ on $A_{\tau} = \{\psi>\tau\}$
(dark part of $W$). At $p_0\in \{\psi=\tau\} \cap W$, condition \textup{(N)}, in the form \eqref{eq:N}, gives a point $y_0\in O$
on the boundary $\Ehor^-(p_0)$ of the causal past of $p_0$ (dotted, and the segment of $\sigma$ from $y_0$ to $p_0$), and
a null geodesic $\sigma$ from $y_0$ through $p_0$ which lies on the boundary of the causal future of $y_0$ up to
$\sigma(b)$. Sources $F_s$ supported in $O$ near $\sigma$ generate waves of $\Box_g+q$ and $\Box_g+q'$ with the same
single front (dashed: a neighbouring front). The two waves coincide in $A_\tau$, and
$q=q'$ is obtained on the lens $L$ below $p_0$.}\label{fig:settingpot}
\end{figure}

{ 
\subsection{Uniqueness for potentials} \label{ssec:sketch_pot}
The proofs of the main theorems are based on a layer stripping approach, where the layers are level sets of a Cauchy temporal function $\psi$. To illustrate the main idea, we begin by sketching the proof of Theorem \ref{thm:pot}. There the metric $g$ is fixed, the two potentials $q, q' \in C^{\infty}(M)$ agree in the exterior $O = M \setminus W$, and the exterior data $C_q(O)$ and $C_{q'}(O)$ are equal.

Consider the statement 
\[
\text{$\mathsf Q(\tau)$: $q = q'$ in $\{ \psi > \tau \}$.}
\]
Since $q = q'$ in $O$, $\mathsf Q(\tau_0)$ holds for $\tau_0 > \max_W \psi$. For layer stripping we need to prove:
\[
\text{$\mathsf Q(\tau)$ implies $\mathsf Q(\tau-\delta)$ for some $\delta > 0$.}
\]

Now suppose that $\mathsf Q(\tau)$ holds. Fix a point $p_0 \in W \cap \{ \psi = \tau \}$ (see Figure \ref{fig:settingpot}). It is enough to prove that $q = q'$ near $p_0$. At this point we invoke the geometric condition (N) to find a point $y_0 \in O$, on the boundary of the causal past of $p_0$, such that there are $(\Box_{g}+q')$-solutions $U_s'$ generated by sources $F_s$ close to $y_0$ with $U_s'$ looking like a plane wave locally near $p_0$. More precisely, condition (N) ensures that there is a future-directed null geodesic $\sigma$ joining $y_0$ and $p_0$ such that, when started at points a bit beyond $y_0$, there are no conjugate or cut points up to a point that is a bit beyond $p_0$ (see Figure \ref{fig:first}). These geometric arguments are adapted from \cite[Section 5]{KLU18} and they enable us to avoid the global simplicity condition in \cite{ORS26}; in a sense, we only use simplicity near the fixed null geodesic $\sigma$.

Next we employ the plane wave structure of solutions as in \cite{ORS26, FO26}, but only locally. The geometric setup implies that near $p_0$, the solution $U_s'$ corresponding to source $F_s$ near $y_0$ has the plane wave representation 
\[
U_s' = u_s' H(\varphi-s)
\]
where $\varphi$ is an eikonal solution for $g$ near $p_0$ (similar to $t - |x|$ in the Minkowski case), $s$ is a small time delay parameter, $H$ is the Heaviside function, and $u_s'$ is a smooth amplitude in $\{ \varphi' \geq s \}$ near $p_0$.

We now let $U_s$ be the $(\Box_g+q)$-solution for the same source $F_s$. Since $U_s = U_s'$ in $O$ and $q=q'$ in $\{ \psi > \tau \}$, it follows that $U_s = U_s'$ in $\{ \psi > \tau \}$. The metric $g$ is fixed, so also $U_s$ has near $p_0$ the form 
\[
U_s = u_s H(\varphi-s)
\]
with $u_s$ smooth near $p_0$ and supported in $\{ \varphi \geq s \}$. On the interface $\{ \varphi = s \}$, the amplitudes $u_s$ and $u_s'$ solve the same transport equation, so $u_s = u_s'$ there. However, $\partial_s(u_s - u_s')$ solves a transport equation involving $q-q'$ on this interface.

At this point we use a localized version of the weighted $L^2$ estimates from \cite{ORS26} to prove that $q = q'$ near $p_0$. In effect, we take a small lens $L = \{ \tilde{\psi} \geq c \} \cap \{ \psi \leq \tau \}$ where $\tilde{\psi}$ is a slightly bent version of $\psi$ (see Figure \ref{fig:lens}). We apply an $L^2$ estimate for $\Box_g+q$ to the function 
\[
\partial_s(u_s-u_s')
\]
in the small region $L \cap \{ \varphi \geq s \}$ near $p_0$. The $L^2$ estimate contains exponential weights involving a large parameter $\sigma$.

After using the transport equation for $\partial_s(u_s-u_s')$ on $\{ \varphi = s\}$, the left hand side of the estimate will have $\sigma^{1/2}$ times a weighted $L^2$ norm of $q-q'$ on $\{ \varphi = s \}$. In turn, using the wave equations for $u_s$ and $u_s'$, the right hand side of the estimate will contain the weighted $L^2$ norm of $q-q'$ in $L \cap \{ \varphi \geq s \}$. After integrating in $s$ and taking $\sigma$ large enough, the right hand side can be absorbed to the left. This gives $q-q' = 0$ near $p_0$ and finishes the local uniqueness step.

Repeating the above argument for all points $p_0 \in W \cap \{ \psi = \tau \}$, we see that indeed $\mathsf Q(\tau)$ implies $\mathsf Q(\tau-\delta)$ for some $\delta > 0$. This shows that by layer stripping we indeed obtain $q=q'$ in all of $W$. This concludes our sketch of the proof of determining a potential when the metric $g$ is fixed. 
}

\subsection{Uniqueness for metrics}

{ 
Next we describe how the method in Section \ref{ssec:sketch_pot} can be extended to proving that if two metrics $g$ and $g'$ have the same exterior data, and $g'$ satisfies (H), then $g$ and $g'$ are equal up to a diffeomorphism that is identity outside. In fact, after replacing $(W,O)$ by $(W_+,O_+)$,  we may suppose that $g'$ satisfies (E).}

\subsubsection{The method of \cite{ORS26}}
The proof of \cite[Theorem~1.4]{ORS26} compares, for two metrics $g$ and $g'$, solutions of the form
\begin{equation}\label{eq:conormalform}
U_s=u_s\,H(\varphi-s),\qquad U'_s=u'_s\,H(\varphi'-s),
\end{equation}
where $H$ is the Heaviside function, $\varphi$ and $\varphi'$ solve the eikonal equations of $g$ and $g'$, and
$s\in\R$. If $\Box_gU_s=0$, then $u_s$ solves the wave equation in $\{\varphi>s\}$ and a transport equation on
$\{\varphi=s\}$. An $L^2$ estimate with the weight $e^{2\sigma\psi}$, where $\psi$ is a temporal function and $\sigma$ is
large, bounds the difference of the metrics in a common gauge by itself with a small constant. The method requires:
\textup{(a)} solutions of the form \eqref{eq:conormalform} defined globally, for both metrics and for finitely many
directions; \textup{(b)} $n+1$ eikonal functions which form a global coordinate system; \textup{(c)} a spanning condition
for the differentials of the eikonal functions.

\subsubsection{Induction over the level sets of a temporal function}
Let $\psi$ be a Cauchy temporal function of $g$, $A_\tau=\{\psi>\tau\}$ and $\Sigma_\tau=\{\psi=\tau\}$. Consider the
statement
\begin{itemize}
\item[$\sP(\tau)$:] there is a smooth map $\Psi_\tau\colon A_\tau\to M$ with $\Psi_\tau^*g'=g$ and $\Psi_\tau=\id$ on
$A_\tau\setminus W$.
\end{itemize}
It holds for $\tau\ge\max_W\psi$ with $\Psi_\tau=\id$. We show that $\sP(\tau)$ implies $\sP(\tau-\delta)$ for some
$\delta>0$. The weighted estimate is applied on a lens $L$ below $\Sigma_\tau$ near a point $q_0\in\Sigma_\tau\cap W$
(Figure~\ref{fig:lens}, Proposition~\ref{prop:local}). It requires a local gauge and finitely many families of solutions
of the form \eqref{eq:conormalform} near $q_0$ for $g$ and near $p_0=\lim\Psi_\tau(q)$ for $g'$, which are related by
$\Psi_\tau$ above $\Sigma_\tau$.

\subsubsection{First-arrival waves}
Let $p_0\in W$ and let $y_0\in O$ lie on the boundary of the causal past of $p_0$ with respect to $g'$. Under
\textup{(E)} such a point exists (Lemma~\ref{lem:reach}). There is a null geodesic $\sigma$ from $y_0$ to $p_0$. After
$y_0$ has been moved forward along $\sigma$, the geodesic lies on the boundary of the causal future of $y_0$ up to a point
$\sigma(b)$ beyond $p_0$ (Lemma~\ref{lem:exist}, Figure~\ref{fig:first}). In a neighbourhood $\cT$ of $\sigma$ the
boundaries of the causal futures of the points $\mu(s)$ of a timelike curve $\mu$ through $y_0$ are the level sets of a
smooth eikonal function $\varphi'$ (Lemma~\ref{lem:emission}). A source $F_s$ supported in $O$ on $\{\varphi'=s\}$
generates a retarded wave which has the form \eqref{eq:conormalform} near $p_0$ (Lemma~\ref{lem:onesided}); it vanishes on
$\{\varphi'<s\}$ by finite propagation speed. The directions of such geodesics at $p_0$ form an open subset of the null
cone (Lemma~\ref{lem:open}). For $n\ge2$ this implies \textup{(c)} (Lemma~\ref{lem:spanalg}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.0,>=Stealth]
\fill[gray!12] (3,0.4) .. controls (2.2,1.6) and (1.2,2.6) .. (1.9,4.0) .. controls (2.1,4.6) and (2.0,5.2) .. (1.8,5.9)
   -- (8.5,5.9) -- (3,0.4);
\draw[very thick] (3,0.4) -- (7.9,5.3);
\draw[dashed] (4.05,1.05) -- (7.75,4.75) -- (7.35,5.15) -- (3.65,1.45) -- cycle;
\draw[thin] (3.95,1.15) -- (7.65,4.85);
\draw[thin] (3.75,1.35) -- (7.45,5.05);
\draw (3,0.4) .. controls (2.2,1.6) and (1.2,2.6) .. (1.9,4.0);
\draw[densely dotted] (1.9,4.0) .. controls (2.3,4.8) and (2.9,5.3) .. (3.4,5.8);
\draw (3,0.4) .. controls (2.9,1.8) and (2.6,3.0) .. (1.9,4.0);
\draw[densely dotted] (1.9,4.0) .. controls (1.5,4.6) and (1.2,5.1) .. (1.0,5.7);
\draw (1.9,4.0) .. controls (2.1,4.6) and (2.0,5.2) .. (1.8,5.9);
\fill (1.9,4.0) circle (1.5pt) node[left] {\small cut point};
\draw[->] (2.9,-0.3) .. controls (2.95,0.2) and (3.05,0.7) .. (3.15,1.25);
\node[left] at (2.9,-0.2) {\small $\mu$};
\fill (3,0.4) circle (1.6pt) node[right=1pt] {\small $y_0=\mu(0)$};
\draw[line width=3pt] (4.45,1.85) -- (4.85,2.25);
\node[right] at (4.9,1.9) {\small $\operatorname{supp}\theta\subset O$};
\fill (6.3,3.7) circle (1.6pt);
\draw[->] (7.35,3.15) -- (6.42,3.63);
\node[right] at (7.3,3.1) {\small $p_0=\sigma(1)$};
\draw[dashed] (6.3,3.7) circle (0.45);
\node at (5.55,4.2) {\small $V'$};
\fill (7.9,5.3) circle (1.6pt) node[right] {\small $\sigma(b)\notin I^+(y_0)$};
\node at (4.6,4.9) {\small $I^+(y_0)$};
\node[right] at (7.75,4.6) {\small $\cT$};
\node at (5.95,2.55) {\small $\sigma$};
\end{tikzpicture}
\caption{First arrivals. The null geodesic $\sigma$ from $y_0$ lies on the boundary of $J^+(y_0)$ up to $\sigma(b)$, beyond
$p_0$. In the tube $\cT$ the sets $\partial J^+(\mu(s))$ are the level sets of a smooth eikonal function (thin lines).
The retarded wave of a source supported on such a level set in $O$ has a single front in $V'$ and vanishes before it.
Null geodesics from $y_0$ beyond a cut point (dotted) lie in $I^+(y_0)$.}\label{fig:first}
\end{figure}

\subsubsection{Transfer of causal relations}
By uniqueness for the Cauchy problem (Lemma~\ref{lem:prop}),
\[
G^\ret_gF_s=\Psi_\tau^*(G^\ret_{g'}F_s)\qquad\text{on }A_\tau .
\]
Proposition~\ref{prop:local} requires the form \eqref{eq:conormalform} of $G^\ret_gF_s$ also below $\Sigma_\tau$; in
particular $G^\ret_gF_s$ has to vanish before the front there. This follows from Lemma~\ref{lem:causal}: if $y\in O$,
$x\in A_\tau$ and $y\le_gx$, then $y\le_{g'}\Psi_\tau(x)$ (Lemma~\ref{lem:gwave}, Step~4). Lemma~\ref{lem:causal} is
proved with first-arrival waves of the metric $g$.

\subsubsection{Gauge, patching, and the trapped part of the exterior}
The local gauge consists of $n+1$ of the local eikonal functions. The local isometries are glued, and are shown to be
the identity on $O$, by means of finitely many solutions $v'_i$ of $\Box_{g'}v'=0$ whose differentials span the cotangent
space at each point of $W$, and of the solutions $v_i$ of $\Box_gv=0$ with $v_i=v'_i$ on $O$ (Lemmas~\ref{lem:coord}
and \ref{lem:prop}). Under \textup{(H)} the theorem is first proved for the pair $(W_+,O_+)$, for which \textup{(E)}
holds. Proposition~\ref{prop:trapped} shows that the isometry is the identity on $S_+$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.0,>=Stealth]
\path[fill=gray!10] (1,3) -- (7,3) .. controls (5.6,0.9) and (2.4,0.9) .. (1,3);
\begin{scope}
\clip (1,3) -- (7,3) .. controls (5.6,0.9) and (2.4,0.9) .. (1,3);
\fill[gray!40] (2.2,0) -- (5.6,3.4) -- (0,3.4) -- (0,0) -- cycle;
\end{scope}
\draw (7,3) .. controls (5.6,0.9) and (2.4,0.9) .. (1,3);
\draw (0.2,3) -- (7.8,3) node[right] {\small $\{\psi=\tau\}$};
\draw[very thick] (1,3) -- (5.2,3);
\draw[very thick] (3.62,1.42) -- (5.2,3);
\draw[dashed] (5.2,3) -- (5.9,3.7);
\draw[dashed] (3.62,1.42) -- (3.0,0.8);
\node[right] at (5.9,3.7) {\small $\Gamma_s=\{\varphi=s\}$};
\fill (4.0,3) circle (1.6pt) node[above] {\small $q_0$};
\node at (2.75,2.55) {\small $L\cap\{\varphi>s\}$};
\node at (5.75,2.6) {\small $\varphi<s$};
\node[above] at (2.3,3.0) {\small $w=0,\ dw=0$};
\draw[->] (3.55,1.75) -- (4.05,2.25);
\node at (3.55,2.1) {\small $Z$};
\draw[->] (1.3,1.15) -- (1.95,1.95);
\node[below] at (1.0,1.2) {\small flux $\ge0$, discarded};
\draw[->] (6.2,1.05) -- (4.5,2.2);
\node[right] at (6.15,0.95) {\small flux $\ge c\!\int_{\Gamma_s\cap L}e^{2\sigma\psi}(|Zw|^2+\sigma^2w^2)\,d\mu_s$};
\node[below] at (4.6,1.4) {\small $\{\tilde\psi=c\}$};
\draw[->] (-0.9,1.7) -- (-0.9,2.9) node[above] {\small time};
\end{tikzpicture}
\caption{The weighted energy inequality (Lemma~\ref{lem:energy}) on a lens $L$ below a point $q_0$ of $\{\psi=\tau\}$. The
function $w$ has vanishing Cauchy data on the top of $L$ behind the front. The flux through $\{\tilde\psi=c\}$ is
nonnegative. The flux through the null front $\Gamma_s$ controls $Zw$ and $\sigma w$.}\label{fig:lens}
\end{figure}


\subsection{Structure of the proofs and notation}\label{ssec:roadmap}
Figure~\ref{fig:roadmap} shows the dependencies of the main statements. Table~\ref{tab:notation} lists the notation.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[>=Stealth,
  box/.style={draw,rounded corners=2pt,align=center,font=\footnotesize,inner sep=4pt,text width=3.9cm,minimum height=1.25cm},
  res/.style={box,very thick}]
\node[box] (geo)  at (0,0)      {First-arrival geodesics\\ Lemmas~\ref{lem:Q}--\ref{lem:spanalg}};
\node[box] (wave) at (5.0,0)    {One-sided waves\\ Lemma~\ref{lem:onesided}};
\node[box] (data) at (10.0,0)   {Exterior data\\ Prop.~\ref{prop:data},\\ Lemmas~\ref{lem:transfer}, \ref{lem:coord}};
\node[box] (en)   at (0,-2.0)   {Weighted energy\\ inequality\\ Lemmas~\ref{lem:energy}, \ref{lem:alg}};
\node[box] (caus) at (5.0,-2.0) {Transfer of\\ causal relations\\ Lemma~\ref{lem:causal}};
\node[box] (cons) at (10.0,-2.0){Consequences of $\sP(\tau)$\\ Lemmas~\ref{lem:noescape}, \ref{lem:prop}, \ref{lem:frontier}};
\node[box] (loc)  at (0,-4.0)   {Local continuation step\\ Proposition~\ref{prop:local}};
\node[box] (gw)   at (5.0,-4.0) {Structure of the $g$-waves\\ Lemma~\ref{lem:gwave}};
\node[box] (trap) at (10.0,-4.0){Trapped part\\ of the exterior\\ Lemma~\ref{lem:hull}, Prop.~\ref{prop:trapped}};
\node[res] (pot)  at (0,-6.0)   {Theorem~\ref{thm:pot}\\ (potential; Lemma~\ref{lem:potfront})};
\node[res] (E)    at (5.0,-6.0) {Theorem~\ref{thm:mainE}\\ (hypothesis \textup{(E)})};
\node[res] (main) at (10.0,-6.0){Theorem~\ref{thm:main}\\ (hypothesis \textup{(H)})};
\draw[->] (geo) -- (wave);
\draw[->] (wave) -- (caus);
\draw[->] (data) -- (cons);
\draw[->] (cons) -- (caus);
\draw[->] (caus) -- (gw);
\draw[->] (cons.south west) -- (gw.north east);
\draw[->] (en) -- (loc);
\draw[->] (loc.south east) -- (E.north west);
\draw[->] (gw) -- (E);
\draw[->] (E) -- (main);
\draw[->] (trap) -- (main);
\draw[->] (en.west) -- ++(-0.45,0) |- (pot.west);
\end{tikzpicture}
\caption{Dependencies of the main statements. Lemma~\ref{lem:onesided} is also used in the proofs of
Proposition~\ref{prop:trapped} and Theorem~\ref{thm:pot}.}\label{fig:roadmap}
\end{figure}

\begin{table}[t]
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{7.2cm}>{\raggedright\arraybackslash}p{3.1cm}@{}}
Symbol & Meaning & Introduced in\\[2pt]
\hline\rule{0pt}{10pt}%
$M$, $W$, $O=M\setminus W$ & space-time, compact set, exterior & \textup{(S)}\\
$g$, $g'$; $\sg$ & the two metrics; a generic globally hyperbolic metric & \textup{(S)}, Section~\ref{ssec:conv}\\
$\Box_g$; $P=\Box_\sg+q$ & wave operator; wave operator with a potential & Sections~\ref{ssec:setting}, \ref{ssec:conv}\\
$C_g(O)$, $C_{g,q}(O)$ & exterior solution sets & \textup{(D)}, Section~\ref{ssec:setting}\\
$G^\ret$, $G^\adv$; $\Lret$, $\Ladv$ & Green operators; source-to-solution maps on $O$ & \textup{(F7)}, Section~\ref{ssec:dataforms}\\
$x\le y$, $x\ll y$, $J^\pm$, $I^\pm$ & causal and chronological relations, futures and pasts & Section~\ref{ssec:conv}\\
$\Ehor^\pm(x)=J^\pm(x)\setminus I^\pm(x)$ & points of first arrival from $x$ ($+$), at $x$ ($-$) & Section~\ref{ssec:conv}\\
$O_\pm$, $S_\pm$, $W_\pm=W\cup S_\pm$ & untrapped and trapped parts of the exterior & Definition~\ref{def:shadow}\\
$Z_{\sg,\varphi}=-\grad_\sg\varphi$ & null field generating the fronts of an eikonal function $\varphi$ & Section~\ref{ssec:conv}\\
$Q$; $\varphi$ & local world function; emission-time function & Lemmas~\ref{lem:Q}, \ref{lem:emission}\\
$F_s=\theta\,\delta(\varphi-s)$; $u_sH(\varphi-s)$ & exterior sources; one-sided waves & Lemma~\ref{lem:onesided}\\
$\bg$, $\bth$, $\kappa$ & discrepancies of the two wave operators in a gauge & \eqref{eq:bars}\\
$\psi$, $A_\tau=\{\psi>\tau\}$, $\Sigma_\tau=\{\psi=\tau\}$ & Cauchy temporal function of $g$, known region, frontier & Section~\ref{sec:cont}\\
$\sP(\tau)$, $\Psi_\tau$ & induction statement; the isometry on $A_\tau$ & Section~\ref{sec:cont}\\
$\sT v'$; $\mathbf v'$, $\mathbf v=\sT\mathbf v'$ & transfer of solutions; solution coordinates & Lemmas~\ref{lem:transfer}, \ref{lem:coord}\\
\hline
\end{tabular}
\caption{Notation.}\label{tab:notation}
\end{table}

\section{Earlier results}\label{sec:earlier}

\subsection{Elliptic and time-independent problems}
The Calder\'on problem \cite{Cal80} for an isotropic conductivity was solved in dimensions three and higher in
\cite{SU87}. For a Riemannian metric, uniqueness up to a diffeomorphism is known in the real-analytic category
\cite{LeeU89,LU01} and, in a fixed conformal class, for conformally transversally anisotropic manifolds under conditions on
the transversal manifold \cite{DKSU09,DKLS16}. For recent results on the smooth anisotropic problem see
\cite{Lin26,MTS26,Ope26}. For the wave equation with time-independent coefficients the inverse problem is solved by the
Boundary Control method \cite{Bel88,BK92,KKL01}, which uses the unique continuation theorem \cite{Tat95}; see \cite{Esk07}
for coefficients analytic in time. For coefficients depending smoothly on time, unique continuation across
non-pseudoconvex hypersurfaces can fail \cite{Ali83}.

\subsection{Time-dependent lower order terms}
For the Minkowski metric, time-dependent potentials were determined from scattering data in \cite{Ste89} and from boundary
data in \cite{RaSj91}. On a Lorentzian manifold the Dirichlet-to-Neumann map on a timelike boundary determines the light
ray transform of the potential \cite{SY18}. This transform has been inverted in the real-analytic case \cite{Ste17} and in
stationary geometries \cite{FIO21,OPS25}; see \cite{KO19,FIKO21} for products of the time axis with a Riemannian manifold.
A potential, or a metric in a fixed conformal class, was determined in \cite{AFO22,AFO25} on Lorentzian manifolds
satisfying a curvature bound and on perturbations of the Minkowski geometry; see also \cite{GO26}. Formally determined
problems were studied in \cite{RS20a,RS20b,KRS21,KRS23} by adapting the method of \cite{BuKl81}; see \cite{Tak23,FO26} for
Lorentzian manifolds. In Theorem~\ref{thm:pot} the data are the exterior solution set of a compact set $W$ of the
space-time, and the hypotheses on the background are global hyperbolicity and condition \textup{(N)}. For the Minkowski background related results were proved in \cite{RS20b,KRS21}.

\subsection{Determination of the metric}
A metric with the same data as the Minkowski metric is isometric to it \cite{ORS26b}. Uniqueness for Cauchy data sets on
the boundary of a compact domain holds when both metrics \cite[Theorem~1.1]{ORS26}, or one of the two metrics
\cite[Theorem~1.2]{ORS26}, are $C^2$-close to the Minkowski metric, and for finitely many families of distorted plane
waves under directional simplicity, an eikonal coordinate condition and a spanning condition for one of the metrics
\cite[Theorem~1.4]{ORS26}; see also \cite{ORS26c}. We use the following tools of \cite{ORS26}: the comparison of conormal
solutions of the two wave equations, the identities of \cite[Lemma~2.7]{ORS26} (Lemma~\ref{lem:alg}), and the $L^2$
estimate with a temporal weight. Proposition~\ref{prop:local} is a localized form of the argument of
\cite[Section~2]{ORS26}. There are counterexamples on non-compact domains \cite{OS26} and for partial data
\cite{LiOk22}; they do not apply to a compact set $W$ with data on $M\setminus W$. See also \cite{CJLT26}.

\subsection{Other approaches}\label{ssec:layer}
For non-linear wave equations the metric is determined up to a conformal factor from light observation sets
\cite{KLU18}; see also \cite{FLO21,HU19}. For linear equations, boundary measurements determine the scattering relation of the
null geodesic flow \cite{SY18}; the Lorentzian scattering rigidity problem is open in general \cite{Ste24}. These
reductions are not used here. The induction of Section~\ref{sec:cont} is a layer-stripping argument; for layer stripping
and invariant imbedding in media with time-independent coefficients see \cite{Syl00,Wes90,Wes92}. Here the layers are
bounded by the spacelike hypersurfaces $\Sigma_\tau$, and the continuation through $A_\tau$ is a Cauchy problem
(Lemma~\ref{lem:prop}).

\subsection{Observation time functions}\label{ssec:klu}
Let $(M,\sg)$ be globally hyperbolic with time separation function $\tau_\sg$, and let $\mu_a\colon[-1,1]\to M$, $a\in\cA$,
be smooth future-directed timelike paths. The earliest observation time functions of \cite[Definition~2.1]{KLU18} are
\begin{equation}\label{eq:obstime}
\begin{aligned}
f_a^+(x)&=\inf\bigl(\{s\in(-1,1):\tau_\sg(x,\mu_a(s))>0\}\cup\{1\}\bigr),\\
f_a^-(x)&=\sup\bigl(\{s\in(-1,1):\tau_\sg(\mu_a(s),x)>0\}\cup\{-1\}\bigr).
\end{aligned}
\end{equation}
Let $\sigma$, $\mu$, $\cT$, $\eta$, $\varphi$ be as in Lemma~\ref{lem:emission}. By Lemma~\ref{lem:Q}(b) and
\eqref{eq:Gmon}, for $x\in\cT$ and $|s|<\eta$ we have $\tau_\sg(\mu(s),x)>0$ if and only if $s<\varphi(x)$. Hence
\begin{equation}\label{eq:phiisf}
\varphi(x)=\sup\{s\in(-\eta,\eta):\tau_\sg(\mu(s),x)>0\}=f_\mu^-(x)\qquad(x\in\cT),
\end{equation}
where $f_\mu^-$ is defined by \eqref{eq:obstime} for the path $\mu$ with the parameter interval $(-\eta,\eta)$, and
$\{\varphi=s\}=\Ehor^+(\mu(s))\cap\cT$ (Figure~\ref{fig:klu}). Lemmas~\ref{lem:Q} and \ref{lem:emission} are variants,
with reversed time orientation, of \cite[Lemma~5.1 and Proposition~5.2]{KLU18}. Step~5 of the proof of
Proposition~\ref{prop:trapped} follows \cite[pp.~801--802]{KLU18}. In \cite{KLU18} the observation time functions of the
points of the unknown region are given by the data. Here the sources are placed on first-arrival fronts of $g'$, and the
vanishing of the corresponding waves of $g$ before their fronts is proved in Lemma~\ref{lem:gwave}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.0,>=Stealth]
\fill[gray!18] (1.5,1.5) ellipse [x radius=1.15,y radius=0.95];
\draw[thick] (1.5,1.5) ellipse [x radius=1.15,y radius=0.95];
\node at (1.05,0.95) {$W$};
\fill[gray!8] (3.35,0.1) rectangle (5.25,5.4);
\draw[dashed] (3.35,0.1) -- (3.35,5.4);
\draw[dashed] (5.25,0.1) -- (5.25,5.4);
\node at (4.3,0.4) {$U$};
\draw[->] (3.8,0.2) .. controls (3.72,1.8) and (3.88,3.6) .. (3.8,5.3);
\draw[->] (4.3,0.2) .. controls (4.22,1.8) and (4.38,3.6) .. (4.3,5.3);
\draw[->] (4.8,0.2) .. controls (4.72,1.8) and (4.88,3.6) .. (4.8,5.3);
\node[above] at (4.3,5.3) {\small $\mu_a$};
\draw[thick] (1.5,1.6) -- (5.2,5.3);
\draw[thick] (1.5,1.6) -- (0.1,3.0);
\fill (1.5,1.6) circle (1.6pt) node[below] {\small $q$};
\fill (3.8,3.9) circle (1.6pt);
\fill (4.3,4.4) circle (1.6pt);
\fill (4.8,4.9) circle (1.6pt);
\draw[<-] (3.72,3.86) -- (2.75,4.45);
\node[above] at (2.2,4.4) {\small $\mu_a(f_a^+(q))$};
\node[above right=-1pt] at (0.05,3.0) {\small $L^+(q)$};
\node at (2.6,-0.35) {\small (a)};
\begin{scope}[xshift=7.1cm]
\fill[gray!18] (3.9,3.3) ellipse [x radius=1.7,y radius=1.45];
\draw[thick] (3.9,3.3) ellipse [x radius=1.7,y radius=1.45];
\node at (4.9,2.6) {$W$};
\node at (0.35,4.6) {$O$};
\draw[->] (0.8,0.1) .. controls (0.74,0.9) and (0.86,1.5) .. (0.8,2.5);
\node[left] at (0.8,2.4) {\small $\mu$};
\draw[densely dotted] (1.75,1.35) -- (4.75,4.35) -- (4.15,4.95) -- (1.15,1.95) -- cycle;
\node[below right=-2pt] at (4.75,4.35) {\small $\cT$};
\draw[very thick] (0.8,1.0) -- (4.6,4.8);
\draw[dashed] (1.65,1.45) -- (4.65,4.45);
\draw[dashed] (1.25,1.85) -- (4.25,4.85);
\draw[thin] (0.8,0.6) -- (1.65,1.45);
\draw[thin] (0.8,1.4) -- (1.25,1.85);
\fill (0.8,1.0) circle (1.6pt) node[left] {\small $y_0=\mu(0)$};
\fill (0.8,1.4) circle (1.3pt);
\fill (0.8,0.6) circle (1.3pt);
\node[below right=-1pt] at (2.75,2.85) {\small $\sigma$};
\fill (3.3,3.9) circle (1.6pt) node[above left=-1pt] {\small $x$};
\draw[<-] (0.86,1.44) -- (1.5,3.3);
\node[above] at (1.6,3.25) {\small $\mu(\varphi(x))$};
\node[above] at (4.2,4.9) {\small $\{\varphi=s\}$};
\node at (2.9,-0.35) {\small (b)};
\end{scope}
\end{tikzpicture}
\caption{Observation time functions in one space dimension. \textup{(a)} The setting of \cite{KLU18}: light from $q\in W$ is
observed on timelike paths $\mu_a$ in $U$. \textup{(b)} This paper: the timelike path $\mu\subset O$ carries the
sources, and $\varphi=f_\mu^-$ in the tube $\cT$ (Lemma~\ref{lem:emission}).}\label{fig:klu}
\end{figure}

\section{Preliminaries}\label{sec:data}

\subsection{Conventions}\label{ssec:conv}
All manifolds are smooth, Hausdorff and second countable. Let $(M,\sg)$ be a time-oriented Lorentzian manifold. Causal
curves are piecewise smooth and future-directed unless stated otherwise. We write $x\le y$ (or $x\le_\sg y$) if $x=y$ or
there is a causal curve from $x$ to $y$, and $x\ll y$ if there is a timelike curve from $x$ to $y$;
$J^+(x)=\{y:x\le y\}$, $I^+(x)=\{y:x\ll y\}$, $J^-(x)=\{y:y\le x\}$, $I^-(x)=\{y:y\ll x\}$, and $J^\pm(A)=\bigcup_{x\in A}J^\pm(x)$.
We use the notation
\[
\Ehor^\pm(x)=J^\pm(x)\setminus I^\pm(x).
\]
If $x\ll y\le z$ or $x\le y\ll z$, then $x\ll z$ \cite[Corollary~14.1, p.~402]{ONeill}.
A function $\psi\in C^\infty(M)$ is \emph{temporal} if $\sg(d\psi,d\psi)<0$ and $-\grad_\sg\psi$ is future-directed; then
$\psi$ is strictly increasing along causal curves, and its level sets are spacelike hypersurfaces. It is \emph{Cauchy
temporal} if moreover every level set is a Cauchy hypersurface, that is, is met exactly once by every inextendible
timelike curve.

A real function $\varphi$ with $\sg(d\varphi,d\varphi)=0$ and $d\varphi\ne0$ is called \emph{eikonal}; it is
\emph{eikonal of future type} if the vector field
\[
Z_{\sg,\varphi}:=-\grad_\sg\varphi
\]
is future-directed. Then $Z_{\sg,\varphi}\varphi=0$, $\varphi$ is nondecreasing along causal curves, and the integral
curves of $Z_{\sg,\varphi}$ are null geodesics: by the symmetry of the Hessian \cite[Lemma~3.49, p.~86]{ONeill},
$\sg(\nabla_{\grad\varphi}\grad\varphi,Y)=\sg(\nabla_Y\grad\varphi,\grad\varphi)=\tfrac12Y\,\sg(d\varphi,d\varphi)=0$ for
every vector field $Y$.

$H$ denotes the Heaviside function. For an eikonal function $\varphi$ on an open set and a continuous function $\theta$,
$\theta\,\delta(\varphi-s)$ denotes the distribution $\chi\mapsto\int_{\{\varphi=s\}}\theta\chi\,d\mu_s$. If $M$ is oriented, $\mu_s$ is
the smooth measure on the hypersurface $\{\varphi=s\}$ induced by the restriction of the $n$-form $\iota_NdV_\sg$, for any
vector field $N$ with $N\varphi=1$ (the restriction does not depend on $N$); in the nonoriented case $\mu_s$ is the smooth positive density given locally, after fixing a local orientation, by $|\iota_NdV_\sg|$. Then
$\int F\,dV_\sg=\int_\R\bigl(\int_{\{\varphi=s\}}F\,d\mu_s\bigr)ds$, and $s\mapsto\int_{\{\varphi=s\}}F\,d\mu_s$ is continuous, for
continuous $F$ with compact support. Distributions are identified with functions by means of the volume density $dV_\sg$.
For a local diffeomorphism $\Psi$ and a distribution $U$, $\Psi^*U$ denotes the pull-back; then
$\supp\Psi^*U=\Psi^{-1}(\supp U)$, and if $\Psi^*\sg'=\sg$ then $\Box_\sg\Psi^*U=\Psi^*\Box_{\sg'}U$.

The symbol $\sg$ always denotes a smooth time-oriented Lorentzian metric on $M$ such that $(M,\sg)$ is globally
hyperbolic; in the proof of Theorem~\ref{thm:main} the lemmas of Sections~\ref{sec:geom} and \ref{sec:waves} are applied
with $\sg=g'$ and with $\sg=g$. For a real-valued $q\in C^\infty(M)$ we write
\[
P=P_{\sg,q}=\Box_\sg+q .
\]

\subsection{Facts from Lorentzian geometry and from the theory of the Cauchy problem}\label{ssec:facts}
Let $(M,\sg)$ be globally hyperbolic. We recall the following standard facts on Lorentzian geometry:
\begin{itemize}
\item[\textup{(F1)}] A future-inextendible (past-inextendible) causal curve that starts in a compact set $K$ leaves $K$ and
does not return: there is a parameter after which it stays outside $K$ \cite[Lemma~14.13, p.~408]{ONeill} (Indeed, the strong
causality condition holds on $K$ by global hyperbolicity). A geodesic $\gamma\colon[0,b)\to M$ is extendible as a geodesic if
and only if it is continuously extendible \cite[Lemma~5.8, p.~130]{ONeill}; hence a causal geodesic defined on its maximal
interval is inextendible.
\item[\textup{(F2)}] If there is a causal curve from $p$ to $q$ which is not a null pregeodesic, then there is a timelike
curve from $p$ to $q$ \cite[Proposition~10.46, p.~294]{ONeill}. Hence, if $q\in\Ehor^+(p)$ and $q\ne p$, every causal curve
from $p$ to $q$ is a null pregeodesic, that is, a reparametrization of a null geodesic.
\item[\textup{(F3)}] If $\sigma\colon[0,b]\to M$ is a null geodesic and $\sigma(r)$, $0<r<b$, is conjugate to
$\sigma(0)$ along $\sigma$, then $\sigma(b)\in I^+(\sigma(0))$. This is \cite[Proposition~10.48, p.~296]{ONeill}, stated
there for the focal points of a spacelike submanifold $P$ along a normal null geodesic, in the case $P=\{\sigma(0)\}$, for
which focal points are conjugate points \cite[p.~283]{ONeill}; in the form used here it is \cite[Corollary~14.5,
p.~404]{ONeill}. Conjugacy of two points along a geodesic is a symmetric relation, and the statement holds with the time
orientation reversed.
\item[\textup{(F4)}] The relation $\le$ is closed in $M\times M$ \cite[Lemma~14.22, p.~412]{ONeill}; hence $J^\pm(K)$ is
closed for compact $K$ \cite[Lemma~A.5.1, p.~173]{BGP}. The sets $I^\pm(p)$ are open and $I^\pm(p)=\inte J^\pm(p)$
\cite[Lemma~14.3, p.~403, and Lemma~14.6, p.~404]{ONeill}. The set $J^+(K)\cap J^-(K')$ is compact for compact $K,K'$
\cite[Lemma~A.5.7, p.~176]{BGP}, and $J^\pm(K)\cap\Sigma$ and $J^\pm(K)\cap J^\mp(\Sigma)$ are compact for compact
$K$ and a Cauchy hypersurface $\Sigma$ \cite[Corollary~A.5.4, p.~175]{BGP}.
\item[\textup{(F5)}] If $q\in J^+(p)$, $q\ne p$, there is a causal geodesic from $p$ to $q$ whose length is the time
separation of $p$ and $q$ \cite[Proposition~14.19, p.~411]{ONeill}; it is timelike if $q\in I^+(p)$, since then the time
separation is positive \cite[Lemma~14.16, p.~410]{ONeill}.
\item[\textup{(F6)}] There is a surjective Cauchy temporal function $\psi\colon M\to\R$ \cite[Theorem~1.1]{BS05}; see also
\cite[Theorem~1.3.10, p.~23]{BGP}. The vector field $N_\psi=\grad\psi/\sg(d\psi,d\psi)$ is future-directed timelike with
$N_\psi\psi=1$; its flow is complete and identifies $M$ with $\R\times\Sigma$, where $\Sigma$ is a level set of $\psi$, and
$\psi$ with the first coordinate. Since $M$ is connected, the level sets are connected. A Cauchy hypersurface is met by every
inextendible causal curve \cite[Lemma~14.29, p.~415]{ONeill}; hence along a future-inextendible causal curve starting at
$x$, $\psi$ takes every value in $[\psi(x),\infty)$. Any two Cauchy hypersurfaces are homeomorphic
\cite[Corollary~14.32, p.~417]{ONeill}; in particular they are all compact or all non-compact.
\item[\textup{(F7)}] The results of \cite[Chapter~3]{BGP} are stated for normally hyperbolic operators on vector bundles,
that is, for second order operators with principal symbol $-\sg^{-1}(\xi,\xi)$; $P=\Box_\sg+q$ is such an operator on the
trivial line bundle.

\emph{Cauchy problem} \cite[Theorems~3.2.11 and 3.2.12, pp.~84--86]{BGP}. For a spacelike Cauchy hypersurface
$\Sigma$ with future-directed unit normal $\nu$, $f\in C_c^\infty(M)$ and $h_0,h_1\in C_c^\infty(\Sigma)$ there is a unique
$v\in C^\infty(M)$ with $Pv=f$, $v|_\Sigma=h_0$, $\nu v|_\Sigma=h_1$; moreover $\supp v\subset J^+(K)\cup J^-(K)$ with
$K=\supp f\cup\supp h_0\cup\supp h_1$, and the map $(f,h_0,h_1)\mapsto v$ is linear and continuous from
$C_c^\infty(M)\oplus C_c^\infty(\Sigma)\oplus C_c^\infty(\Sigma)$ to $C^\infty(M)$. Consequently, if $(f,h_0,h_1)$ depends
smoothly on a real parameter $s$, with supports in a fixed compact set, then $s\mapsto v_s$ is a smooth map into the
Fr\'echet space $C^\infty(M)$, and $(s,x)\mapsto v_s(x)$ is smooth.

\emph{Green operators} \cite[Theorem~3.3.1 and Corollary~3.4.3]{BGP}; see pp.~87--89 there. There are unique
linear operators $G^\ret_P,G^\adv_P\colon C_c^\infty(M)\to C^\infty(M)$ with $PG^{\ret}_Pf=f=G^\ret_PPf$ and
$\supp G^\ret_Pf\subset J^+(\supp f)$, and likewise for $G^\adv_P$ with $J^-$. (In \cite{BGP} the operator with support in
the causal future is denoted $G_+$ and called ``advanced''.) If $\Sigma$ is a spacelike Cauchy hypersurface with
$\Sigma\cap J^+(\supp f)=\emptyset$, then $G^\ret_Pf$ is the solution of $Pv=f$ with vanishing Cauchy data on $\Sigma$; hence
$(s,x)\mapsto(G^\ret_Pf_s)(x)$ is smooth if $f_s$ depends smoothly on $s$ with supports in a fixed compact set. Since $P$ is
formally self-adjoint, $\int(G^\ret_Pf)h\,dV_\sg=\int f\,(G^\adv_Ph)\,dV_\sg$ for $f,h\in C_c^\infty(M)$
\cite[Lemma~3.4.4, p.~89]{BGP}. The operators $G^\ret_P$, $G^\adv_P\colon C_c^\infty(M)\to C^\infty(M)$ are sequentially
continuous \cite[Proposition~3.4.8, p.~91]{BGP}. Hence $G^\ret_P$ extends to $\E'(M)$ by
$\langle G^\ret_P\mu,h\rangle=\langle\mu,G^\adv_Ph\rangle$, $h\in C_c^\infty(M)$, with $PG^\ret_P\mu=\mu$,
$\supp G^\ret_P\mu\subset J^+(\supp\mu)$ and $G^\ret_PPU=U$ for $U\in\E'(M)$; likewise for $G^\adv_P$. (The extension of
the Green operators to distributions with past compact or future compact support, with these properties, and the
uniqueness statement below are also stated in \cite[Lemma~4.1 and Corollary~4.2]{Bar15}, in the numbering of the arXiv
version, for the class of Green-hyperbolic operators, which contains the normally hyperbolic ones.) We write
$G^\ret_\sg=G^\ret_{\Box_\sg}$ and $G^\adv_\sg=G^\adv_{\Box_\sg}$.

\emph{Uniqueness for distributions} \cite[Theorem~3.1.1, p.~67]{BGP}. A distribution $v$ on $M$ with $Pv=0$ whose support
is past compact (that is, $\supp v\cap J^-(p)$ is compact for every $p$) or future compact vanishes. (The hypotheses of
that theorem, namely the absence of causal loops, the closedness of $\le$ and the finiteness and continuity of the time
separation, hold on globally hyperbolic manifolds; see \textup{(F4)} and \cite[Proposition~1.3.15, p.~24]{BGP}.) Consequently, a
distribution $v$ with $Pv=0$ which vanishes on a neighbourhood of a Cauchy hypersurface $\Sigma$ vanishes identically:
the restrictions of $v$ to $I^+(\Sigma)$ and to $I^-(\Sigma)$, extended by zero, are solutions with past compact and with
future compact support, respectively.
\item[\textup{(F8)}] \emph{Gauss lemma} \cite[Lemma~5.1, p.~127]{ONeill}: $\sg(d(\exp_y)_w(w),d(\exp_y)_w(\xi))=\sg(w,\xi)$
for $w\ne0$ in the domain of $\exp_y$ and $\xi\in T_yM\cong T_w(T_yM)$.
\end{itemize}

\subsection{Equivalent forms of the data}\label{ssec:dataforms}
We formulate the equivalences for operators with potentials, so that they apply to both main theorems. Assume
\textup{(S)}, let $q,q'\in C^\infty(M)$ be real-valued with $q=q'$ on $O$, and let $P=\Box_g+q$, $P'=\Box_{g'}+q'$. (For
Theorem~\ref{thm:main}, $q=q'=0$; for Theorem~\ref{thm:pot}, $g=g'$.) Let
\[
C_P(O)=\{u|_O:\ u\in C^\infty(M),\ \supp(Pu)\cap W=\emptyset\},
\]
and $\Lret_Pf=(G^\ret_Pf)|_O$, $\Ladv_Pf=(G^\adv_Pf)|_O$ for $f\in C_c^\infty(O)$. This implies that $C_{\Box_g}(O)=C_g(O)$ and $C_{\Box_g+q}(O)=C_{g,q}(O)$.

\begin{proposition}[Equivalent forms of the data]\label{prop:data}
In this situation the following are equivalent:
\begin{itemize}
\item[\textup{(i)}] $\Lret_P=\Lret_{P'}$ on $C_c^\infty(O)$;
\item[\textup{(ii)}] $\Ladv_P=\Ladv_{P'}$ on $C_c^\infty(O)$;
\item[\textup{(iii)}] $C_P(O)=C_{P'}(O)$.
\end{itemize}
If they hold, then $(G^\ret_P\mu)|_O=(G^\ret_{P'}\mu)|_O$ and $(G^\adv_P\mu)|_O=(G^\adv_{P'}\mu)|_O$ for every $\mu\in\E'(O)$.
\end{proposition}
\begin{proof}
(i)$\Leftrightarrow$(ii): by \textup{(F7)}, $\int_O(\Lret_Pf)h\,dV=\int_Of(\Ladv_Ph)\,dV$ for $f,h\in C_c^\infty(O)$, and the
volume densities of $g$ and $g'$ coincide on $O$. For the last statement let $h\in C_c^\infty(O)$; then
$\langle G^\ret_P\mu,h\rangle=\langle\mu,G^\adv_Ph\rangle=\langle\mu,G^\adv_{P'}h\rangle=\langle G^\ret_{P'}\mu,h\rangle$, because
$G^\adv_Ph=G^\adv_{P'}h$ on $O\supset\supp\mu$ by \textup{(ii)}; the advanced case is the same with \textup{(i)}.

(i)$\Rightarrow$(iii). Let $u\in C^\infty(M)$, $Pu=f$, $\supp f\cap W=\emptyset$; then $f=0$ on an open set $N_1\supset W$.
Choose $\chi\in C_c^\infty(M)$ with $\chi=1$ on a neighbourhood of $W$, and shrink $N_1$ so that $\chi=1$ on $N_1$. Then
$F:=P(\chi u)\in C_c^\infty(M)$ vanishes on $N_1$, so $F\in C_c^\infty(O)$, and $\chi u=G^\ret_PF$. Put $v=G^\ret_{P'}F$; by
(i), $v=\chi u$ on $O$. Define $\tilde u=u$ on $O$ and $\tilde u=v$ on $N_1$; on $O\cap N_1$ both equal $u$. Then
$\tilde u\in C^\infty(M)$, $P'\tilde u=Pu=f$ on $O$ and $P'\tilde u=F=0=f$ on $N_1$. Hence $u|_O=\tilde u|_O\in C_{P'}(O)$. The
other inclusion follows by exchanging the roles.

(iii)$\Rightarrow$(i). Let $f\in C_c^\infty(O)$ and $u=G^\ret_Pf$. Since $\supp(Pu)\cap W=\emptyset$, there is
$\tilde u\in C^\infty(M)$ with $\tilde u=u$ on $O$ and $\supp(P'\tilde u)\cap W=\emptyset$; then $P'\tilde u=f$ (on $O$ both
sides equal $Pu$, and near $W$ both vanish). Let $\vartheta'$ be a Cauchy temporal function of $(M,g')$, $K=W\cup\supp f$,
$c<\min_K\vartheta'$ and $\Sigma=\{\vartheta'=c\}\subset O$. Then $\Sigma\cap J^+_{g'}(K)=\emptyset$, and also
$\Sigma\cap J^+_g(\supp f)=\emptyset$: a $g$-causal curve from $y\in\supp f$ to $x\in\Sigma$ is $g'$-causal after its last
point $w$ in $W$ (or from $y$ on, if it does not meet $W$), and $\vartheta'(x)\ge\vartheta'(w)>c$ (respectively
$\vartheta'(x)\ge\vartheta'(y)>c$) is a contradiction. As $J^+_{g'}(K)$ and $J^+_g(\supp f)$ are closed, $\tilde u=u$ and
$G^\ret_{P'}f$ vanish near $\Sigma$; the difference $\tilde u-G^\ret_{P'}f$ solves the homogeneous equation for $P'$, and by
\textup{(F7)} it vanishes. So $\Lret_{P'}f=\tilde u|_O=\Lret_Pf$.
\end{proof}

\subsection{Transfer of solutions and solution coordinates}
\begin{lemma}[Transfer of solutions]\label{lem:transfer}
Assume \textup{(S)} and \textup{(D)}. For every $v'\in C^\infty(M)$ with $\Box_{g'}v'=0$ there is a unique $v\in C^\infty(M)$
with $\Box_gv=0$ and $v=v'$ on $O$. We write this correspondence of $v$ and $v'$ as $v=\sT v'$.
\end{lemma}
\begin{proof}
Choose $\chi\in C_c^\infty(M)$ with $\chi=1$ near $W$. Then $f:=\Box_{g'}(\chi v')\in C_c^\infty(O)$ and
$G^\ret_{g'}f=\chi v'$. Put $v=(1-\chi)v'+G^\ret_gf$. Since $(1-\chi)v'$ is supported in $O$,
$\Box_gv=\Box_{g'}((1-\chi)v')+f=\Box_{g'}v'=0$, and on $O$, $v=(1-\chi)v'+\Lret_{g'}f=v'$ by Proposition~\ref{prop:data}.

Next, let us prove uniqueness. 
If $\psi$ is a Cauchy temporal function of $(M,g)$ and $c>\max_W\psi$, then $\{\psi=c\}\subset O$ is a Cauchy
hypersurface, and a solution of $\Box_gv=0$ vanishing on $O$ vanishes by \textup{(F7)}.
\end{proof}

\begin{lemma}[Solution coordinates]\label{lem:coord}
Let $(M,\sg)$ be globally hyperbolic and $K\subset M$ compact. There are $m\in\mathbb N$, functions
$v'_1,\dots,v'_m\in C^\infty(M)$ with $\Box_\sg v'_i=0$, and an open set $N'\supset K$ such that
$\mathbf v'=(v'_1,\dots,v'_m)\colon N'\to\R^m$ is an immersion.
\end{lemma}
\begin{proof}
Let $p\in K$, let $\Sigma$ be the level set through $p$ of a Cauchy temporal function \textup{(F6)}, $\nu$ its unit normal,
and $\zeta\in T_p^*M$. Choose $h_0,h_1\in C_c^\infty(\Sigma)$ with $dh_0(p)=\zeta|_{T_p\Sigma}$ and $h_1(p)=\zeta(\nu)$. The solution
$v'$ of $\Box_\sg v'=0$ with Cauchy data $(h_0,h_1)$ on $\Sigma$ \textup{(F7)} has $dv'(p)=\zeta$. Taking $\zeta$ in a basis of
$T^*_pM$ gives $n+1$ solutions whose differentials are linearly independent at $p$, hence in a neighbourhood of $p$. Cover $K$
by finitely many such neighbourhoods and collect the solutions.
\end{proof}

\subsection{The trapped parts of the exterior}\label{ssec:hull}
Recall Definition~\ref{def:shadow}.

\begin{lemma}[Properties of $O_+$]\label{lem:hull}
Let $(M,\sg)$ be globally hyperbolic, $W\subset M$ compact and $O=M\setminus W$.
\begin{itemize}
\item[\textup{(a)}] $O_+$ is open, and if $c\colon[0,T)\to O$ is a future-inextendible timelike curve, then
$c([0,T))\subset O_+$. Consequently $W_+$ is closed, and every $x\in O_+$ is the initial point of a future-inextendible
timelike curve contained in $O_+$. Moreover, then hypothesis \textup{(E)} holds for the pair $(W_+,O_+)$ whenever $W_+$ is compact.
\item[\textup{(b)}] $O\setminus J^-(W)\subset O_+$, or equivalently, $S_+\subset J^-(W)$.
\item[\textup{(c)}] Let $\psi$ be a Cauchy temporal function. The set $W_+$ is compact if and only if
$\{\psi\le c\}\subset O_+$ for some $c\in\R$. This holds if, for some $c<\min_W\psi$, the compact set
$\{\psi=c\}\cap J^-(W)$ is contained in $O_+$.
\item[\textup{(d)}] $S_+$ is relatively compact in $M$ if and only if $W_+$ is compact.
\end{itemize}
The corresponding statements hold for $O_-$, $S_-$, $W_-$ with the time orientation reversed.
\end{lemma}
\begin{proof}
(a) The second statement holds, since the restriction of $c$ to $[t,T)$ is a future-inextendible timelike curve in $O$
starting at $c(t)$. Let $x\in O_+$ with curve $c$. Choose $t_0\in(0,T)$ such that $c$ is smooth on $[0,t_0]$ and $c([0,t_0])$
lies in a coordinate chart contained in $O$, with coordinates in which $x=0$; here $c(t_0)\ne x$, since there are no
closed causal curves. Let $\chi$ be a smooth function with compact support in the chart, $\chi=1$ near $x$ and
$\chi=0$ near $c(t_0)$. For $v\in\R^{1+n}$ define, in the coordinates, $c_v(t)=c(t)+\chi(c(t))\,v$ for $t\in[0,t_0]$. Then
$c_v(0)=v$, $c_v(t_0)=c(t_0)$, and $c_v\to c$ in $C^1([0,t_0])$ as $v\to0$. Since $c([0,t_0])$ is a compact subset of the open
set $O$ and $\dot c$ is future-directed timelike on $[0,t_0]$, the curve $c_v$ is contained in $O$ and is future-directed
timelike for all sufficiently small $v$. Following $c_v$ and then $c|_{[t_0,T)}$ we see that the point with coordinates $v$
belongs to $O_+$. Hence $O_+$ is open. The remaining statements of (a) follow.

(b) Let $x\in O\setminus J^-(W)$. The integral curve of $N_\psi$ \textup{(F6)} starting at $x$ is a future-inextendible
timelike curve. It does not meet $W$, since $x\le w$ for each of its points $w$. Hence $x\in O_+$.

(c) If $W_+$ is compact and $c<\min_{W_+}\psi$, then $\{\psi\le c\}\subset O_+$. Conversely, if $\{\psi\le c\}\subset O_+$, then
by (b), $W_+\subset\{\psi\ge c\}\cap J^-(W)=J^+(\Sigma_c)\cap J^-(W)$ with $\Sigma_c=\{\psi=c\}$, which is compact by
\textup{(F4)}; as $W_+$ is closed, it is compact. Now let $c<\min_W\psi$ with $\Sigma_c\cap J^-(W)\subset O_+$.
We observe that the set $\Sigma_c\cap J^-(W)$ is
compact by \textup{(F4)}. Let $\psi(x)\le c$. The integral curve of $N_\psi$ from $x$ reaches $\Sigma_c$ at a point $x_1$, and
up to $x_1$ it lies in $\{\psi\le c\}\subset O$. If $x_1\in J^-(W)$, then $x_1\in O_+$ by assumption. Indeed, otherwise we would have
$x_1\in O_+$ by (b). Following this curve up to $x_1$ and then a future-inextendible timelike curve in $O$ starting at $x_1$
shows that $x\in O_+$. Thus $\{\psi\le c\}\subset O_+$.

(d) $W_+=W\cup S_+$ is closed by (a) and $W$ is compact.
\end{proof}

By Lemma~\ref{lem:hull}(d), hypothesis \textup{(H)} says that $W_+$ is compact or $W_-$ is compact.

\section{Geometry of first arrivals}\label{sec:geom}

In this section $(M,\sg)$ is globally hyperbolic and all causal notions refer to the Lorentzian metric $\sg$.

\begin{definition}[First-arrival geodesics]\label{def:firstarrival}
A future-directed null geodesic $\sigma\colon[0,b]\to M$ is a \emph{first-arrival geodesic} if
$\sigma(b)\notin I^+(\sigma(0))$.
\end{definition}

If $\sigma$ is a first-arrival geodesic, then $\sigma(t)\in\Ehor^+(\sigma(0))$ for all $t\in[0,b]$, since
$\sigma(0)\ll\sigma(t)\le\sigma(b)$ implies $\sigma(0)\ll\sigma(b)$.

Let $\cE\colon\Omega_{\exp}\to M\times M$, $\cE(y,w)=(y,\exp_yw)$, be defined on the (open) domain $\Omega_{\exp}\subset TM$
of the extended exponential map. As we see below, Lemmas~\ref{lem:Q} and \ref{lem:emission} 
are variants of
\cite[Lemma~5.1 and Proposition~5.2]{KLU18} for a Lorentzian metric with the reversed time orientation, see Section~\ref{ssec:klu}.

\begin{lemma}[The local world function along a first-arrival geodesic]\label{lem:Q}
Let $\sigma\colon[0,b]\to M$ be a first-arrival geodesic (see Definition~\ref{def:firstarrival}), that is, a future-directed
null geodesic with
\begin{equation}\label{eq:firstarr}
\sigma(b)\notin I^+(\sigma(0)),
\end{equation}
and put $y_0=\sigma(0)$, $v_0=\dot\sigma(0)$. Let $0<t_1<t_2<b$ and $\cK_0=\{(y_0,\sigma(t)):t\in[t_1,t_2]\}$.
\begin{itemize}
\item[\textup{(a)}] For $0<t<b$ the map $\exp_{y_0}$ is nonsingular at $tv_0$, and $tv_0$ is the only future-directed causal
vector $w\in T_{y_0}M$ with $\exp_{y_0}w=\sigma(t)$.
\item[\textup{(b)}] There are an open neighbourhood $\cU$ of $\{(y_0,tv_0):t\in[t_1,t_2]\}$ in $TM$ and an open
neighbourhood $\cU'$ of $\cK_0$ in $M\times M$ such that $\cE\colon\cU\to\cU'$ is a diffeomorphism, every causal vector in
$\cU$ is future-directed, and the smooth function
\[
Q\colon\cU'\to\R,\qquad Q(y,p)=\sg_y(w,w)\quad\text{with }(y,w)=(\cE|_{\cU})^{-1}(y,p),
\]
has the following properties for $(y,p)\in\cU'$:
\[
p\in J^+(y)\iff Q(y,p)\le0,\qquad p\in I^+(y)\iff Q(y,p)<0 .
\]
\item[\textup{(c)}] Let $c(r)=\exp_y(rw)$, $r\in[0,1]$, be the geodesic from $y$ to $p$ belonging to $(y,w)$. Then
\[
d_pQ(y,p)=2\sg(\dot c(1),\cdot),\qquad d_yQ(y,p)=-2\sg(\dot c(0),\cdot).
\]
\end{itemize}
\end{lemma}
\begin{proof}
(a) If $\exp_{y_0}$ were singular at $tv_0$ for some $0<t<b$, then $\sigma(t)$ would be conjugate to $y_0$ along $\sigma$ and
$\sigma(b)\in I^+(y_0)$ by \textup{(F3)}, contradicting \eqref{eq:firstarr}. Let $w$ be a future-directed causal vector with
$\exp_{y_0}w=\sigma(t)$. The geodesic $r\mapsto\exp_{y_0}(rw)$, $r\in[0,1]$, followed by $\sigma|_{[t,b]}$ is a causal curve
from $y_0$ to $\sigma(b)$. By \eqref{eq:firstarr} and \textup{(F2)} it is a null pregeodesic; so its first part is a null
geodesic which arrives at $\sigma(t)$ with a velocity positively proportional to $\dot\sigma(t)$, i.e.\
$\exp_{y_0}(rw)=\sigma(t-\kappa(1-r))$ for some $\kappa>0$ (if $t-\kappa<0$, $\sigma$ denotes the extended geodesic). Then
$\sigma(t-\kappa)=y_0=\sigma(0)$, and since there are no closed causal curves, $\kappa=t$ and $w=tv_0$.

(b) By (a) and the inverse function theorem, $\cE$ is a local diffeomorphism at each point $(y_0,tv_0)$, $t\in[t_1,t_2]$, and it
is injective on this compact set. Hence it is injective on a neighbourhood of this set, and we obtain $\cU$, $\cU'$ with
$\cE\colon\cU\to\cU'$ a diffeomorphism. 
By making $\cU$ smaller, if necessary,
we may assume that $\cU$ does not meet the zero section and that every causal vector in $\cU$ is
future-directed (the vectors $tv_0$, $t\ge t_1>0$, are future-directed null, and the set of past-directed causal vectors is
closed in $TM$ minus the zero section).

Let $(y,p)\in\cU'$, $(y,w)=\cE^{-1}(y,p)$. If $Q(y,p)\le0$, then $w$ is causal, hence future-directed, and
$p=\exp_yw\in J^+(y)$. We claim that, after shrinking $\cU'$, and $\cU$ accordingly, the converse holds. Otherwise there are
$(y_k,p_k)\in\cU'$ with $(y_k,p_k)\to(y_0,\sigma(t_*))$, $t_*\in[t_1,t_2]$, $p_k\in J^+(y_k)$ and $Q(y_k,p_k)>0$. Since
$\sigma(t_*)\ne y_0$, we have $p_k\ne y_k$ for large $k$, and by \textup{(F5)} there are future-directed causal vectors $w_k\in T_{y_k}M$ with $\exp_{y_k}w_k=p_k$. Fix a Riemannian metric
and write $w_k=\lambda_k\hat w_k$ with $|\hat w_k|=1$; pass to a subsequence with $\hat w_k\to\hat w$, a future-directed causal
unit vector at $y_0$. The geodesic segments $r\mapsto\exp_{y_k}(r\hat w_k)$, $r\in[0,\lambda_k]$, lie in the compact set
$K_\ast=J^+(\overline Y)\cap J^-(\overline P)$, where $\overline Y,\overline P$ are compact neighbourhoods of $y_0$ and
$\sigma(t_*)$ \textup{(F4)}. If $\lambda_k$ were unbounded, then (along a subsequence) for every $r$ in the maximal domain
$[0,r_{\max})$ of $r\mapsto\exp_{y_0}(r\hat w)$ we would get $\exp_{y_0}(r\hat w)=\lim\exp_{y_k}(r\hat w_k)\in K_\ast$, so a
future-inextendible causal geodesic would be contained in $K_\ast$, contradicting \textup{(F1)}. Hence, for a subsequence,
$\lambda_k\to\lambda$. The same argument shows $\lambda<r_{\max}$ (if $\lambda\ge r_{\max}$, every $r<r_{\max}$ is smaller
than $\lambda_k$ for large $k$). So $\lambda\hat w$ lies in the domain of $\exp_{y_0}$ and
$\exp_{y_0}(\lambda\hat w)=\lim p_k=\sigma(t_*)\ne y_0$; thus $\lambda>0$ and, by (a),
$\lambda\hat w=t_*v_0$. So $(y_k,w_k)\to(y_0,t_*v_0)$, $(y_k,w_k)\in\cU$ for large $k$, and by the injectivity of
$\cE$ on $\cU$, $(y_k,w_k)=\cE^{-1}(y_k,p_k)$. Then $Q(y_k,p_k)=\sg(w_k,w_k)\le0$, a contradiction. This proves the first
equivalence.

To prove the second equivalence, observe that $\{p:Q(y,p)<0\}$ is an open subset of $J^+(y)$. Hence contained in $\inte J^+(y)=I^+(y)$ \textup{(F4)}.
Conversely, if $Q(y,p)=0$, then $d_pQ(y,p)\ne0$ by (c) (whose proof below uses only \textup{(F8)} and the fact that
$\cE\colon\cU\to\cU'$ is a diffeomorphism), so $p$ is a limit of points $p'$ with $(y,p')\in\cU'$, $Q(y,p')>0$,
which are not in $J^+(y)$. 
Thus, $p\notin\inte J^+(y)=I^+(y)$.

(c) For fixed $y$, $Q(y,\exp_yw)=\sg(w,w)$ for $(y,w)\in\cU$; differentiating in the direction $\xi\in T_w(T_yM)$ and using
\textup{(F8)}, $d_pQ\,(d(\exp_y)_w\xi)=2\sg(w,\xi)=2\sg(d(\exp_y)_w w,d(\exp_y)_w\xi)$, and $d(\exp_y)_ww=\dot c(1)$; since
$d(\exp_y)_w$ is invertible for $(y,w)\in\cU$, this is the first formula. For the derivative in $y$, let
$\tilde w(y,p)=-\dot c(1)\in T_pM$. The point $\tilde w(y,p)$ depends smoothly on $(y,p)\in\cU'$, and $\exp_p\tilde w(y,p)=y$,
$\sg(\tilde w,\tilde w)=Q(y,p)$. Differentiating $\exp_p\tilde w(y,p)=y$ with respect to $y$ gives
$d(\exp_p)_{\tilde w}\circ d_y\tilde w=\id_{T_yM}$. Hence, for $X\in T_yM$, by \textup{(F8)},
\[
d_yQ(X)=2\sg(\tilde w,d_y\tilde w\,X)=2\sg\bigl(d(\exp_p)_{\tilde w}\tilde w,d(\exp_p)_{\tilde w}d_y\tilde w\,X\bigr)
=2\sg\bigl(d(\exp_p)_{\tilde w}\tilde w,X\bigr),
\]
and $d(\exp_p)_{\tilde w}\tilde w=-\dot c(0)$.
\end{proof}

\begin{lemma}[The emission-time function]\label{lem:emission}
In the situation of Lemma~\ref{lem:Q}, let $\mu\colon(-\eta_0,\eta_0)\to M$ be a smooth future-directed timelike curve with
$\mu(0)=y_0$. There are $\eta\in(0,\eta_0)$, an open neighbourhood $\cT$ of $\sigma([t_1,t_2])$ and
$\varphi\in C^\infty(\cT)$ with values in $(-\eta,\eta)$ such that:
\begin{itemize}
\item[\textup{(i)}] $\varphi$ is eikonal of future type on $\cT$, $\varphi(\sigma(t))=0$ and
$Z_{\sg,\varphi}(\sigma(t))=\lambda(t)\dot\sigma(t)$ with $\lambda(t)>0$, for $t\in[t_1,t_2]$;
\item[\textup{(ii)}] for all $s\in(-\eta,\eta)$: $J^+(\mu(s))\cap\cT=\{x\in\cT:\varphi(x)\ge s\}$;
\item[\textup{(iii)}] for every $t\in[t_1,t_2]$ and every neighbourhood $\cC$ of $\sigma([0,t])$ there is a neighbourhood
$\cC_1$ of $\sigma(t)$ such that every $x\in\cC_1\cap\cT$ with $\varphi(x)=0$ is the endpoint of a null geodesic segment which
starts at $y_0$ and is contained in $\cC$.
\end{itemize}
\end{lemma}
\begin{proof}
Let $G(s,p)=Q(\mu(s),p)$, defined for $(\mu(s),p)\in\cU'$. Then $G(0,\sigma(t))=\sg(tv_0,tv_0)=0$ and, by
Lemma~\ref{lem:Q}(c), $\partial_sG(0,\sigma(t))=-2\sg(tv_0,\dot\mu(0))>0$ for $t\in[t_1,t_2]$, because $v_0$ is future-directed
null and $\dot\mu(0)$ future-directed timelike. By compactness there are $\eta>0$ and an open neighbourhood $\cT$ of
$\sigma([t_1,t_2])$ such that $(\mu(s),p)\in\cU'$ and $\partial_sG(s,p)>0$ for $|s|<\eta$, $p\in\cT$, and such that for every
$p\in\cT$ the function $G(\cdot,p)$ has a zero $\varphi(p)\in(-\eta,\eta)$. The zero is unique, $\varphi$ is smooth by the
implicit function theorem, $\varphi(\sigma(t))=0$, and
\begin{equation}\label{eq:Gmon}
G(s,p)\le0\iff s\le\varphi(p)\qquad(|s|<\eta,\ p\in\cT).
\end{equation}
This proves Statement (i).

Statement (ii) follows from \eqref{eq:Gmon} and Lemma~\ref{lem:Q}(b). Differentiating $G(\varphi(p),p)=0$ and using
Lemma~\ref{lem:Q}(c),
\[
d\varphi(p)=-\frac{d_pQ(\mu(\varphi(p)),p)}{\partial_sG(\varphi(p),p)}=-\frac{2\,\sg(\dot c(1),\cdot)}{\partial_sG(\varphi(p),p)},
\]
where $c$ is the geodesic from $\mu(\varphi(p))$ to $p$ belonging to the branch $\cU$. The curve $c$ is a null geodesic as 
$Q=0$, and it is
future-directed. Hence $\sg(d\varphi,d\varphi)=0$, $d\varphi\ne0$, and $-\grad\varphi$ is a positive multiple of $\dot c(1)$:
$\varphi$ is eikonal function of future type, and for $p=\sigma(t)$ the geodesic $c$ is $\sigma|_{[0,t]}$ reparametrized, 
which gives (i).
This proves Statement (ii).

Next, we prove Statement (iii). 
If $x\in\cT$, $\varphi(x)=0$, then $x=\exp_{y_0}w$ with $(y_0,w)\in\cU$ null, and $w\to tv_0$ as $x\to\sigma(t)$
(continuity of $\cE^{-1}$); the segments $r\mapsto\exp_{y_0}(rw)$, $r\in[0,1]$, then converge uniformly to
$\sigma|_{[0,t]}$.
\end{proof}

\begin{lemma}[First-arrival geodesics through a given point]\label{lem:exist}
Let $(M,\sg)$ be globally hyperbolic, $O\subset M$ open, $p_0\in M\setminus O$ and $y\in O\cap\Ehor^-(p_0)$. Then there
are $b>1$, $t_1\in(0,1)$ and a future-directed null geodesic $\sigma\colon[0,b]\to M$ with
\[
\sigma(1)=p_0,\qquad \sigma(b)\notin I^+(\sigma(0)),\qquad \sigma([0,t_1])\subset O ,
\]
and $y\le\sigma(0)$. More precisely, there is a null geodesic $\tilde\sigma\colon[0,1]\to M$ from $y$ to $p_0$, and for
every $t_a\in(0,1)$ with $\tilde\sigma([0,t_a])\subset O$ the geodesic $\sigma$ can be chosen as a reparametrization of an
extension of $\tilde\sigma|_{[t_a,1]}$, with $\sigma(0)=\tilde\sigma(t_a)$.
\end{lemma}
\begin{proof}
\emph{Step 1.} We have $y\ne p_0$, since $y\in O$. By \textup{(F5)} and \textup{(F2)} there is a null geodesic
$\tilde\sigma\colon[0,1]\to M$ from $y$ to $p_0$. Let $t_a\in(0,1)$ with $\tilde\sigma([0,t_a])\subset O$, choose
$t_b\in(t_a,1)$ with $\tilde\sigma([0,t_b])\subset O$, and put $y_0=\tilde\sigma(t_a)$. We extend $\tilde\sigma$ as a
geodesic to an interval $[0,1+\varepsilon_0)$.

\emph{Step 2.} We claim that $\tilde\sigma(1+\varepsilon)\notin I^+(y_0)$ for some $\varepsilon\in(0,\varepsilon_0)$. 
To prove this using a contrapositive argument, suppose that no such $\varepsilon$ exists. 
Then there are $\varepsilon_k\downarrow0$ and, by \textup{(F5)},
future-directed timelike vectors $w_k\in T_{y_0}M$ with $\exp_{y_0}w_k=\tilde\sigma(1+\varepsilon_k)$. As in the proof of
Lemma~\ref{lem:Q}(b) (the geodesic segments $r\mapsto\exp_{y_0}(rw_k)$, $r\in[0,1]$, lie in the compact set
$J^+(y_0)\cap J^-(\tilde\sigma(1+\varepsilon_1))$), a subsequence converges, $w_k\to w$, with $w$ in the domain of
$\exp_{y_0}$, future-directed causal, and $\exp_{y_0}w=p_0$. The curve
$\tilde\sigma|_{[0,t_a]}$ followed by $r\mapsto\exp_{y_0}(rw)$ is a causal curve from $y$ to $p_0\notin I^+(y)$, so by
\textup{(F2)} it is a null pregeodesic, and as in the proof of Lemma~\ref{lem:Q}(a) this gives
$w=w_0:=(1-t_a)\dot{\tilde\sigma}(t_a)$. Now $w_k$ and $\hat w_k:=(1+\varepsilon_k-t_a)\dot{\tilde\sigma}(t_a)$ are different
vectors (one timelike, one null), both converge to $w_0$, and $\exp_{y_0}w_k=\exp_{y_0}\hat w_k$. Hence $\exp_{y_0}$ is not
injective in any neighbourhood of $w_0$, so it is singular at $w_0$: $p_0$ is conjugate to $y_0$ along $\tilde\sigma$. Then
$y_0=\tilde\sigma(t_a)$ is conjugate to $p_0$ along the reversed geodesic from $p_0$ to $y=\tilde\sigma(0)$, and lies strictly
before its endpoint; by \textup{(F3)} with reversed time orientation, $y\in I^-(p_0)$. 
This is in contradiction
with our assumption and thus a claimed $\varepsilon$ exists.

\emph{Step 3.} With $\varepsilon$ from Step 2 put $\sigma(t)=\tilde\sigma(t_a+t(1-t_a))$, $b=1+\varepsilon/(1-t_a)$, and
$t_1=(t_b-t_a)/(1-t_a)$. Then $\sigma(0)=y_0\ge y$, $\sigma(1)=p_0$, $\sigma(b)=\tilde\sigma(1+\varepsilon)\notin I^+(y_0)$ and
$\sigma([0,t_1])=\tilde\sigma([t_a,t_b])\subset O$.
\end{proof}

\begin{lemma}[The boundary of the causal past reaches the exterior]\label{lem:reach}
Let $(M,\sg)$ be globally hyperbolic, $W\subset M$ compact, $O=M\setminus W$ and $p_0\in W$. Then
$O\cap\Ehor^-(p_0)\ne\emptyset$ in each of the following cases:
\begin{itemize}
\item[\textup{(a)}] every $x\in O$ is the initial point of a future-inextendible timelike curve contained in $O$ (see hypothesis
\textup{(E)});
\item[\textup{(b)}] the Cauchy hypersurfaces of $(M,\sg)$ are not compact.
\end{itemize}
\end{lemma}
\begin{proof}
(a) Suppose $O\cap\Ehor^-(p_0)=\emptyset$. Then $O$ is the union of the disjoint open sets
$O\cap I^-(p_0)$ and $O\setminus J^-(p_0)$, see \textup{(F4)}. If $y\in O\cap I^-(p_0)$, the curve $c$ given by \textup{(E)} starts
at $y$, is connected and contained in $O$, hence contained in $O\cap I^-(p_0)$ (it cannot jump to $O \setminus J^-(p_0)$ by connectedness). As the curve $c$ is 
future-directed, it is also contained
in $J^+(y)$. Thus $c$ lies in the set $J^+(y)\cap J^-(p_0)$, which is compact by \textup{(F4)}. This contradicts \textup{(F1)}. So $O\cap I^-(p_0)=\emptyset$, i.e.\ $I^-(p_0)\subset W$. But a
past-inextendible timelike curve starting at $p_0$ lies in $I^-(p_0)\cup\{p_0\}\subset W$ (such curves exist, e.g.\ take a maximal past-directed integral curve of the gradient of a Cauchy temporal function), again contradicting \textup{(F1)}.

(b) Let $\psi$ be a Cauchy temporal function \textup{(F6)}, $c<\min_W\psi$ and $\Sigma_c=\{\psi=c\}\subset O$. The set $\Sigma_c$ 
is connected
and not compact. The set $A=\Sigma_c\cap J^-(p_0)$ is compact by \textup{(F4)}. Hence $A\ne\Sigma_c$, and $A$ is closed in
$\Sigma_c$. It contains the set $\Sigma_c\cap I^-(p_0)$, which is open in $\Sigma_c$ and nonempty, since a past-inextendible
timelike curve starting at $p_0$ meets $\Sigma_c$ by \textup{(F6)}. As $\Sigma_c$ is connected, $A$ is not open in $\Sigma_c$.
Let $y\in A$ be a point which is not an interior point of $A$ relative to $\Sigma_c$. Then $y\notin I^-(p_0)$, so
$y\in\Ehor^-(p_0)\cap O$.
\end{proof}

\begin{lemma}[The admissible directions form an open set]\label{lem:open}
Let $(M,\sg)$ be globally hyperbolic, $O\subset M$ open and $p_0\in M\setminus O$. Let $\cV(p_0)$ be the set of
future-directed null vectors $\zeta\in T_{p_0}M$ such that the geodesic $\sigma_\zeta(t)=\exp_{p_0}((t-1)\zeta)$ is defined on
an interval $[0,b]$, $b>1$, and satisfies $\sigma_\zeta(b)\notin I^+(\sigma_\zeta(0))$ and $\sigma_\zeta([0,t_1])\subset O$ for
some $t_1\in(0,1)$. Then $\cV(p_0)$ is an open subset of the future null cone of $T_{p_0}M$, and it is nonempty if
$O\cap\Ehor^-(p_0)\ne\emptyset$.
\end{lemma}
\begin{proof}
If $O\cap\Ehor^-(p_0)\ne\emptyset$, then $\dot\sigma(1)\in\cV(p_0)$ for the geodesic $\sigma$ of Lemma~\ref{lem:exist}.
Let $\zeta_0\in\cV(p_0)$, $\sigma=\sigma_{\zeta_0}$ with $b$, $t_1$ as in the
definition, fix $t_2\in(1,b)$ and let $\cU,\cU',Q$ be as in Lemma~\ref{lem:Q} for $\sigma$ and $[t_1,t_2]$. 
 Consider null vectors satisfying $\zeta\to\zeta_0$. Then, the geodesics $\sigma_\zeta$ are defined on $[0,t_2]$ and converge to $\sigma$ in $C^1([0,t_2])$. Hence,
for $\zeta$ close to $\zeta_0$ we have 
$\sigma_\zeta([0,t_1])\subset O$. With $y_\zeta=\sigma_\zeta(0)$ and $w_\zeta=\dot\sigma_\zeta(0)$ we have
$(y_\zeta,tw_\zeta)\in\cU$ for $t\in[t_1,t_2]$, so $(y_\zeta,\sigma_\zeta(t_2))=\cE(y_\zeta,t_2w_\zeta)\in\cU'$ and
$Q(y_\zeta,\sigma_\zeta(t_2))=\sg(t_2w_\zeta,t_2w_\zeta)=0$. By Lemma~\ref{lem:Q}(b),
$\sigma_\zeta(t_2)\notin I^+(\sigma_\zeta(0))$. Thus $\zeta\in\cV(p_0)$ (with $b=t_2$).
\end{proof}

\begin{lemma}[Null covectors in an open set span]\label{lem:spanalg}
Let $\sg_p$ be a Lorentzian scalar product on a real vector space $T$ of dimension $1+n$, $n\ge2$, and let $\cC$ be a nonempty
open subset of the null cone $\{\xi\in T^*\setminus0:\sg_p(\xi,\xi)=0\}$. Then $\cC$ contains a basis of $T^*$, and
$\{\sg_p\}\cup\{\xi\otimes\xi:\xi\in\cC\}$ spans the space $\Sym T^*$ of symmetric bilinear forms on $T$. In particular there
is a finite subset of $\cC$ with both properties.
\end{lemma}
\begin{proof}
Choose an orthonormal basis, so that null covectors are $\lambda(1,\omega)$, $\lambda\ne0$, $\omega\in \mathbb S^{n-1}$. Let $h$ be a
symmetric contravariant $2$-tensor with $h(\xi,\xi)=0$ for all $\xi\in\cC$ and $h^{ab}(\sg_p)_{ab}=0$. The function
$\omega\mapsto h^{00}+2h^{0j}\omega_j+h^{jk}\omega_j\omega_k$ is real-analytic on the connected manifold $\mathbb S^{n-1}$ and vanishes on
a nonempty open subset, hence everywhere. Its odd part gives $h^{0j}=0$, and then $h^{jk}\omega_j\omega_k=-h^{00}$ on
 $\mathbb S^{n-1}$ gives $h^{jk}=-h^{00}\delta^{jk}$. So $h=-h^{00}\sg_p^{-1}$, and $h^{ab}(\sg_p)_{ab}=-(n+1)h^{00}=0$ gives $h=0$.
Hence the annihilator of the set is zero and the set spans the set  $T^*$. Similarly, if $X\in T$ satisfies $\xi(X)=0$ for all $\xi\in\cC$,
then $X^0+\omega\cdot X'=0$ on an open subset of $S^{n-1}$, so $X=0$.
\end{proof}

\section{Waves with a single front generated by exterior sources}\label{sec:waves}

In this section $(M,\sg)$ is globally hyperbolic, $q\in C^\infty(M)$ is real-valued and $P=\Box_\sg+q$. Distributions of
the form $u_s\,H(\varphi-s)$, with $\varphi$ eikonal and $u_s$ smooth, are called \emph{one-sided waves}.

\subsection{Calculus of conormal waves}
The two lemmas of this subsection are local: they hold for an arbitrary smooth Lorentzian metric $\sg$ and an arbitrary
real-valued smooth function $q$ on the open set under consideration, and global hyperbolicity is not used.

\begin{lemma}[Calculus of progressing waves]\label{lem:calc}
Let $\varphi$ be an eikonal function for $\sg$ on an open set $\cT$ and $Z=Z_{\sg,\varphi}$.
\begin{itemize}
\item[\textup{(a)}] For $u\in C^\infty(\cT)$ and $s\in\R$, in the sense of distributions on $\cT$,
\begin{equation}\label{eq:calcH}
P\bigl(u\,H(\varphi-s)\bigr)=H(\varphi-s)\,Pu+\bigl(2Zu+u\,\Box_\sg\varphi\bigr)\,\delta(\varphi-s).
\end{equation}
\item[\textup{(b)}] Let $B\in C^\infty(\cT\times\R)$, $B=B(x,r)$, and $u_s(x)=B(x,\varphi(x)-s)$. Then
\[
P\bigl(u_s\,H(\varphi-s)\bigr)=\bigl(2ZB(\cdot,0)+B(\cdot,0)\,\Box_\sg\varphi\bigr)\,\delta(\varphi-s)
+R(\cdot,\varphi-s)\,H(\varphi-s),
\]
where $R(x,r)=P_xB(x,r)+2Z_x\partial_rB(x,r)+(\Box_\sg\varphi)(x)\,\partial_rB(x,r)$.
\end{itemize}
\end{lemma}
\begin{proof}
For smooth $u$ and a smooth function $h$ of one variable,
\begin{equation}\label{eq:calch}
\Box_\sg(u\,h(\varphi))=h(\varphi)\Box_\sg u+h'(\varphi)(2Zu+u\,\Box_\sg\varphi)-h''(\varphi)\,u\,\sg(d\varphi,d\varphi),
\end{equation}
and the last term vanishes. (a) Apply \eqref{eq:calch} to smooth nondecreasing functions $h_\epsilon$ with
$h_\epsilon\to H(\cdot-s)$ pointwise and boundedly on $\R\setminus\{s\}$ and $h'_\epsilon\to\delta_s$. Then
$h_\epsilon(\varphi)\to H(\varphi-s)$ in $L^1_{\mathrm{loc}}$, and
$h'_\epsilon(\varphi)\to\delta(\varphi-s)$ in $\D'(\cT)$ by the continuity of $r\mapsto\int_{\{\varphi=r\}}F\,d\mu_r$; adding
$q\,u\,h_\epsilon(\varphi)$ and passing to the limit gives \eqref{eq:calcH}. (b) Since $Z\varphi=0$,
$Zu_s=(Z_xB)(x,\varphi-s)$, which equals $ZB(\cdot,0)$ on $\{\varphi=s\}$. By the chain rule,
\[
\Box_\sg\bigl[B(x,\varphi(x)-s)\bigr]=\bigl(\Box_{\sg,x}B+2Z_x\partial_rB+(\Box_\sg\varphi)\,\partial_rB
-\sg(d\varphi,d\varphi)\,\partial_r^2B\bigr)(x,\varphi(x)-s),
\]
and the last term vanishes; hence $Pu_s=R(\cdot,\varphi-s)$. Insert this in \eqref{eq:calcH}.
\end{proof}

\begin{lemma}[Consequences of the conormal form]\label{lem:transport}
Let $V\subset M$ be open, $\varphi\in C^\infty(V)$ eikonal for $\sg$, $\cJ$ an open interval with
$\varphi(V)\subset\cJ$, $u\in C^\infty(\cJ\times V)$, $u_s=u(s,\cdot)$, and assume $P(u_sH(\varphi-s))=0$ in $\D'(V)$ for
all $s\in\cJ$. Let $Z=Z_{\sg,\varphi}$. Then:
\begin{itemize}
\item[\textup{(a)}] $Pu_s=0$ on $\{\varphi\ge s\}$ and $2Zu_s+(\Box_\sg\varphi)u_s=0$ on $\{\varphi=s\}$;
\item[\textup{(b)}] there are $a,b\in C^\infty(\cJ\times V)$ with $Pu_s=(\varphi-s)\,a_s$, $a_s=0$ on $\{\varphi>s\}$, and
$2Zu_s+(\Box_\sg\varphi)u_s=(\varphi-s)\,b_s$.
\end{itemize}
\end{lemma}
\begin{proof}
By \eqref{eq:calcH}, $0=H(\varphi-s)Pu_s+(2Zu_s+u_s\Box_\sg\varphi)\,\delta(\varphi-s)$. The first term is a locally bounded
function and the second is a smooth density on the hypersurface $\{\varphi=s\}$, so both vanish: this is \textup{(a)} on
$\{\varphi>s\}$ and on $\{\varphi=s\}$, and on $\{\varphi\ge s\}$ by continuity. For \textup{(b)}, the map
$(s,z)\mapsto(y,z)$ with $y=\varphi(z)-s$ is a diffeomorphism of $\cJ\times V$ onto an open subset of $\R\times V$ whose
$z$-sections are intervals containing $0$. The smooth function $F=Pu_s$ vanishes for $y\ge0$, so $F=y\,\tilde a$ with
$\tilde a(y,z)=\int_0^1\partial_yF(ty,z)\,dt$ smooth and $\tilde a=0$ for $y>0$. The function $2Zu_s+(\Box_\sg\varphi)u_s$
vanishes for $y=0$ and is treated in the same way.
\end{proof}

\subsection{One-sided retarded waves}

\begin{lemma}[One-sided retarded waves]\label{lem:onesided}
Let $\sigma\colon[0,b]\to M$ be a future-directed null geodesic with $\sigma(b)\notin I^+(\sigma(0))$, and let $\mu$,
$t_1<t_2$, $\eta$, $\cT$, $\varphi$ be as in Lemmas~\ref{lem:Q} and \ref{lem:emission}, with $t_1<1<t_2$. Put
$p_0=\sigma(1)$, let $t_*\in(t_1,1)$ and let $\cN_*$ be an open neighbourhood of $\sigma(t_*)$. Then there are
$\theta\in C_c^\infty(\cN_*\cap\cT)$, $\theta\ge0$, an open neighbourhood $V'\subset\cT$ of $p_0$ and a function
$b_0\in C^\infty(V')$, $b_0>0$, all three independent of $q$, and a function $u\in C^\infty((-\eta,\eta)\times V')$,
$u_s=u(s,\cdot)$, such that the distributions
\[
F_s=\theta\,\delta(\varphi-s)\in\E'(\cN_*),\qquad |s|<\eta,
\]
have the following properties:
\begin{itemize}
\item[\textup{(i)}] $\supp F_s\subset\supp\theta\cap\{\varphi=s\}\subset J^+(\mu(s))$;
\item[\textup{(ii)}] $G^\ret_P F_s=u_s\,H(\varphi-s)$ on $V'$;
\item[\textup{(iii)}] $u_s=b_0>0$ on $\{\varphi=s\}\cap V'$;
\item[\textup{(iv)}] $V'\cap\supp\theta=\emptyset$, and $\supp\theta$ can be chosen inside any prescribed neighbourhood of
$\sigma(t_*)$.
\end{itemize}
\end{lemma}
\begin{proof}
\emph{Flow box.} Let $\varrho$ be a Cauchy temporal function \textup{(F6)} and $Z=Z_{\sg,\varphi}$ on $\cT$; then
$Z\varrho>0$, and $\hat Z=Z/(Z\varrho)$ satisfies $\hat Z\varrho=1$. By Lemma~\ref{lem:emission}(i), $\sigma|_{[t_1,t_2]}$ is a
reparametrized integral curve of $\hat Z$. Choose $t_1<t_{\mathrm{in}}<t_*<1<t_{\mathrm{out}}<t_{\mathrm{end}}<t_2$ and write
$\varrho_{\mathrm{in}}=\varrho(\sigma(t_{\mathrm{in}}))$, and similarly $\varrho_*$, $\varrho_0=\varrho(p_0)$,
$\varrho_{\mathrm{out}}$, $\varrho_{\mathrm{end}}$; these numbers are increasing in this order. Let
$r_{\mathrm{end}}=\varrho_{\mathrm{end}}-\varrho_{\mathrm{in}}$ and let $S$ be a small open neighbourhood of
$\sigma(t_{\mathrm{in}})$ in the hypersurface $\{\varrho=\varrho_{\mathrm{in}}\}\cap\cT$. If $S$ is small enough, the flow
$\beta(\bar x,r)=\mathrm{Fl}^{\hat Z}_r(\bar x)$ is defined on $S\times[0,r_{\mathrm{end}}]$ with values in $\cT$; it is an
injective immersion because $\varrho(\beta(\bar x,r))=\varrho_{\mathrm{in}}+r$. Let $\cB=\beta(S\times(0,r_{\mathrm{end}}))$,
an open subset of $\cT$.

\emph{Source and amplitudes.} Choose $S'$ open with compact closure in $S$, $\sigma(t_{\mathrm{in}})\in S'$, numbers
$0<a_1<\varrho_*-\varrho_{\mathrm{in}}<a_2<\varrho_0-\varrho_{\mathrm{in}}$, and $\theta\in C_c^\infty(\beta(S'\times(a_1,a_2))\cap\cN_*)$
with $\theta\ge0$, $\theta(\sigma(t_*))>0$. Define $b_k\in C^\infty(\cB)$, $k\ge0$, as the solutions of the linear ordinary
differential equations along the curves $r\mapsto\beta(\bar x,r)$
\begin{equation}\label{eq:transportbk}
2Zb_0+(\Box_\sg\varphi)\,b_0=\theta,\qquad 2Zb_{k+1}+(\Box_\sg\varphi)\,b_{k+1}=-Pb_k,\qquad b_k\to0\ \text{as }r\to0 .
\end{equation}
Let $K_\theta\subset S'$ be the compact set of all $\bar x$ with $\beta(\{\bar x\}\times(a_1,a_2))\cap\supp\theta\ne\emptyset$.
All $b_k$ vanish outside $\cB_\theta:=\beta(K_\theta\times[a_1,r_{\mathrm{end}}))$ (induction on $k$: the complement of
$\cB_\theta$ in $\cB$ is open and invariant under the backward flow). The equations extend to $r=r_{\mathrm{end}}$, so that
the $b_k$ are restrictions of smooth functions with support in the compact set $\beta(K_\theta\times[a_1,r_{\mathrm{end}}])$;
in particular all their derivatives are bounded. Moreover $b_0\ge0$, $b_0(p_0)>0$ (the curve through
$\sigma(t_{\mathrm{in}})$ passes through $\sigma(t_*)$, where $\theta>0$, before $p_0$), and $b_0$ does not depend on $q$.
Let $\chi_0\in C_c^\infty(\R)$ with $\chi_0=1$ near $0$. By Borel's lemma with parameters there are $\epsilon_k\in(0,1]$ such
that
\[
B(x,r)=\sum_{k\ge0}b_k(x)\,\frac{r^k}{k!}\,\chi_0(r/\epsilon_k)
\]
converges in $C^\infty(\cB\times\R)$ (choose $\epsilon_k$ so small that the $k$-th term has $C^{k-1}$ norm at most $2^{-k}$;
cf.\ \cite[Borel's Theorem~4.3.1, p.~128]{Rauch}). Then $\partial_r^kB(x,0)=b_k(x)$ for all $k$, and $B(x,r)=0$ for
$x\notin\cB_\theta$. By Lemma~\ref{lem:calc}(b), with $\tilde u_s=B(\cdot,\varphi-s)$,
\[
P\bigl(\tilde u_sH(\varphi-s)\bigr)=\theta\,\delta(\varphi-s)+R(\cdot,\varphi-s)H(\varphi-s)\quad\text{on }\cB,
\]
and $\partial_r^kR(x,0)=Pb_k+2Zb_{k+1}+(\Box_\sg\varphi)b_{k+1}=0$ for all $k$. Hence $R_+(x,r):=R(x,r)H(r)$ is smooth on
$\cB\times\R$.

\emph{Cut-off.} Let $\chi_b\in C^\infty(\R)$ with $\chi_b=1$ on $(-\infty,\varrho_{\mathrm{out}}-\varrho_{\mathrm{in}}]$ and
$\chi_b=0$ near $[r_{\mathrm{end}},\infty)$, and $\chi(\beta(\bar x,r))=\chi_b(r)$. Then
$\Pi_s:=\chi\tilde u_sH(\varphi-s)$, extended by zero, is a distribution on $M$ with compact support contained in $\cB$, and,
since $\chi=1$ on $\supp\theta$,
\[
P\,\Pi_s=F_s+\chi R_+(\cdot,\varphi-s)+E_s,\qquad E_s=[\Box_\sg,\chi]\bigl(\tilde u_sH(\varphi-s)\bigr),\qquad
\supp E_s\subset\{\varrho\ge\varrho_{\mathrm{out}}\}.
\]
The function $(s,x)\mapsto\chi(x)R_+(x,\varphi(x)-s)$, extended by zero, is smooth on $(-\eta,\eta)\times M$ with support in
$(-\eta,\eta)\times K_1$ for a compact set $K_1$. By \textup{(F7)},
\begin{equation}\label{eq:Usplit}
G^\ret_P F_s=\Pi_s-w_s-G^\ret_P E_s,\qquad w_s:=G^\ret_P\bigl(\chi R_+(\cdot,\varphi-s)\bigr)\in C^\infty(M),
\end{equation}
and $(s,x)\mapsto w_s(x)$ is smooth.

\emph{Conclusion.} (i) holds by Lemma~\ref{lem:emission}(ii). Let $V'$ be an open neighbourhood of $p_0$ with
$V'\subset\cB\cap\{\varrho_{\mathrm{in}}+a_2<\varrho<\varrho_{\mathrm{out}}\}$ on which $b_0>0$; then (iv) holds, and $V'$ does not
depend on $q$. On $V'$: $\chi=1$; $G^\ret_P E_s=0$, because
$\supp G^\ret_P E_s\subset J^+(\{\varrho\ge\varrho_{\mathrm{out}}\})\subset\{\varrho\ge\varrho_{\mathrm{out}}\}$; and
$w_s=0$ on $V'\cap\{\varphi<s\}$, because the support of $\chi R_+(\cdot,\varphi-s)$ is contained in
$\cT\cap\{\varphi\ge s\}\subset J^+(\mu(s))$, so that $\supp w_s\subset J^+(\mu(s))$, while
$J^+(\mu(s))\cap V'\subset\{\varphi\ge s\}$ (Lemma~\ref{lem:emission}(ii)). Being smooth, $w_s$ vanishes with all derivatives on
$\{\varphi\le s\}\cap V'$, and \eqref{eq:Usplit} gives $G^\ret_P F_s=(\tilde u_s-w_s)H(\varphi-s)$ on $V'$. Put
$u(s,x)=B(x,\varphi(x)-s)-w_s(x)$; then $u_s=B(\cdot,0)=b_0>0$ on $\{\varphi=s\}\cap V'$.
\end{proof}

\begin{remark}\label{rem:timereversal}
Lemmas~\ref{lem:Q}--\ref{lem:open} and \ref{lem:onesided} hold with the time orientation reversed, that is, with
past-directed null geodesics, $I^-$, $J^-$, $\Ehor^+$ in place of $I^+$, $J^+$, $\Ehor^-$, and with $G^\adv_P$ in place of
$G^\ret_P$: they are the same statements for the globally hyperbolic manifold $(M,\sg)$ with the opposite time orientation.
\end{remark}

\section{The weighted energy inequality and the local continuation step}\label{sec:local}

This section localizes the method of \cite[Section~2]{ORS26}. Global hyperbolicity is not used.

\subsection{A weighted energy inequality on lens-shaped regions}\label{ssec:energy}

\begin{lemma}[Weighted energy inequality]\label{lem:energy}
Let $(V,g)$ be a time-oriented Lorentzian manifold, $\psi,\tilde\psi\in C^\infty(V)$ temporal, and $\varphi\in C^\infty(V)$
eikonal of future type. Let $\tau,c\in\R$ be such that $L=\{\psi\le\tau\}\cap\{\tilde\psi\ge c\}$ is compact. Fix a
Riemannian metric $h$ on $V$. Write $\Gamma_s=\{\varphi=s\}$, $Z=-\grad_g\varphi$, and let $\mu_s$ be the measure on
$\Gamma_s$ determined by $\int F\,dV_g=\int_\R\bigl(\int_{\Gamma_s}F\,d\mu_s\bigr)ds$. There are $C>0$ and $\sigma_0\ge1$, depending only on
$(g,\psi,\tilde\psi,\varphi,\tau,c,h)$, such that for all $s\in\R$, $\sigma\ge\sigma_0$ and all functions $w$ of class $C^2$ on a neighbourhood of $L$ with $w=0$ and $dw=0$ on
$\{\psi=\tau\}\cap\{\varphi\ge s\}\cap L$,
\begin{multline}\label{eq:energy}
\sigma\int_{\Gamma_s\cap L}e^{2\sigma\psi}\bigl(|Zw|^2+\sigma^2w^2\bigr)d\mu_s
+\sigma^2\int_{L\cap\{\varphi>s\}}e^{2\sigma\psi}\bigl(|dw|_h^2+\sigma^2w^2\bigr)dV_g\\
\le C\int_{L\cap\{\varphi>s\}}e^{2\sigma\psi}|\Box_gw|^2dV_g .
\end{multline}
Moreover, for $w$ of class $C^2$ on a neighbourhood of $L$ with $w=0$, $dw=0$ on $\{\psi=\tau\}\cap L$ (here $\varphi$ plays no role),
\begin{equation}\label{eq:energy2}
\sigma^2\int_{L}e^{2\sigma\psi}\bigl(|dw|_h^2+\sigma^2w^2\bigr)dV_g\le C\int_{L}e^{2\sigma\psi}|\Box_gw|^2dV_g .
\end{equation}
\end{lemma}
\begin{proof}
\emph{Step 1 (pointwise inequality).} Let $X=-\grad_g\psi$, a future-directed timelike vector field with
$g(X,X)=-m^2$, $m>0$, and put $m_0=\min_Lm$. For $\lambda>0$ let
$T_{ab}=\partial_aw\,\partial_bw-\tfrac12g_{ab}\bigl(g^{cd}\partial_cw\,\partial_dw+\lambda w^2\bigr)$. Since
$\nabla^a\nabla_aw=-\Box_gw$, one has $\nabla^aT_{ab}=(-\Box_gw-\lambda w)\partial_bw$. Let
$J^a=e^{2\sigma\psi}T^a{}_bX^b$. Then
\[
\dive J=e^{2\sigma\psi}\bigl[-2\sigma T(X,X)-(\Box_gw)\,Xw-\lambda w\,Xw+T_{ab}\nabla^aX^b\bigr].
\]
Let $h_\psi=g+2m^{-2}d\psi\otimes d\psi$; this is a Riemannian metric, $|Xw|\le m|dw|_{h_\psi}$, and
$T(X,X)=(Xw)^2+\tfrac12m^2(|dw|_g^2+\lambda w^2)=\tfrac12m^2(|dw|^2_{h_\psi}+\lambda w^2)$. On $L$ we have
$|T_{ab}\nabla^aX^b|\le C_1(|dw|^2_{h_\psi}+\lambda w^2)$ with $C_1$ independent of $\lambda,\sigma$. Choose
$\lambda=\varepsilon_0^2\sigma^2$ with $\varepsilon_0=m_0/2$. Then $|\lambda wXw|\le\tfrac12m\sqrt\lambda(\lambda w^2+|dw|^2_{h_\psi})
\le\tfrac14\sigma m^2(\lambda w^2+|dw|^2_{h_\psi})$ and
$|(\Box_gw)Xw|\le\tfrac14\sigma m^2|dw|^2_{h_\psi}+\sigma^{-1}|\Box_gw|^2$. Hence, for $\sigma\ge\sigma_0:=\max(1,4C_1/m_0^2)$, on $L$
\begin{equation}\label{eq:divJ}
\dive J\le e^{2\sigma\psi}\Bigl[-\tfrac14\sigma m_0^2\bigl(|dw|^2_{h_\psi}+\varepsilon_0^2\sigma^2w^2\bigr)+\sigma^{-1}|\Box_gw|^2\Bigr].
\end{equation}

\emph{Step 2 (fluxes).} If $Y_1,Y_2$ are future-directed timelike vectors, then $T(Y_1,Y_2)\ge0$: in an orthonormal frame
$e_0,\dots,e_n$ with $Y_2=\beta e_0$ and $Y_1=\alpha_0e_0+\alpha_1e_1$, $\alpha_0>|\alpha_1|$, $\beta>0$, one has
$T_{00}=\tfrac12(\sum_{j=0}^n(e_jw)^2+\lambda w^2)$ and $|T_{01}|=|(e_0w)(e_1w)|\le T_{00}$, so
$T(Y_1,Y_2)=\beta(\alpha_0T_{00}+\alpha_1T_{01})\ge0$. Next, $k:=-g(Z,X)>0$, and $\underline Z:=\tfrac2kX-\tfrac{m^2}{k^2}Z$ is null with
$g(Z,\underline Z)=-2$, so $X=\tfrac k2\underline Z+\tfrac{m^2}{2k}Z$ and $|dw|_g^2=-(Zw)(\underline Zw)+|\nabla\!\!\!\!/\,w|^2$, where
$|\nabla\!\!\!\!/\,w|^2\ge0$ is the squared norm of the derivative in the directions orthogonal to $Z,\underline Z$. Therefore
\begin{equation}\label{eq:TZX}
T(Z,X)=(Zw)(Xw)+\tfrac k2\bigl(|dw|_g^2+\lambda w^2\bigr)=\tfrac{m^2}{2k}(Zw)^2+\tfrac k2\bigl(|\nabla\!\!\!\!/\,w|^2+\lambda w^2\bigr)\ \ge\
\tfrac{m^2}{2k}(Zw)^2+\tfrac k2\lambda w^2 .
\end{equation}

\emph{Step 3 (integration).} Let $H_1\in C^\infty(\R)$ be nondecreasing, $H_1=0$ on $(-\infty,0]$, $H_1=1$ on $[1,\infty)$, and
$H_\epsilon(r)=H_1(r/\epsilon)$. Put $\chi_\epsilon=H_\epsilon(\tau-\psi)H_\epsilon(\tilde\psi-c)H_\epsilon(\varphi-s)$; its support is a compact
subset of $L\cap\{\varphi\ge s\}$. Integration by parts gives $\int\chi_\epsilon\dive J\,dV_g=-\int J(d\chi_\epsilon)\,dV_g=A_\epsilon+B_\epsilon+G_\epsilon$
with
\begin{align*}
A_\epsilon&=\int H'_\epsilon(\tau-\psi)H_\epsilon(\tilde\psi-c)H_\epsilon(\varphi-s)\,J(d\psi)\,dV_g,\qquad J(d\psi)=-e^{2\sigma\psi}T(X,X),\\
B_\epsilon&=-\int H_\epsilon(\tau-\psi)H'_\epsilon(\tilde\psi-c)H_\epsilon(\varphi-s)\,J(d\tilde\psi)\,dV_g,\qquad -J(d\tilde\psi)=e^{2\sigma\psi}T(-\grad_g\tilde\psi,X)\ge0,\\
G_\epsilon&=-\int H_\epsilon(\tau-\psi)H_\epsilon(\tilde\psi-c)H'_\epsilon(\varphi-s)\,J(d\varphi)\,dV_g,\qquad -J(d\varphi)=e^{2\sigma\psi}T(Z,X)\ge0 .
\end{align*}
On the support of the integrand of $A_\epsilon$ we have $\tau-\epsilon<\psi<\tau$, $\varphi\ge s$, $\tilde\psi\ge c$. By compactness and
the vanishing of $w,dw$ on $\{\psi=\tau\}\cap\{\varphi\ge s\}\cap L$, $\sup(|w|+|dw|_h)$ over this set tends to $0$ as $\epsilon\to0$,
while $\int_LH'_\epsilon(\tau-\psi)dV_g$ is bounded; hence $A_\epsilon\to0$. Since $B_\epsilon\ge0$ and $\chi_\epsilon\to1$ pointwise on the interior of $L\cap\{\varphi\ge s\}$, we get
$\limsup_{\epsilon\to0}G_\epsilon\le\int_{L\cap\{\varphi>s\}}\dive J\,dV_g$. We claim that
$\liminf_{\epsilon\to0}G_\epsilon\ge\int_{\Gamma_s\cap L}e^{2\sigma\psi}T(Z,X)\,d\mu_s$. If $\Gamma_s\cap L=\emptyset$ there is nothing to prove. Otherwise, the vector field $X/k$ satisfies
$(X/k)\varphi=1$, so its flow $\Theta_r$ maps $\Gamma_s$ into $\Gamma_{s+r}$. Let $N$ be a relatively compact open
neighbourhood of $\Gamma_s\cap L$ in $\Gamma_s$ and $r_1>0$ such that $\Theta_r$ is defined and injective on $N$ for
$0\le r\le r_1$; then $\Theta_r^*\mu_{s+r}=\rho_r\,\mu_s$ on $N$ with a smooth positive density $\rho_r$, $\rho_0=1$. By the
definition of $\mu_r$, $G_\epsilon=\int_0^\epsilon H'_\epsilon(r)\bigl(\int_{\Gamma_{s+r}}H_\epsilon(\tau-\psi)H_\epsilon(\tilde\psi-c)e^{2\sigma\psi}T(Z,X)\,d\mu_{s+r}\bigr)dr$,
and the integrand is nonnegative. Hence, for $\epsilon<r_1$,
\[
G_\epsilon\ge\int_0^\epsilon H'_\epsilon(r)\int_{N}\bigl(H_\epsilon(\tau-\psi)H_\epsilon(\tilde\psi-c)e^{2\sigma\psi}T(Z,X)\bigr)\circ\Theta_r\,\rho_r\,d\mu_s\,dr .
\]
The inner integrand is nonnegative and, at every point of $N$ with $\psi<\tau$, $\tilde\psi>c$, converges to
$e^{2\sigma\psi}T(Z,X)$ as $\epsilon\to0$ uniformly in $r\in[0,\epsilon]$; since $\int_0^\epsilon H'_\epsilon=1$, Fatou's lemma gives the claim on
$\Gamma_s\cap\{\psi<\tau\}\cap\{\tilde\psi>c\}$. The hypersurfaces $\{\psi=\tau\}$, $\{\tilde\psi=c\}$ are spacelike and therefore
transversal to the null hypersurface $\Gamma_s$, so $\Gamma_s\cap\partial L$ is $\mu_s$-null. Combining with
\eqref{eq:divJ} and \eqref{eq:TZX},
\begin{multline*}
\int_{\Gamma_s\cap L}e^{2\sigma\psi}\Bigl(\tfrac{m^2}{2k}(Zw)^2+\tfrac k2\varepsilon_0^2\sigma^2w^2\Bigr)d\mu_s
+\tfrac14\sigma m_0^2\int_{L\cap\{\varphi>s\}}e^{2\sigma\psi}\bigl(|dw|^2_{h_\psi}+\varepsilon_0^2\sigma^2w^2\bigr)dV_g\\
\le\sigma^{-1}\int_{L\cap\{\varphi>s\}}e^{2\sigma\psi}|\Box_gw|^2dV_g .
\end{multline*}
Multiplying by $\sigma$ and using that $m,k$ are bounded above and below on $L$ and that $h_\psi$ and $h$ are comparable on
$L$ gives \eqref{eq:energy}, with constants independent of $s$. Inequality \eqref{eq:energy2} follows in the same way with
$\chi_\epsilon=H_\epsilon(\tau-\psi)H_\epsilon(\tilde\psi-c)$.
\end{proof}
\subsection{Algebra of the comparison}
Let $V,V'\subset M$ be open, $z'=(z'^0,\dots,z'^n)$ coordinates on $V'$, $\Psi\colon V\to V'$ smooth, $\Psi^k=z'^k\circ\Psi$,
and $\kappa\in C^\infty(V)$. Define on $V$
\begin{equation}\label{eq:bars}
\bg^{\alpha\beta}=g(d\Psi^\alpha,d\Psi^\beta)-\kappa\,(g'^{\alpha\beta}\circ\Psi),\qquad \bth^k=-\Box_g\Psi^k+\kappa\,(\Box_{g'}z'^k)\circ\Psi,
\end{equation}
where $g'^{\alpha\beta}=g'(dz'^\alpha,dz'^\beta)$ and $g(\cdot,\cdot)$, $g'(\cdot,\cdot)$ denote the inner products of covectors. In
this subsection and in the proof of Proposition~\ref{prop:local}, Greek indices $\alpha,\beta$ and the index $k$ are
coordinate indices running from $0$ to $n$ and are summed when repeated; the letter $a$ is reserved for the labels of the
wave families and is never summed implicitly (sums over $a$ are written explicitly).
\begin{lemma}[cf.\ {\cite[Lemma~2.7]{ORS26}}]\label{lem:alg}
For $v,v_1,v_2\in C^\infty(V')$,
\begin{align}
-\Box_g(v\circ\Psi)+\kappa\,(\Box_{g'}v)\circ\Psi&=\bg^{\alpha\beta}\,(\partial_\alpha\partial_\beta v)\circ\Psi+\bth^k\,(\partial_kv)\circ\Psi,\label{eq:alg1}\\
g\bigl(d(v_1\circ\Psi),d(v_2\circ\Psi)\bigr)-\kappa\,g'(dv_1,dv_2)\circ\Psi&=\bg^{\alpha\beta}\,(\partial_\alpha v_1\,\partial_\beta v_2)\circ\Psi.\label{eq:alg2}
\end{align}
If $\Psi$ is a local diffeomorphism with $\Psi^*g'=g$ on an open set and $\kappa=1$ there, then $\bg=0$ and $\bth=0$ there.
\end{lemma}
\begin{proof}
By the chain rule, $\Box_g(v\circ\Psi)=(\partial_kv)\circ\Psi\ \Box_g\Psi^k-(\partial_\alpha\partial_\beta v)\circ\Psi\ g(d\Psi^\alpha,d\Psi^\beta)$ and
$\Box_{g'}v=(\partial_kv)\Box_{g'}z'^k-(\partial_\alpha\partial_\beta v)g'^{\alpha\beta}$; this gives \eqref{eq:alg1}. Identity \eqref{eq:alg2} follows from
$d(v\circ\Psi)=(\partial_\alpha v)\circ\Psi\,d\Psi^\alpha$. The last statement follows from the naturality of the wave operator and of the inner product under local isometries.
\end{proof}

\subsection{The local continuation step}
Let $M$ be a manifold of dimension $1+n$. In the following proposition Lemma~\ref{lem:transport} is applied, with $q=0$, to
$(g,\varphi_a,u_a)$ on $V$ and to $(g',\varphi'_a,u'_a)$ on $V'$; the functions given by Lemma~\ref{lem:transport}(b) for $g'$
are denoted $a'_{a,s}$, $b'_{a,s}$, and we write $Z_a=Z_{g,\varphi_a}$, $Z'_a=Z_{g',\varphi'_a}$.

\begin{proposition}[Local continuation step]\label{prop:local}
Let $n\ge2$, let $g,g'$ be smooth time-oriented Lorentzian metrics on $M$, and assume:
\begin{itemize}
\item[\textup{(L0)}] $V,V'\subset M$ are open, $V'$ is a coordinate domain, $\Psi\colon V\to V'$ is smooth, $\psi\in C^\infty(V)$ is
temporal for $g$, $q_0\in V$, $\tau=\psi(q_0)$, $V_+=\{q\in V:\psi(q)>\tau\}$.
\item[\textup{(L1)}] $\cA$ is finite, $\cJ\subset\R$ an open interval; for $a\in\cA$: $\varphi_a\in C^\infty(V)$,
$\varphi'_a\in C^\infty(V')$ are eikonal of future type for $g$, $g'$, with values in $\cJ$;
$u_a\in C^\infty(\cJ\times V)$, $u'_a\in C^\infty(\cJ\times V')$ are such that $u_{a,s}H(\varphi_a-s)$ solves
$\Box_g(\cdot)=0$ on $V$ and $u'_{a,s}H(\varphi'_a-s)$ solves $\Box_{g'}(\cdot)=0$ on $V'$, for all $s\in\cJ$; and
$u_{a,s}>0$ on $\{\varphi_a=s\}$.
\item[\textup{(L2)}] On $V_+$: $\Psi^*g'=g$, $\varphi'_a\circ\Psi=\varphi_a$ for all $a\in\cA$, and
$u_{a,s}=u'_{a,s}\circ\Psi$ on $V_+\cap\{\varphi_a\ge s\}$ for all $a\in\cA$, $s\in\cJ$.
\item[\textup{(L3)}] There is $I\subset\cA$ with $n+1$ elements such that $\varphi'_a\circ\Psi=\varphi_a$ on all of $V$ for
$a\in I$, and $(d\varphi'_a(p))_{a\in I}$ is a basis of $T^*_pM$ for every $p\in V'$.
\item[\textup{(L4)}] For every $p\in V'$ the set $\{g'(p)\}\cup\{d\varphi'_a(p)\otimes d\varphi'_a(p)\}_{a\in\cA}$ spans $\Sym T^*_pM$.
\end{itemize}
Then there is an open neighbourhood $V^\circ\subset V$ of $q_0$ on which $\Psi$ is a local diffeomorphism,
$\Psi^*g'=g$, $\varphi'_a\circ\Psi=\varphi_a$ for all $a\in\cA$, and $u_{a,s}=u'_{a,s}\circ\Psi$ on $V^\circ\cap\{\varphi_a\ge s\}$.
Moreover $V^\circ$ can be chosen such that every $w\in C^\infty(V^\circ)$ with $\Box_gw=0$ on $V^\circ$ and $w=0$ on
$V^\circ\cap V_+$ vanishes identically.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:local}]
\emph{Step 0 (set-up).} By \textup{(L2)} and continuity, $g'(d\Psi\cdot,d\Psi\cdot)=g$ on $\{\psi\ge\tau\}\cap V$; in particular
$d\Psi(q_0)$ is invertible. Let
\[
\kappa=\tfrac1{n+1}\,(g'_{\alpha\beta}\circ\Psi)\,g(d\Psi^\alpha,d\Psi^\beta)\in C^\infty(V),
\]
so that $(g'_{\alpha\beta}\circ\Psi)\bg^{\alpha\beta}=0$ on $V$ for $\bg$ as in \eqref{eq:bars}, and $\kappa=1$ on $\{\psi\ge\tau\}\cap V$. Choose
an open neighbourhood $V_1\subset V$ of $q_0$, with compact closure in $V$, on which $d\Psi$ is invertible and
$\kappa>\tfrac12$. By Lemma~\ref{lem:alg}, $\bg=0$ and $\bth=0$ on $\{\psi\ge\tau\}\cap V$.
Choose coordinates $y=(y^0,y')$ on a neighbourhood $V_2\subset V_1$ of $q_0$ with $y(q_0)=0$, $y^0=\psi-\tau$, and let
$\tilde\psi=y^0-\mu|y'|^2$ with $\mu>0$ so small that (after shrinking $V_2$) $\tilde\psi$ is temporal for $g$ on $V_2$.
For small $r>0$ the \emph{lens}
\[
L=L_r=\{y\in V_2:\ y^0\le0,\ y^0-\mu|y'|^2\ge-\mu r^2\}=\{\psi\le\tau\}\cap\{\tilde\psi\ge-\mu r^2\}
\]
is compact, convex in the coordinates $y$, contained in $V_2$, and $L\cup\{y^0\ge0\}$ contains a neighbourhood of $q_0$.
We apply Lemma~\ref{lem:energy} on $V_2$ with these $\psi,\tilde\psi,\tau$, $c=-\mu r^2$, and with $\varphi=\varphi_a$. Write
$\|F\|_\sigma^2=\int_Le^{2\sigma\psi}|F|^2dV_g$. For $a\in\cA$ put $\varphi''_a=\varphi'_a\circ\Psi$, $u''_{a,s}=u'_{a,s}\circ\Psi$,
\[
\bphi_a=\varphi_a-\varphi''_a,\qquad \bw_{a,s}=u_{a,s}-u''_{a,s},\qquad D_{a,s}=L\cap\{\varphi_a\ge s\},\qquad \Gamma_{a,s}=\{\varphi_a=s\}.
\]
By \textup{(L2)}, $\bphi_a=0$ on $V_+$ and $\bw_{a,s}=0$ on $V_+\cap\{\varphi_a\ge s\}$; as these functions are smooth on $V$,
$\bphi_a$ has vanishing Cauchy data on $\{\psi=\tau\}\cap L$ and $\bw_{a,s}$ on $\{\psi=\tau\}\cap\{\varphi_a\ge s\}\cap L$
(every point of the latter set is a limit of points of the open set $V_+\cap\{\varphi_a>s\}$, since $d\psi$ and $d\varphi_a$ are
linearly independent). In Steps 1, 2 and 5 only $s\in[\min_L\varphi_a,\max_L\varphi_a]$ occurs (integration in $s$), and all constants are uniform
in such $s$ by compactness; in Step 6 all $s\in\cJ$ occur, but there no $s$-dependent constant is used (for
$s<\min_L\varphi_a$ one has $D_{a,s}=L$ and $\Gamma_{a,s}\cap L=\emptyset$).
In the following $C$ denotes constants independent of $\sigma$ and $s$.

\emph{Step 1 (gauge directions, $a\in I$).} Here $\bphi_a=0$ on $V$. On $D_{a,s}$, by Lemma~\ref{lem:transport} and \eqref{eq:alg1},
\[
\Box_g\bw_{a,s}=-\Box_gu''_{a,s}=\bg^{\alpha\beta}(\partial_\alpha\partial_\beta u'_{a,s})\circ\Psi+\bth^k(\partial_ku'_{a,s})\circ\Psi-\kappa\,(\varphi''_a-s)\,a'_{a,s}\circ\Psi .
\]
The last term vanishes on $D_{a,s}$: $a'_{a,s}\circ\Psi\neq0$ requires $\varphi''_a=\varphi_a\le s$, hence $\varphi_a=s$ there. Thus
$|\Box_g\bw_{a,s}|\le C(|\bg|+|\bth|)$ on $D_{a,s}$. On $\Gamma_{a,s}\cap L$, using $Z_a=Z_{g,\varphi''_a}$, \eqref{eq:alg2},
Lemma~\ref{lem:transport} and $\varphi''_a=s$,
\begin{align*}
Z_a\bw_{a,s}&=Z_au_{a,s}-\kappa\,(Z'_au'_{a,s})\circ\Psi+\bg^{\alpha\beta}(\partial_\alpha\varphi'_a\,\partial_\beta u'_{a,s})\circ\Psi\\
&=-\tfrac12(\Box_g\varphi_a)u_{a,s}+\tfrac12\kappa\,(\Box_{g'}\varphi'_a)\circ\Psi\ u''_{a,s}+\bg^{\alpha\beta}(\partial_\alpha\varphi'_a\,\partial_\beta u'_{a,s})\circ\Psi\\
&=\tfrac12\bigl[\bg^{\alpha\beta}(\partial_\alpha\partial_\beta\varphi'_a)\circ\Psi+\bth^k(\partial_k\varphi'_a)\circ\Psi\bigr]u_{a,s}
-\tfrac12\kappa\,(\Box_{g'}\varphi'_a)\circ\Psi\ \bw_{a,s}\\
&\quad+\bg^{\alpha\beta}(\partial_\alpha\varphi'_a\,\partial_\beta u'_{a,s})\circ\Psi,
\end{align*}
where in the last step \eqref{eq:alg1} was applied to $v=\varphi'_a$ and $\Box_g\varphi_a=\Box_g(\varphi'_a\circ\Psi)$. Since
$u_{a,s}\ge c_0>0$ on $\Gamma_{a,s}\cap L$, we get $|\bth^k(\partial_k\varphi'_a)\circ\Psi|^2\le C(|Z_a\bw_{a,s}|^2+|\bw_{a,s}|^2+|\bg|^2)$
there. By \eqref{eq:energy} applied to $\bw_{a,s}$,
\[
\sigma\int_{\Gamma_{a,s}\cap L}e^{2\sigma\psi}|\bth^k(\partial_k\varphi'_a)\circ\Psi|^2d\mu_s\le C\bigl(\|\bg\|_\sigma^2+\|\bth\|_\sigma^2\bigr)
+C\sigma\int_{\Gamma_{a,s}\cap L}e^{2\sigma\psi}|\bg|^2d\mu_s .
\]
Integrating in $s$ over $[\min_L\varphi_a,\max_L\varphi_a]$ and summing over $a\in I$, the basis property in \textup{(L3)} gives
$\sigma\|\bth\|_\sigma^2\le C(\|\bg\|^2_\sigma+\|\bth\|^2_\sigma)+C\sigma\|\bg\|^2_\sigma$, hence for $\sigma$ large
\begin{equation}\label{eq:step1}
\|\bth\|_\sigma\le C\|\bg\|_\sigma .
\end{equation}

\emph{Step 2 (the other directions, $a\in\cA\setminus I$).} On $D_{a,s}$ the same computation gives
$\Box_g\bw_{a,s}=\bg^{\alpha\beta}(\partial_\alpha\partial_\beta u'_{a,s})\circ\Psi+\bth^k(\partial_ku'_{a,s})\circ\Psi-\kappa(\varphi''_a-s)a'_{a,s}\circ\Psi$,
and now $a'_{a,s}\circ\Psi\ne0$ implies $\varphi''_a\le s\le\varphi_a$, so $|\varphi''_a-s|\le|\bphi_a|$ and
$|\Box_g\bw_{a,s}|\le C(|\bg|+|\bth|+|\bphi_a|)$ on $D_{a,s}$. On $\Gamma_{a,s}\cap L$ we have $\varphi''_a-s=-\bphi_a$ and
\begin{align*}
Z_a\bw_{a,s}&=Z_au_{a,s}+g(d\varphi''_a,du''_{a,s})+g(d\bphi_a,du''_{a,s})\\
&=Z_au_{a,s}-\kappa\,(Z'_au'_{a,s})\circ\Psi+\bg^{\alpha\beta}(\partial_\alpha\varphi'_a\,\partial_\beta u'_{a,s})\circ\Psi+g(d\bphi_a,du''_{a,s})\\
&=-\tfrac12(\Box_g\varphi_a)u_{a,s}+\tfrac12\kappa\,(\Box_{g'}\varphi'_a)\circ\Psi\ u''_{a,s}+R_1,\qquad |R_1|\le C(|\bphi_a|+|d\bphi_a|+|\bg|),
\end{align*}
and, since $\Box_g\varphi_a=\Box_g\bphi_a+\Box_g(\varphi'_a\circ\Psi)$, by \eqref{eq:alg1}
\[
Z_a\bw_{a,s}=-\tfrac12(\Box_g\bphi_a)u_{a,s}+R_2,\qquad |R_2|\le C(|\bw_{a,s}|+|\bphi_a|+|d\bphi_a|+|\bg|+|\bth|).
\]
Hence $|\Box_g\bphi_a|^2\le C(|Z_a\bw_{a,s}|^2+|\bw_{a,s}|^2+|\bphi_a|^2+|d\bphi_a|^2+|\bg|^2+|\bth|^2)$ on $\Gamma_{a,s}\cap L$, and
\eqref{eq:energy} for $\bw_{a,s}$, integrated in $s$, yields for $\sigma\ge1$
\[
\|\Box_g\bphi_a\|_\sigma^2\le C\bigl(\|\bg\|_\sigma^2+\|\bth\|_\sigma^2+\|\bphi_a\|_\sigma^2+\|d\bphi_a\|_\sigma^2\bigr).
\]
By \eqref{eq:energy2} applied to $\bphi_a$, $\sigma^2\|d\bphi_a\|_\sigma^2+\sigma^4\|\bphi_a\|_\sigma^2\le C\|\Box_g\bphi_a\|^2_\sigma$.
For $\sigma$ large the terms with $\bphi_a$ on the right are absorbed, and with \eqref{eq:step1}
\begin{equation}\label{eq:step2}
\sigma^2\|d\bphi_a\|_\sigma^2+\sigma^4\|\bphi_a\|_\sigma^2\le C\|\bg\|_\sigma^2,\qquad a\in\cA\setminus I .
\end{equation}

\emph{Step 3 (spanning).} For $z\in L$, $\bg(z)$ is a symmetric contravariant $2$-tensor at $\Psi(z)$ annihilated by $g'(\Psi(z))$.
By \textup{(L4)} and compactness of $\Psi(L)$, $|\bg|\le C\sum_{a\in\cA}|\bg^{\alpha\beta}(\partial_\alpha\varphi'_a\,\partial_\beta\varphi'_a)\circ\Psi|$ on $L$.
By \eqref{eq:alg2} and the eikonal equation for $g'$, $\bg^{\alpha\beta}(\partial_\alpha\varphi'_a\partial_\beta\varphi'_a)\circ\Psi=g(d\varphi''_a,d\varphi''_a)$,
which vanishes for $a\in I$ and equals $-2g(d\varphi_a,d\bphi_a)+g(d\bphi_a,d\bphi_a)$ for $a\notin I$. Hence
$|\bg|\le C\sum_{a\notin I}|d\bphi_a|$ on $L$ and by \eqref{eq:step2}, $\|\bg\|^2_\sigma\le C\sigma^{-2}\|\bg\|_\sigma^2$. Taking
$\sigma$ large: $\bg=0$ on $L$, and then $\bth=0$ and $\bphi_a=0$ on $L$ for all $a\in\cA$.

\emph{Step 4 (conformality).} On $L\subset V_1$, $d\Psi$ is invertible and $\kappa>\frac12$, and $\bg=0$ means that the
Lorentzian metric $g'':=\Psi^*g'$ on $V_1$ satisfies $g''=\kappa g$ on $L$, i.e.\ $g=c\,g''$ with $c=\kappa^{-1}$, $c=1$ on
$\{\psi=\tau\}\cap L$.

\emph{Step 5 ($c\equiv1$).} By Step~3, $\bg=0$ and $\bth=0$ on $L$, so that \eqref{eq:alg1} gives
$\Box_g(v\circ\Psi)=\kappa\,(\Box_{g'}v)\circ\Psi$ at the points of $L$, for every smooth function $v$ defined near the
image point (the identity \eqref{eq:alg1} is pointwise). On the interior of $L$ the map $\Psi$ is a local diffeomorphism,
so that every smooth function is locally of the form $v\circ\Psi$, and $(\Box_{g'}v)\circ\Psi=\Box_{g''}(v\circ\Psi)$ by
naturality. Hence
\[
\Box_gw=\kappa\,\Box_{g''}w\qquad\text{for all smooth $w$, locally on the interior of $L$.}
\]
On the other hand, for $g=cg''$ in dimension $1+n$,
\begin{equation}\label{eq:conflaw}
\Box_gw=c^{-1}\Box_{g''}w-\tfrac{n-1}2\,c^{-2}g''(dc,dw),\qquad Z_{g,\varphi}=c^{-1}Z_{g'',\varphi},
\end{equation}
and $c^{-1}=\kappa$ by Step~4. Comparing the two formulas we obtain $(n-1)\,g''(dc,dw)=0$ for all smooth $w$. As $n\ge2$,
this gives $dc=0$ on the interior of $L$. Since $L$ is the closure of its interior, which is connected, and $c=1$ on the
top of $L$, we conclude $c\equiv1$: $\Psi^*g'=g$ on $L$.

\emph{Step 6 (amplitudes).} Now $\Box_g\bw_{a,s}=-(\Box_{g'}u'_{a,s})\circ\Psi=-(\varphi_a-s)a'_{a,s}\circ\Psi=0$ on $D_{a,s}$, and
\eqref{eq:energy} gives $\bw_{a,s}=0$ on $D_{a,s}$.

Finally let $V^\circ$ be the interior of $L\cup(V_2\cap\{\psi\ge\tau\})$. It is an open neighbourhood of $q_0$, and the
asserted identities hold on $L$ (Steps 3--6), on $V_2\cap V_+$ by \textup{(L2)}, and on $\{\psi=\tau\}$ by continuity.

\emph{The additional property of $V^\circ$.} Let $w\in C^\infty(V^\circ)$ with $\Box_gw=0$ on $V^\circ$ and $w=0$ on
$V^\circ\cap V_+$. For $0<\rho<r$ the lens $L_\rho$ is contained in $V^\circ$: its points with $y^0<0$ satisfy
$y^0-\mu|y'|^2\ge-\mu\rho^2>-\mu r^2$ and are interior points of $L_r$, and its points with $y^0=0$ satisfy $|y'|\le\rho<r$ and
are interior points of $L_r\cup\{y^0\ge0\}$. On $\{\psi=\tau\}\cap L_\rho$ we have $w=0$ and $dw=0$ by continuity. By
\eqref{eq:energy2} on $L_\rho$, $w=0$ on $L_\rho$. As $V^\circ\subset\{\psi\ge\tau\}\cup\bigcup_{\rho<r}L_\rho$, $w=0$ on $V^\circ$.
\end{proof}

\subsection{Rigidity of local isometries}
\begin{lemma}[Rigidity of local isometries]\label{lem:rigid}
Let $(N_1,g_1)$, $(N_2,g_2)$ be semi-Riemannian manifolds of the same dimension, $N_1$ connected, and
$F,\tilde F\colon N_1\to N_2$ smooth maps with $F^*g_2=\tilde F^*g_2=g_1$. If $F=\tilde F$ on a nonempty open set, then
$F=\tilde F$.
\end{lemma}
\begin{proof}
The set $\{q:F(q)=\tilde F(q),\ dF(q)=d\tilde F(q)\}$ is closed and nonempty. It is open: $F$ and $\tilde F$ map geodesics to
geodesics, so $F(\exp_qv)=\exp_{F(q)}(dF(q)v)$ for $v$ in a neighbourhood of $0$ in $T_qN_1$, and likewise for $\tilde F$.
(This is the argument of \cite[Proposition~3.62, p.~91]{ONeill}, which is stated there for local isometries of a connected
manifold with equal differentials at one point.)
\end{proof}
\section{Proof of Theorem~\ref{thm:main}}\label{sec:cont}

We first prove the theorem under the stronger hypothesis \textup{(E)}
(Sections~\ref{ssec:consP}--\ref{ssec:proofmain}) and then reduce the general case to it (Section~\ref{ssec:general}).

\begin{theorem}\label{thm:mainE}
Let $n\ge2$ and assume \textup{(S)}, \textup{(D)} and \textup{(E)}. Then the conclusions of Theorem~\ref{thm:main} hold.
\end{theorem}

In Sections~\ref{ssec:consP}--\ref{ssec:proofmain} we assume \textup{(S)}, \textup{(D)} and \textup{(E)}; the hypothesis
$n\ge2$ is used only in Section~\ref{ssec:proofmain}. $\psi$ is a fixed Cauchy temporal function of $(M,g)$
\textup{(F6)}, $A_\tau=\{\psi>\tau\}$ and $\Sigma_\tau=\{\psi=\tau\}$. By \textup{(F6)}, each $A_\tau$ is open, connected
(it corresponds to $(\tau,\infty)\times\Sigma$), a future set for $g$ (that is, $J^+_g(A_\tau)\subset A_\tau$), and
$A_\tau\setminus W\supset\{\psi>\max(\tau,\max_W\psi)\}$ is a nonempty open set. By Lemma~\ref{lem:coord} (for $\sg=g'$ and
$K=W$) we fix $v'_1,\dots,v'_m$ with $\Box_{g'}v'_i=0$ and an open $N'\supset W$ such that
$\mathbf v'=(v'_1,\dots,v'_m)\colon N'\to\R^m$ is an immersion, and put
$\mathbf v=(\sT v'_1,\dots,\sT v'_m)\in C^\infty(M;\R^m)$ (Lemma~\ref{lem:transfer}); thus $\mathbf v=\mathbf v'$ on $O$.
Consider the statement
\begin{itemize}
\item[$\sP(\tau)$:] there is a smooth map $\Psi_\tau\colon A_\tau\to M$ with $\Psi_\tau^*g'=g$ on $A_\tau$ and
$\Psi_\tau=\id$ on $A_\tau\setminus W$.
\end{itemize}
By the rigidity of local isometries (Lemma~\ref{lem:rigid}), $\Psi_\tau$ is unique and $\Psi_\tau|_{A_{\tau_1}}=\Psi_{\tau_1}$
for $\tau_1>\tau$.

\subsection{Consequences of $\sP(\tau)$}\label{ssec:consP}

\begin{lemma}[No escape]\label{lem:noescape}
If $\sP(\tau)$ holds, then $\Psi_\tau$ preserves the time orientation and $\Psi_\tau(A_\tau\cap W)\subset W$.
\end{lemma}
\begin{proof}
Write $\Psi=\Psi_\tau$. Let $Y,Y'$ be future-directed timelike vector fields for $g,g'$. The function
$g'(d\Psi(Y),Y'\circ\Psi)$ on $A_\tau$ is continuous, nowhere zero, and negative on $A_\tau\setminus W$; as $A_\tau$ is
connected it is negative everywhere.

Let $q\in A_\tau\cap W$ and suppose $x=\Psi(q)\notin W$. By \textup{(E)} there is a future-inextendible timelike curve
$c'\colon[0,\infty)\to O$ with $c'(0)=x$. Since $\Psi$ is a local diffeomorphism there is a maximal lift
$c\colon[0,s_1)\to A_\tau$, $c(0)=q$, $\Psi\circ c=c'$; it is a future-directed $g$-timelike curve.
If $s_1<\infty$ and $c$ had no limit in $M$ as $s\to s_1$, then $c$ would be future-inextendible, hence by \textup{(F1)}
outside $W$ for $s$ close to $s_1$, where $\Psi=\id$; thus $c(s)=c'(s)\to c'(s_1)$, a contradiction. So
$c(s)\to q_1\in M$, and $\psi(q_1)\ge\psi(q)>\tau$, i.e.\ $q_1\in A_\tau$; as $\Psi$ is a local diffeomorphism at $q_1$ the lift
extends beyond $s_1$, contradicting maximality. Hence $s_1=\infty$. If $c(s)$ converged to some $q_\infty\in M$ as
$s\to\infty$, then $q_\infty\in A_\tau$ and $c'(s)=\Psi(c(s))\to\Psi(q_\infty)$, contradicting the inextendibility of $c'$; so
$c$ is future-inextendible, and by \textup{(F1)} there is $s_2$ with $c(s)\notin W$, hence $c(s)=c'(s)$, for $s\ge s_2$. Let
$s_3=\inf\{s\ge0:\ c=c'\text{ on }[s,\infty)\}$. If $s_3>0$, then $y=c(s_3)=c'(s_3)\in A_\tau\setminus W$, $\Psi=\id$ near $y$,
and for $s<s_3$ close to $s_3$ both $c(s)$ and $c'(s)$ are close to $y$ and have the same image $c'(s)$ under $\Psi$, which is
injective near $y$; so $c(s)=c'(s)$, contradicting the definition of $s_3$. Hence $s_3=0$ and $q=c(0)=c'(0)=x$, which is
impossible since $q\in W$ and $x\notin W$.
\end{proof}

\begin{lemma}[Propagation of identities]\label{lem:prop}
Assume $\sP(\tau)$.
\begin{itemize}
\item[\textup{(a)}] For every $F\in\E'(O)$: $G^\ret_gF=\Psi_\tau^*(G^\ret_{g'}F)$ on $A_\tau$.
\item[\textup{(b)}] For every $v'\in C^\infty(M)$ with $\Box_{g'}v'=0$: $\sT v'=v'\circ\Psi_\tau$ on $A_\tau$. In particular
$\mathbf v=\mathbf v'\circ\Psi_\tau$ on $A_\tau$.
\end{itemize}
\end{lemma}
\begin{proof}
Write $\Psi=\Psi_\tau$. (a) Let $U=G^\ret_gF$, $U'=G^\ret_{g'}F$ and $z=U|_{A_\tau}-\Psi^*U'\in\D'(A_\tau)$ (the pull-back by the
local diffeomorphism $\Psi$). By naturality, $\Box_gz=F|_{A_\tau}-\Psi^*F$. By Lemma~\ref{lem:noescape} and $\Psi=\id$ on
$A_\tau\cap O$, $\Psi^{-1}(\supp F)=\supp F\cap A_\tau$; hence $\Psi^*F=0=F$ on $A_\tau\setminus\supp F$, and $\Psi^*F=F$ on
the open set $A_\tau\cap O\supset A_\tau\cap\supp F$. So $\Box_gz=0$ on $A_\tau$. Moreover $z=0$ on $A_\tau\setminus W$, by
Proposition~\ref{prop:data} and $\Psi=\id$ there. Let $\vartheta\in C_c^\infty(A_\tau)$ and $\chi=G^\ret_g\vartheta$. Then
$\supp\chi\subset J^+_g(\supp\vartheta)\subset A_\tau$ and $J^+_g(\supp\vartheta)\cap W$ is a compact subset of $A_\tau$. Choose
$\zeta\in C_c^\infty(A_\tau)$ with $\zeta=1$ near this set. Then $(1-\zeta)\chi$ vanishes near $A_\tau\cap W\supset\supp z$, so
the compactly supported function $\vartheta-\Box_g(\zeta\chi)=\Box_g((1-\zeta)\chi)$ vanishes near $\supp z$, and
$\langle z,\vartheta\rangle=\langle z,\Box_g(\zeta\chi)\rangle=\langle\Box_gz,\zeta\chi\rangle=0$. Hence $z=0$.

(b) $z=\sT v'-v'\circ\Psi\in C^\infty(A_\tau)$ satisfies $\Box_gz=0$ on $A_\tau$ and $z=0$ on $A_\tau\setminus W$; the same
argument gives $z=0$.
\end{proof}

\begin{lemma}[Transfer of causal relations]\label{lem:causal}
Assume $\sP(\tau)$. If $x\in A_\tau$, $y\in O$ and $y\le_gx$, then $y\le_{g'}\Psi_\tau(x)$.
\end{lemma}
\begin{proof}
Write $\Psi=\Psi_\tau$. Let $c\colon[0,\infty)\to O$ be a future-inextendible timelike curve with $c(0)=y$ \textup{(E)}; it is
timelike for $g$ and for $g'$. The set $\{t\ge0:c(t)\le_gx\}$ is closed \textup{(F4)}, contains $0$, and is bounded, since
otherwise $c$ would stay in the compact set $J^+_g(y)\cap J^-_g(x)$ (since $c(t)\le_gx$ implies $c(t')\le_gx$ for $t'<t$),
contradicting \textup{(F1)}. Let $t^*$ be its maximum and $z=c(t^*)\in O$. Then $y\le_{g'}z$, and it suffices to show
$z\le_{g'}\Psi(x)$.

If $z=x$, then $x\in A_\tau\cap O$, $\Psi(x)=x$, and we are done. Otherwise $z\notin I^-_g(x)$: indeed $I^-_g(x)$ is open, so
$z\in I^-_g(x)$ would give $c(t)\le_gx$ for some $t>t^*$. By \textup{(F5)} there is a $g$-causal geodesic
$\gamma\colon[0,1]\to M$ from $z$ to $x$; it is null, because $x\notin I^+_g(z)$. For large $k$ the point $x_k=\gamma(1-1/k)$ lies in
$A_\tau$. Fix such $k$ and apply Lemmas~\ref{lem:Q}, \ref{lem:emission} and \ref{lem:onesided} to the metric $\sg=g$, to
$\sigma(t)=\gamma((1-1/k)t)$, $t\in[0,b]$, $b=k/(k-1)$, for which $\sigma(0)=z$, $\sigma(1)=x_k$ and
$\sigma(b)=x\notin I^+_g(z)$, and to an arbitrary timelike curve $\mu$ through $z$. Let $\cC\subset O$ be an open neighbourhood of
$z$ and choose $0<t_1<t_*<1<t_2<b$ with $\sigma([0,t_*])\subset\cC$. Let $\cC_1$ be the neighbourhood of $\sigma(t_*)$ given by
Lemma~\ref{lem:emission}(iii) for $t=t_*$, and let $\theta$, $V'\ni x_k$, $u$ and $F:=F_0=\theta\,\delta(\varphi)$ be given by
Lemma~\ref{lem:onesided} with $\cN_*=\cC_1\cap O$. Then $F\in\E'(O)$, and every point of $\supp F\subset\cC_1\cap\{\varphi=0\}$
is the endpoint of a $g$-null geodesic segment from $z$ contained in $\cC\subset O$; such a segment is a $g'$-causal curve, so
\[
\supp F\subset J^+_{g'}(z).
\]
By Lemma~\ref{lem:onesided}(ii),(iii), $G^\ret_gF=u_0H(\varphi)$ near $x_k$ with $u_0(x_k)>0$ and $\varphi(x_k)=0$,
$d\varphi(x_k)\ne0$; hence $x_k\in\supp G^\ret_gF$. By Lemma~\ref{lem:prop}(a), and since
$\supp(\Psi^*U')=\Psi^{-1}(\supp U')$ for the local diffeomorphism $\Psi$ and a distribution $U'$,
$\Psi(x_k)\in\supp G^\ret_{g'}F\subset J^+_{g'}(\supp F)\subset J^+_{g'}(z)$. Letting $k\to\infty$ and using that
$J^+_{g'}(z)$ is closed, $z\le_{g'}\Psi(x)$.
\end{proof}

\begin{lemma}[Behaviour at the frontier]\label{lem:frontier}
Assume $\sP(\tau)$ and let $q_0\in\Sigma_\tau\cap W$. Then:
\begin{itemize}
\item[\textup{(a)}] there is $p_0\in W$ with $\Psi_\tau(q)\to p_0$ as $q\to q_0$, $q\in A_\tau$; and
$\mathbf v'(p_0)=\mathbf v(q_0)$;
\item[\textup{(b)}] if $q_0\in\partial W$, then $p_0=q_0$;
\item[\textup{(c)}] there are an open neighbourhood $B$ of $q_0$ and $\hat\Psi\in C^\infty(B;M)$ with
$\hat\Psi=\Psi_\tau$ on $B\cap A_\tau$; moreover $g'(d\hat\Psi\,\cdot,d\hat\Psi\,\cdot)=g$ on $B\cap\{\psi\ge\tau\}$, and
$d\hat\Psi(q_0)$ is invertible.
\end{itemize}
\end{lemma}
\begin{proof}
Write $\Psi=\Psi_\tau$. (a) Choose a decreasing neighbourhood basis $(B_k)$ of $q_0$ with $\overline{B_k}\subset N'$ compact and
$B_k\cap A_\tau$ connected (coordinate balls in coordinates in which $\psi$ is a coordinate function). By
Lemma~\ref{lem:noescape}, $\Psi(B_k\cap A_\tau)\subset W\cup B_k$. The sets $C_k=\cl\Psi(B_k\cap A_\tau)$ are compact,
connected and decreasing, so $C=\bigcap_kC_k$ is nonempty, compact and connected, and $C\subset W$. If $p\in C$, then
$p=\lim\Psi(q_j)$ with $q_j\to q_0$, $q_j\in A_\tau$, and by Lemma~\ref{lem:prop}(b),
$\mathbf v'(p)=\lim\mathbf v'(\Psi(q_j))=\lim\mathbf v(q_j)=\mathbf v(q_0)$. Thus $C$ is a connected subset of a fibre of the
immersion $\mathbf v'|_{N'}$, which is discrete: $C=\{p_0\}$.

(b) Let $q_0\in\partial W$ and $z_j\in O$, $z_j\to q_0$. Let $c_j$ be the curves given by \textup{(E)} with $c_j(0)=z_j$; along
$c_j$ the function $\psi$ is increasing and takes every value in $[\psi(z_j),\infty)$ \textup{(F6)}. Let $x_j$ be the point of
$c_j$ with
$\psi(x_j)=\tau_j:=\max(\psi(z_j),\tau)+1/j$. Then $x_j\in O\cap A_\tau$, $z_j\le_gx_j$, and the $x_j$ lie in the compact set
$J^+_g(\overline{B_1})\cap J^-_g(\Sigma_{\tau+1})$ for large $j$ \textup{(F4)}. If $x_\infty$ is a limit point, then $q_0\le_gx_\infty$ and
$\psi(x_\infty)=\lim\tau_j=\tau=\psi(q_0)$, hence $x_\infty=q_0$. So $x_j\to q_0$, and $p_0=\lim\Psi(x_j)=\lim x_j=q_0$.

(c) Since $\mathbf v'$ is an immersion at $p_0$, after renumbering the functions $v'_i$ the map
$\mathbf v'_\flat=(v'_1,\dots,v'_{n+1})$ has invertible differential at $p_0$. By the inverse function theorem there is an
open neighbourhood $V'_0\subset N'$ of $p_0$ which $\mathbf v'_\flat$ maps diffeomorphically onto an open set
$\cN_\flat\subset\R^{n+1}$. Let $\mathsf p\colon\R^m\to\R^{n+1}$ be the projection to the first $n+1$ coordinates,
$\cN_0=\mathsf p^{-1}(\cN_\flat)$ and $\varpi=(\mathbf v'_\flat|_{V'_0})^{-1}\circ\mathsf p\colon\cN_0\to V'_0$. Then
$\varpi\circ\mathbf v'=\id$ on $V'_0$; in particular $\mathbf v'$ is injective on $V'_0$. By (a),
$\mathbf v(q_0)=\mathbf v'(p_0)\in\cN_0$, and there is an open neighbourhood $B$ of $q_0$ with
$\mathbf v(B)\subset\cN_0$ and $\Psi(B\cap A_\tau)\subset V'_0$. Put $\hat\Psi=\varpi\circ\mathbf v$ on $B$. For $q\in B\cap A_\tau$,
$\mathbf v(q)=\mathbf v'(\Psi(q))$ and $\Psi(q)\in V'_0$, so $\hat\Psi(q)=\Psi(q)$. The identity
$g'(d\hat\Psi\,\cdot,d\hat\Psi\,\cdot)=g$ holds on $B\cap A_\tau$ and, by continuity, on $B\cap\{\psi\ge\tau\}$; in particular
$d\hat\Psi(q_0)$ is injective, hence invertible.
\end{proof}

\subsection{The waves of the first metric near a frontier point}

\begin{lemma}[Structure of the $g$-waves]\label{lem:gwave}
Assume $\sP(\tau)$, let $q_0\in\Sigma_\tau\cap W$ and let $p_0$ be as in Lemma~\ref{lem:frontier}. Let
$\sigma\colon[0,b]\to M$ be a future-directed $g'$-null geodesic with $b>1$, $\sigma(1)=p_0$,
$\sigma(b)\notin I^+_{g'}(\sigma(0))$ and $\sigma(t_*)\in O$ for some $t_*\in(0,1)$. Let $\mu$, $t_1<t_*<1<t_2$, $\eta$, $\cT$,
$\varphi'$ be as in Lemmas~\ref{lem:Q}, \ref{lem:emission} for $\sg=g'$, and $\theta$, $V'$, $u'$, $F_s=\theta\,\delta(\varphi'-s)$ as in
Lemma~\ref{lem:onesided} for $\sg=g'$, $q=0$ and $\cN_*=O$. Then there are an open neighbourhood $V$ of $q_0$,
$\eta_2\in(0,\eta]$, $\varphi\in C^\infty(V)$ and $u\in C^\infty((-\eta_2,\eta_2)\times V)$ such that:
\begin{itemize}
\item[\textup{(i)}] $\varphi$ is eikonal of future type for $g$ on $V$; $\Psi_\tau(V\cap A_\tau)\subset V'$;
$\varphi=\varphi'\circ\Psi_\tau$ on $V\cap A_\tau$; and $\varphi(q_0)=\varphi'(p_0)=0$;
\item[\textup{(ii)}] $G^\ret_gF_s=u_s\,H(\varphi-s)$ on $V$ for $|s|<\eta_2$, and $V\cap\supp\theta=\emptyset$;
\item[\textup{(iii)}] $u_s=u'_s\circ\Psi_\tau$ on $V\cap A_\tau\cap\{\varphi\ge s\}$, and $u_s>0$ on $\{\varphi=s\}\cap V$.
\end{itemize}
\end{lemma}
\begin{proof}
Write $\Psi=\Psi_\tau$ and $U_s=G^\ret_gF_s$, $U'_s=G^\ret_{g'}F_s$; recall $U'_s=u'_sH(\varphi'-s)$ on $V'$, $\varphi'(p_0)=0$.

\emph{Step 1 (the phase).} Let $B$, $\hat\Psi$ be as in Lemma~\ref{lem:frontier}(c), with $B$ so small that
$\hat\Psi(B)\subset V'$ and $\overline B\cap\supp\theta=\emptyset$ (possible since $q_0\in W$ and $\supp\theta$ is a compact
subset of $O$); thus $\Box_gU_s=F_s=0$ on $B$. Put $\varphi^\natural=\varphi'\circ\hat\Psi\in C^\infty(B)$. By Lemma~\ref{lem:frontier}(a) and the continuity of $\hat\Psi$,
$\hat\Psi(q_0)=\lim_{q\to q_0,\,q\in A_\tau}\Psi(q)=p_0$; hence $\varphi^\natural(q_0)=\varphi'(p_0)=0$. On $B\cap A_\tau$,
$\varphi^\natural=\varphi'\circ\Psi$ is eikonal of future type for $g$ (Lemma~\ref{lem:noescape}); by continuity
$g(d\varphi^\natural,d\varphi^\natural)=0$ and $d\varphi^\natural\ne0$ on $B\cap\{\psi\ge\tau\}$ (after shrinking $B$).
Let $\mathsf H(x,\xi)=\frac12g_x^{-1}(\xi,\xi)$ on $T^*M$, $\Phi_r$ its Hamilton flow and $\pi\colon T^*M\to M$ the projection;
$r\mapsto\pi\Phi_r(x,\xi)$ is the geodesic with initial velocity $g^{-1}\xi$. Let $S_0\subset\Sigma_\tau\cap B$ be a small
open neighbourhood of $q_0$ in $\Sigma_\tau$, diffeomorphic to a ball, and
\[
\Lambda=\{\Phi_r(\bar x,d\varphi^\natural(\bar x)):\ \bar x\in S_0,\ |r|<r_0\},\qquad
\mathfrak F(\bar x,r)=\pi\Phi_r(\bar x,d\varphi^\natural(\bar x)).
\]
Since $\grad_g\varphi^\natural(\bar x)$ is a past-directed null vector, it is transversal to the spacelike hypersurface
$\Sigma_\tau$; hence, for $S_0$ and $r_0$ small, $\mathfrak F$ is a diffeomorphism of $S_0\times(-r_0,r_0)$ onto an open
neighbourhood $B_2\subset B$ of $q_0$, with $\mathfrak F(S_0\times(-r_0,0])=B_2\cap\{\psi\ge\tau\}$. The submanifold
$\Lambda$ is Lagrangian and contained in $\mathsf H^{-1}(0)$: $\mathsf H$ is invariant under the flow and vanishes on
$\Lambda_0=\{(\bar x,d\varphi^\natural(\bar x)):\bar x\in S_0\}$; the symplectic form vanishes on pairs of vectors tangent to
$\Phi_r(\Lambda_0)$ (because $\Lambda_0$ lies in the graph of the closed form $d\varphi^\natural$ and $\Phi_r$ is symplectic) and
on pairs consisting of the Hamilton field and a vector tangent to $\Lambda$ (because $d\mathsf H$ vanishes on $T\Lambda$).
As $\pi|_\Lambda$ is a diffeomorphism onto $B_2$, $\Lambda$ is the graph of a $1$-form $\xi$ on $B_2$. The pull-back of the
symplectic form by the section $\xi\colon B_2\to T^*M$ is, up to sign, $d\xi$; hence $d\xi=0$ because $\Lambda$ is Lagrangian.
Since $B_2$ is diffeomorphic to $S_0\times(-r_0,r_0)$, hence to a ball, the Poincar\'e lemma gives
$\varphi\in C^\infty(B_2)$ with $d\varphi=\xi$, which we normalize by $\varphi(q_0)=\varphi^\natural(q_0)$; then
$g(d\varphi,d\varphi)=0$ on $B_2$. (This is the classical solution of the eikonal equation by the method of
characteristics; for the corresponding statements in $\R^n$ see \cite[Appendix~5.I]{Rauch}, in particular the Covering
Lemma~5.I.3, the Main Theorem~5.I.4 and the Tangency Lemma~5.I.5.)

We claim $\varphi=\varphi^\natural$ on $B_2\cap\{\psi\ge\tau\}$. Over the open set $B\cap A_\tau$ the graph $\Lambda^\natural$ of
$d\varphi^\natural$ is a Lagrangian submanifold contained in $\mathsf H^{-1}(0)$, so the Hamilton field is tangent to it
(for a vector $X$ tangent to $\Lambda^\natural$, the symplectic form evaluated on the Hamilton field and $X$ equals
$\pm d\mathsf H(X)=0$, and a Lagrangian subspace contains every vector that is symplectically orthogonal to it) and
$\Phi_r(x,d\varphi^\natural(x))\in\Lambda^\natural$ as long as the base point stays in $B\cap A_\tau$. For $x\in B\cap A_\tau$
near $\bar x\in S_0$ and $r\in(-r_0,0]$ the base curve is future-directed as $r$ decreases, hence stays in the future set
$A_\tau$ (and in $B$, if $S_0,r_0$ are small). Letting $x\to\bar x$ we get
$\Phi_r(\bar x,d\varphi^\natural(\bar x))=(z,d\varphi^\natural(z))$ with $z=\mathfrak F(\bar x,r)$, for $r\in(-r_0,0]$. Hence
$d\varphi=d\varphi^\natural$ on the connected set $B_2\cap\{\psi\ge\tau\}$, and the claim follows. In particular
$d\varphi\ne0$ and $-\grad_g\varphi$ is future-directed at $q_0$, hence on $B_2$ after decreasing $S_0$ and $r_0$ (which keeps
the product structure of $B_2$): $\varphi$ is eikonal of
future type for $g$ on $B_2$, $\varphi=\varphi'\circ\Psi$ on $B_2\cap A_\tau$, and $\varphi(q_0)=0$.

\emph{Step 2 (above the frontier).} By Lemma~\ref{lem:prop}(a), on $B_2\cap A_\tau$
\begin{equation}\label{eq:top}
U_s=\Psi^*U'_s=u^\natural_s\,H(\varphi-s),\qquad u^\natural(s,x):=u'(s,\hat\Psi(x)),\quad u^\natural\in C^\infty((-\eta,\eta)\times B_2).
\end{equation}

\emph{Step 3 (lenses).} Choose coordinates $y=(y^0,y')$ on an open neighbourhood $V_2\subset B_2$ of $q_0$ with $y(q_0)=0$ and
$y^0=\psi-\tau$, and $\mu_0>0$ such that (after shrinking $V_2$) the functions $y^0-\mu|y'|^2$, $0\le\mu\le\mu_0$, are
temporal for $g$ on $V_2$. Write $\tilde\psi=y^0-\mu_0|y'|^2$. For small $r,\delta>0$ let
\begin{align*}
D&=\{y\in V_2:\ y^0\le\delta,\ \tilde\psi\ge-\mu_0r^2\},\\
L^\flat&=\{y\in V_2:\ \delta/4+\mu_2|y'|^2\le y^0\le\delta\},\qquad \mu_2=\frac{\delta}{4(r^2+\delta/\mu_0)} .
\end{align*}
For $r,\delta$ small both are compact subsets of $V_2$, $q_0$ is an interior point of $D$, $L^\flat\subset A_\tau$,
and $D\cap\{y^0\ge\delta/2\}\subset L^\flat$. We use:
\begin{itemize}
\item[$(*)$] a future-directed $g$-causal curve which starts in $D$ stays in $D$ until it meets $\Sigma_{\tau+\delta}$, and
the same holds for $L^\flat$;
\end{itemize}
indeed $\psi$, $\tilde\psi$ and $y^0-\mu_2|y'|^2$ increase along it while it is in $V_2$, and $D$, $L^\flat$ are compact
subsets of $V_2$.

\emph{Step 4 (one-sidedness).} We claim that $\supp U_s\cap D\subset\{\varphi\ge s\}$ for $|s|<\eta$. Let $x\in D$ with
$\varphi(x)<s$ and suppose $x\in\supp U_s\subset J^+_g(\supp F_s)$. Recall that $D\subset V_2\subset B_2$, where $\varphi$ is
eikonal of future type. The integral curve of $Z_{g,\varphi}$ through $x$ is a
future-directed null curve along which $\varphi$ is constant and $\psi$ increases at a rate bounded below on $D$; by $(*)$ it
reaches a point $x'\in D\cap\Sigma_{\tau+\delta}\subset B_2\cap A_\tau$, with $\varphi(x')=\varphi(x)<s$ and
$x'\in J^+_g(x)\subset J^+_g(\supp F_s)$; moreover $\Psi(x')=\hat\Psi(x')\in V'$ and $\varphi(x')=\varphi'(\Psi(x'))$ by
Step 1. So there is $y\in\supp F_s\subset O$ with $y\le_gx'$. By Lemma~\ref{lem:causal},
$y\le_{g'}\Psi(x')$, hence by Lemma~\ref{lem:onesided}(i) and Lemma~\ref{lem:emission}(ii)
\[
\Psi(x')\in J^+_{g'}(\supp F_s)\cap V'\subset J^+_{g'}(\mu(s))\cap\cT=\{\varphi'\ge s\},
\]
that is, $\varphi(x')=\varphi'(\Psi(x'))\ge s$, a contradiction.

\emph{Step 5 (the amplitude).} Let $X=-\grad_g\psi$ and $\cN=X/(X\varphi)$ on $V_2$; here $X\varphi=-g(X,Z)>0$ with
$Z=Z_{g,\varphi}$. Choose coordinates $(\varsigma,z)$, $z=(z^1,\dots,z^n)$, on a neighbourhood $V_3\subset V_2$ of $q_0$ with
$\varsigma=\varphi$ and $\partial_\varsigma=\cN$. Since $g^{\varsigma\varsigma}=g(d\varphi,d\varphi)=0$,
\[
\Box_g=2Z\partial_\varsigma+(\Box_g\varphi)\,\partial_\varsigma+P,\qquad Z=-g^{\varsigma j}\partial_{z^j},
\]
where $P$ is a differential operator of order two containing only the derivatives $\partial_{z^j}$, with coefficients depending
smoothly on $(\varsigma,z)$. For a smooth function $w$ write $j_k=\partial_\varsigma^kw|_{\varsigma=s}$, a function of $z$.
Then, by Leibniz' rule,
\begin{equation}\label{eq:jets}
\partial_\varsigma^k(\Box_gw)\big|_{\varsigma=s}=2Z_sj_{k+1}+(\Box_g\varphi)_sj_{k+1}+\sum_{i\le k}P^{(s)}_{k,i}\,j_i ,
\end{equation}
where the subscript $s$ denotes restriction of the coefficients to $\varsigma=s$ and $P^{(s)}_{k,i}$ are differential operators
in $z$ whose coefficients are smooth in $(s,z)$. Consequently (Lemma~\ref{lem:calc} with $h=H(\cdot-s)$):
$\Box_g(wH(\varphi-s))=R\,H(\varphi-s)$ with $R$ vanishing to infinite order on $\{\varphi=s\}$ if and only if
\begin{equation}\label{eq:tri}
2Z_sj_0+(\Box_g\varphi)_sj_0=0,\qquad 2Z_sj_{k+1}+(\Box_g\varphi)_sj_{k+1}=-\sum_{i\le k}P^{(s)}_{k,i}\,j_i\quad(k\ge0).
\end{equation}
By \eqref{eq:top} the functions $j^\natural_k(s,z)=\partial_\varsigma^ku^\natural_s|_{\varsigma=s}$ satisfy \eqref{eq:tri} at
all points of $A_\tau$. The equations \eqref{eq:tri} are linear ordinary differential equations along the integral curves of
$Z_s$ in $\{\varsigma=s\}$, which are transversal to the spacelike surface $\Sigma_{\tau+\delta}$. The domains are arranged as follows. Take $V_3=(-a,a)\times Z_0$ a product in the coordinates $(\varsigma,z)$ with $0<a\le\eta$ (possible since
$\varphi(q_0)=0$), let $\eta_2=a$, and choose $r,\delta$ so small that $D\cup L^\flat\subset V_3$. Let $V_4$ be the set of points of $V_3$
whose integral curve of $Z$ in $V_3$ meets $\Sigma_{\tau+\delta}$; it is open, and $D\cup L^\flat\subset V_4$ by $(*)$. The
equations \eqref{eq:tri}, with $s=\varphi(x)$ at the point $x$, are linear ordinary differential equations along these
curves for functions $J_k$ on $V_4$ (so that $j_k(s,\cdot)=J_k|_{\{\varsigma=s\}}$); let $J_k\in C^\infty(V_4)$ be the solutions
which equal $j^\natural_k(\varphi(x),z(x))$ on $\Sigma_{\tau+\delta}$. A segment of an integral curve of $Z$ which joins a point of
$A_\tau$ to $\Sigma_{\tau+\delta}$ lies in $A_\tau$ (a future set); by uniqueness for \eqref{eq:tri} (induction on $k$),
$J_k(x)=j^\natural_k(\varphi(x),z(x))$ on $V_4\cap A_\tau$. Choose $\rho\in C_c^\infty(V_4)$ with $\rho=1$ on an open set
$V_5\supset D\cup L^\flat$. Write $(\rho J_k)(s,z)$ for the value
of $\rho J_k$ at the point with coordinates $(\varsigma,z)=(s,z)$; these are smooth functions with compact support in
$(-a,a)\times Z_0$. As in the proof of Lemma~\ref{lem:onesided} (Borel's lemma with parameters) there are
$\epsilon_k\in(0,1]$ such that
\[
\tilde u(s,(\varsigma,z))=\sum_{k\ge0}(\rho J_k)(s,z)\,\frac{(\varsigma-s)^k}{k!}\,\chi_0\bigl((\varsigma-s)/\epsilon_k\bigr)
\]
converges in $C^\infty((-\eta_2,\eta_2)\times V_3)$; then
$\partial_\varsigma^k\tilde u_s|_{\varsigma=s}=(\rho J_k)|_{\{\varsigma=s\}}$ for all $k$ and $|s|<\eta_2$. Then:
\begin{itemize}
\item[(1)] $\Box_g(\tilde u_sH(\varphi-s))=f_s$ on $V_5$, where $f_s=R_sH(\varphi-s)$, $R_s=\Box_g\tilde u_s$, is smooth, jointly
in $(s,x)$;
\item[(2)] $Y_s:=(u^\natural_s-\tilde u_s)H(\varphi-s)$ is smooth on $V_5\cap A_\tau$, jointly in $(s,x)$, and
$\Box_gY_s=-f_s$ there, by \eqref{eq:top} and (1).
\end{itemize}
For the joint smoothness, use the coordinates $(s,y,z)$ with $y=\varsigma-s$: the smooth function $R$ satisfies
$\partial_y^kR(s,0,z)=0$ for all $k$ and all $(s,z)$ with $(s,z)\in V_5$, by \eqref{eq:jets} and \eqref{eq:tri}; differentiating
these identities in $s$ and $z$ shows that $R$ vanishes to infinite order on $\{y=0\}$, so that $R\,H(y)$ is smooth in
$(s,y,z)$. The same argument applies to $u^\natural-\tilde u$ on $A_\tau$, whose $\partial_y$-derivatives of all orders vanish
on $\{y=0\}$.
Choose $\zeta\in C_c^\infty(V_5)$ with $\zeta=1$ near $D\cup L^\flat$ and $\zeta_1\in C_c^\infty(V_5\cap A_\tau)$ with
$\zeta_1=1$ near $L^\flat$. Let $v_s\in C^\infty(M)$ be the solution of $\Box_gv_s=-\zeta f_s$ whose Cauchy data on the Cauchy
hypersurface $\Sigma_{\tau+\delta}$ are those of $\zeta_1Y_s$ \textup{(F7)}; $(s,x)\mapsto v_s(x)$ is smooth. Put
\[
\Delta_s=U_s-\zeta\,\tilde u_sH(\varphi-s)-v_s\in\D'(M).
\]
($\alpha$) $\Box_g\Delta_s=0$ on a neighbourhood of $D\cup L^\flat$, because $F_s=0$ and $\zeta=1$ there.

($\beta$) $\Delta_s=0$ on $L^\flat$: near $L^\flat$ we have $\Delta_s=Y_s-v_s$ by \eqref{eq:top}; this function is smooth, solves
$\Box_g(Y_s-v_s)=0$ near $L^\flat$, and its Cauchy data vanish on $\Sigma_{\tau+\delta}\cap L^\flat$. By the energy inequality
\eqref{eq:energy2} of Lemma~\ref{lem:energy}, applied on the lens $L^\flat$ (with the temporal functions $\psi$ and
$y^0-\mu_2|y'|^2$), $Y_s-v_s=0$ on $L^\flat$.

($\gamma$) $\Delta_s=0$ on $\inte D$. Let $\vartheta\in C_c^\infty(\inte D)$ and $\chi=G^\ret_g\vartheta$; choose $\epsilon>0$ with
$\supp\vartheta\subset\{\psi<\tau+\delta-2\epsilon\}$, $2\epsilon<\delta/2$, and $\varkappa\in C^\infty(\R)$ with $\varkappa=1$ on
$(-\infty,\tau+\delta-2\epsilon]$ and $\varkappa=0$ on $[\tau+\delta-\epsilon,\infty)$. By $(*)$,
$\supp(\varkappa(\psi)\chi)\subset J^+_g(\supp\vartheta)\cap\{\psi\le\tau+\delta-\epsilon\}$ is a compact subset of $D$, and
$\Box_g(\varkappa(\psi)\chi)=\vartheta+[\Box_g,\varkappa(\psi)]\chi$, where the last term is smooth and supported in
$D\cap\{\tau+\delta-2\epsilon\le\psi\le\tau+\delta-\epsilon\}\subset L^\flat$. By ($\alpha$) and ($\beta$),
$0=\langle\Box_g\Delta_s,\varkappa(\psi)\chi\rangle=\langle \Delta_s,\vartheta\rangle+\langle \Delta_s,[\Box_g,\varkappa(\psi)]\chi\rangle=\langle \Delta_s,\vartheta\rangle$.

Thus $U_s=\tilde u_sH(\varphi-s)+v_s$ on $\inte D$. By Step 4, $v_s=0$ on $\inte D\cap\{\varphi<s\}$; being smooth, $v_s$ vanishes
to infinite order on $\{\varphi=s\}\cap\inte D$, and $U_s=(\tilde u_s+v_s)H(\varphi-s)$ on $\inte D$. Let $V=\inte D$ and
$u=\tilde u+v$ on $(-\eta_2,\eta_2)\times V$. This proves (ii). By \eqref{eq:top}, $u_s=u^\natural_s=u'_s\circ\Psi$
on $V\cap A_\tau\cap\{\varphi>s\}$, hence on its closure in $V\cap A_\tau$. On $\{\varphi=s\}\cap V$ we have
$u_s=j_0(s,\cdot)$, which solves the first equation in \eqref{eq:tri} along the integral curves of $Z$ and equals
$u'_s\circ\Psi>0$ on $\Sigma_{\tau+\delta}$ (Lemma~\ref{lem:onesided}(iii)); hence $u_s>0$ there. Statement (i) holds by Step 1, since
$V\subset B_2\subset B$ and $\Psi(B\cap A_\tau)=\hat\Psi(B\cap A_\tau)\subset V'$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:mainE}}\label{ssec:proofmain}
\emph{Step A (start).} If $W=\emptyset$, then $g=g'$ and $\Psi=\id$ has all the required properties; let $W\ne\emptyset$
and $\tau_{\max}=\max_W\psi$. For $\tau\ge\tau_{\max}$, $A_\tau\cap W=\emptyset$ and $\Psi_\tau=\id$
satisfies $\sP(\tau)$ by \textup{(S)}.

\emph{Step B (closedness).} If $\sP(\tau)$ holds for all $\tau>\tau_\bullet$, then $\sP(\tau_\bullet)$ holds: by
uniqueness the maps $\Psi_\tau$ define a smooth map on $A_{\tau_\bullet}=\bigcup_{\tau>\tau_\bullet}A_\tau$ with the required
properties.

\emph{Step C (extension).} We show: if $\sP(\tau)$ holds, then $\sP(\tau-\delta)$ holds for some $\delta>0$. Then
the set of $\tau$ with $\sP(\tau)$, an up-set containing $[\tau_{\max},\infty)$, is all of $\R$: otherwise its
infimum $\tau_\bullet$ is finite, $\sP(\tau_\bullet)$ holds by Step B, and $\sP(\tau_\bullet-\delta)$ holds, a
contradiction. Write $\Psi=\Psi_\tau$. If $\Sigma_\tau\cap W=\emptyset$, then $W\cap\{\tau-\delta\le\psi\le\tau\}=\emptyset$ for
small $\delta>0$ and $\Psi$ extended by the identity satisfies $\sP(\tau-\delta)$. Assume now
$\Sigma_\tau\cap W\ne\emptyset$ and fix $q_0\in\Sigma_\tau\cap W$; let $p_0$ be as in Lemma~\ref{lem:frontier}.

\emph{C1 (directions).} By Lemma~\ref{lem:reach}(a) and Lemma~\ref{lem:open} for $\sg=g'$ (and the open set $O$), the set
$\cV(p_0)$ is a nonempty open subset of the future null cone at $p_0$; its image under $\zeta\mapsto g'(\zeta,\cdot)$ is a nonempty open subset of the null cone of $T^*_{p_0}M$. By
Lemma~\ref{lem:spanalg} there is a finite set $\cA\subset\cV(p_0)$ and $I\subset\cA$ with $n+1$ elements such that
$\{g'(p_0)\}\cup\{g'(\zeta,\cdot)\otimes g'(\zeta,\cdot)\}_{\zeta\in\cA}$ spans $\Sym T^*_{p_0}M$ and
$(g'(\zeta,\cdot))_{\zeta\in I}$ is a basis of $T^*_{p_0}M$. For $a=\zeta\in\cA$ let $\sigma_a=\sigma_\zeta$ be the geodesic of
Lemma~\ref{lem:open}, and let $b_a>1$ and $t_{1,a}\in(0,1)$ be as in the definition of $\cV(p_0)$ for $\zeta$. Choose a
future-directed timelike curve $\mu_a$ through $\sigma_a(0)$ and numbers $0<t'_1<t_*<t_{1,a}$ and $1<t_2<b_a$ (they depend on $a$; the index is suppressed; here
$\sigma_a(t_*)\in O$), and let $\varphi'_a$, $\theta_a$, $V'_a$, $u'_a$, $F_{a,s}=\theta_a\delta(\varphi'_a-s)\in\E'(O)$ be given
by Lemmas~\ref{lem:emission} and \ref{lem:onesided} (for $\sg=g'$, $q=0$, $\cN_*=O$, the geodesic $\sigma_a$, the curve $\mu_a$
and the interval $[t'_1,t_2]$). By Lemma~\ref{lem:emission}(i),
$d\varphi'_a(p_0)=-\lambda_a\,g'(\zeta,\cdot)$ with $\lambda_a>0$, and $\varphi'_a(p_0)=0$. Let $V_a$, $\varphi_a$, $u_a$,
$\eta_{2,a}$ be given by Lemma~\ref{lem:gwave}.

\emph{C2 (local gauge).} Let $V'_{\mathrm{inj}}\ni p_0$ be an open set on which $\mathbf v'$ is injective (see the proof of
Lemma~\ref{lem:frontier}(c)). Choose $0<\eta_3\le\min_a\eta_{2,a}$,
$\cJ=(-\eta_3,\eta_3)$, and a coordinate neighbourhood $V'\subset V'_{\mathrm{inj}}\cap\bigcap_aV'_a$ of $p_0$ such that
$\varphi'_a(V')\subset\cJ$, the spanning and basis properties of C1 hold with $d\varphi'_a(p)$ at every $p\in V'$, and
$\Phi'_I=(\varphi'_a)_{a\in I}$ is a diffeomorphism from $V'$ onto an open subset of $\R^{1+n}$. Choose an open neighbourhood
$V\subset\bigcap_aV_a$ of $q_0$ with $\varphi_a(V)\subset\cJ$, $\Phi_I(V)\subset\Phi'_I(V')$ where $\Phi_I=(\varphi_a)_{a\in I}$,
and $\Psi(V\cap A_\tau)\subset V'$ (possible since $\Phi_I(q_0)=0=\Phi'_I(p_0)$ and by Lemma~\ref{lem:frontier}(a)); in addition
$V\subset\inte W$ if $q_0\in\inte W$, and $V\subset V'$ if $q_0\in\partial W$ (possible since then $p_0=q_0$). Define
\[
\Psi_{q_0}=(\Phi'_I|_{V'})^{-1}\circ\Phi_I\colon V\to V'.
\]
For $q\in V\cap A_\tau$ we have $\Phi'_I(\Psi(q))=\Phi_I(q)$ (Lemma~\ref{lem:gwave}(i)) and $\Psi(q)\in V'$, hence
$\Psi_{q_0}=\Psi$ on $V_+=V\cap A_\tau$.

\emph{C3 (application of the local step).} The hypotheses of Proposition~\ref{prop:local} hold for $\Psi_{q_0}$ on $V$:
\textup{(L1)} by Lemma~\ref{lem:onesided}(ii),(iv) and Lemma~\ref{lem:gwave}(ii),(iii), since $F_{a,s}=0$ on $V$ and on $V'$;
\textup{(L2)} by $\Psi_{q_0}=\Psi$ on $V_+$ and Lemma~\ref{lem:gwave}(i),(iii); \textup{(L3)} by construction; \textup{(L4)} by C2.
Hence there is an open neighbourhood $V^\circ(q_0)\subset V$ of $q_0$, with the additional property stated in
Proposition~\ref{prop:local}, on which $\Psi_{q_0}$ is a local diffeomorphism with $\Psi_{q_0}^*g'=g$.

\emph{C4 (identity outside $W$).} We claim $\Psi_{q_0}=\id$ on $V^\circ(q_0)\setminus W$. If $q_0\in\inte W$ this set is
empty. Let $q_0\in\partial W$. For each $i$ the function $w=\sT v'_i-v'_i\circ\Psi_{q_0}$ is smooth on $V^\circ(q_0)$,
$\Box_gw=0$ there (as $\Psi_{q_0}$ is a local isometry on $V^\circ(q_0)$), and $w=0$ on $V^\circ(q_0)\cap A_\tau$ by
Lemma~\ref{lem:prop}(b). Hence $w=0$, i.e.\ $\mathbf v=\mathbf v'\circ\Psi_{q_0}$ on $V^\circ(q_0)$. For
$x\in V^\circ(q_0)\setminus W$ we also have $\mathbf v(x)=\mathbf v'(x)$, so $\mathbf v'(x)=\mathbf v'(\Psi_{q_0}(x))$ with
$x\in V\subset V'\subset V'_{\mathrm{inj}}$ and $\Psi_{q_0}(x)\in V'\subset V'_{\mathrm{inj}}$; by injectivity
$\Psi_{q_0}(x)=x$.

\emph{C5 (patching).} Let $\cN_\psi=\grad_g\psi/g(d\psi,d\psi)$, so that $\cN_\psi\psi=1$, and let $\Xi(r,y)$ be the value at time
$r$ of the integral curve of $\cN_\psi$ starting at $y\in\Sigma_\tau$; then $\psi(\Xi(r,y))=\tau+r$, and $\Xi$ is an injective local
diffeomorphism on its open domain in $\R\times\Sigma_\tau$. For each $q_0\in\Sigma_\tau\cap W$ choose a connected open
neighbourhood $S(q_0)$ of $q_0$ in $\Sigma_\tau$ and $\delta(q_0)>0$ with
$\Xi((-\delta(q_0),\delta(q_0))\times S(q_0))\subset V^\circ(q_0)$. By compactness finitely many $S_i=S(q_i)$, $i=1,\dots,N$,
cover $\Sigma_\tau\cap W$. Let $\delta_0=\min_i\delta(q_i)$ and $B_i=\Xi((-\delta_0,\delta_0)\times S_i)$. Each connected
component of $B_i\cap B_j=\Xi((-\delta_0,\delta_0)\times(S_i\cap S_j))$ is of the form $\Xi((-\delta_0,\delta_0)\times S)$ with
$S$ a component of $S_i\cap S_j$; it is connected and meets $A_\tau$, where $\Psi_{q_i}=\Psi=\Psi_{q_j}$. By
Lemma~\ref{lem:rigid}, $\Psi_{q_i}=\Psi_{q_j}$ on $B_i\cap B_j$. Since the compact sets $W\cap\{\tau-\delta\le\psi\le\tau\}$
decrease to $W\cap\Sigma_\tau\subset\bigcup_iB_i$ as $\delta\downarrow0$, there is $\delta\in(0,\delta_0)$ with
$W\cap\{\tau-\delta\le\psi\le\tau\}\subset\bigcup_iB_i$. Define $\Psi^{\mathrm{new}}$ on $A_{\tau-\delta}$ by
\[
\Psi^{\mathrm{new}}=\Psi\ \text{on }A_\tau,\qquad \Psi^{\mathrm{new}}=\Psi_{q_i}\ \text{on }B_i\cap A_{\tau-\delta},\qquad
\Psi^{\mathrm{new}}=\id\ \text{on }A_{\tau-\delta}\setminus W .
\]
These open sets cover $A_{\tau-\delta}$, and the definitions agree on overlaps: $\Psi_{q_i}=\Psi$ on $B_i\cap A_\tau$ by C2;
$\Psi_{q_i}=\Psi_{q_j}$ on $B_i\cap B_j$; $\Psi_{q_i}=\id$ on $B_i\setminus W$ by C4; and $\Psi=\id$ on $A_\tau\setminus W$.
Thus $\Psi^{\mathrm{new}}$ is smooth, $(\Psi^{\mathrm{new}})^*g'=g$, and $\Psi^{\mathrm{new}}=\id$ outside $W$:
$\sP(\tau-\delta)$ holds.

\emph{Step D (conclusion).} By Steps A--C, $\sP(\tau)$ holds for all $\tau$, and the maps $\Psi_\tau$ define a smooth
$\Psi\colon M\to M$ with $\Psi^*g'=g$ and $\Psi=\id$ on $O$. By Lemma~\ref{lem:noescape}, $\Psi(W)\subset W$ and $\Psi$
preserves the time orientation. $\Psi$ is a local diffeomorphism, and it is proper: for compact $K$ the closed set
$\Psi^{-1}(K)$ is contained in $K\cup W$. We show that $\Psi$ is bijective. For $y\in M$ the fibre $\Psi^{-1}(y)$ is compact
and discrete, hence finite; let $N(y)$ be its cardinality. The function $N$ is locally constant: let
$\Psi^{-1}(y)=\{x_1,\dots,x_k\}$ and choose disjoint open neighbourhoods $U_i$ of $x_i$ which $\Psi$ maps diffeomorphically
onto open sets. There is a neighbourhood $V_y$ of $y$ with $\Psi^{-1}(V_y)\subset\bigcup_iU_i$: otherwise there are
$z_j\to y$ and $x'_j\in\Psi^{-1}(z_j)\setminus\bigcup_iU_i$; by properness a subsequence of $(x'_j)$ converges to a point
$x'\notin\bigcup_iU_i$ with $\Psi(x')=y$, a contradiction. Hence $N=k$ on $V_y\cap\bigcap_i\Psi(U_i)$ (on $V_y$ if $k=0$).
As $M$ is connected, $N$ is constant. $M$ is not compact \textup{(F6)}, so there is $y\in O$, and $\Psi^{-1}(y)=\{y\}$ because
$\Psi(W)\subset W$ and $\Psi=\id$ on $O$. Hence $N\equiv1$, and $\Psi$ is a bijective local diffeomorphism, that is, a
diffeomorphism; then $\Psi(W)=W$. (This is a special case of the fact that a proper local diffeomorphism is a covering map.)
The last assertion of the theorem is Lemma~\ref{lem:prop}(b), which holds for every $\tau$. This proves
Theorem~\ref{thm:mainE}. \qed

\subsection{The general case: proof of Theorem~\ref{thm:main}}\label{ssec:general}
We now assume \textup{(S)} with $n\ge2$, \textup{(D)} and \textup{(H)}.

\emph{Reduction to the case that $W_+$ is compact.} The hypotheses \textup{(S)}, \textup{(D)} and the conclusions of
Theorem~\ref{thm:main} do not change if the time orientations of $g$ and $g'$ are both reversed (the set $C_g(O)$ does not
depend on the time orientation), and this exchanges $S_+$ and $S_-$. Hence we may assume that $S_+$ is relatively compact,
that is, that $W_+$ is compact (Lemma~\ref{lem:hull}(d)).

\emph{Enlarging $W$.} The setting \textup{(S)} holds with $W_+$, $O_+$ in place of $W$, $O$. By
Proposition~\ref{prop:data}, \textup{(D)} gives $\Lret_g=\Lret_{g'}$ on $C_c^\infty(O)$; restricting to sources and
observations in $O_+\subset O$ and applying Proposition~\ref{prop:data} to the pair $(W_+,O_+)$ we obtain
$C_g(O_+)=C_{g'}(O_+)$. By Lemma~\ref{lem:hull}(a), \textup{(E)} holds for $(W_+,O_+)$. Hence Theorem~\ref{thm:mainE} gives a
diffeomorphism $\Psi\colon M\to M$ with $\Psi^*g'=g$, $\Psi=\id$ on $O_+$, which preserves the time orientation, and such
that $v=v'\circ\Psi$ whenever $\Box_gv=0$, $\Box_{g'}v'=0$ and $v=v'$ on $O_+$. It remains to show that $\Psi=\id$ on
$S_+=O\setminus O_+$; then $\Psi=\id$ on $O$, $\Psi(W)=W$, and Theorem~\ref{thm:main} is proved. This is the content of the
following proposition.

\begin{proposition}[The isometry is the identity on the trapped part of the exterior]\label{prop:trapped}
Assume \textup{(S)} with $n\ge2$ and \textup{(D)}, and assume that $W_+$ is compact. Let $\Psi\colon M\to M$ be a
diffeomorphism with $\Psi^*g'=g$ which preserves the time orientation and satisfies $\Psi=\id$ on $O_+$. Then $\Psi=\id$ on $O$.
\end{proposition}

For points of a connected component of $O$ which meets $O_+$ this follows from Lemma~\ref{lem:rigid}, since
$\Psi$ and the identity are local isometries of $(O,g)$ into $(M,g')$. The following proof covers all points of $S_+$,
including components of $O$ enclosed by $W$.

\begin{proof}
Let $x\in S_+$ and $\tilde x=\Psi(x)$. As $\Psi(O_+)=O_+$, we have $x,\tilde x\in W_+$. Recall that \textup{(E)} holds for
the pair $(W_+,O_+)$ (Lemma~\ref{lem:hull}(a)).

\emph{Step 1 (an identity for advanced waves).} Let $F\in\E'(O)$ and $\Psi_*F=(\Psi^{-1})^*F$. The distribution
$U=\Psi^*\bigl(G^\adv_{g'}(\Psi_*F)\bigr)$ satisfies $\Box_gU=F$ and
$\supp U=\Psi^{-1}\bigl(\supp G^\adv_{g'}(\Psi_*F)\bigr)\subset\Psi^{-1}\bigl(J^-_{g'}(\Psi(\supp F))\bigr)=J^-_g(\supp F)$, because
$\Psi$ is an isometry preserving the time orientation. Thus $U-G^\adv_gF$ solves the homogeneous equation and has future
compact support \textup{(F4)}, so $U=G^\adv_gF$ by \textup{(F7)}. By Proposition~\ref{prop:data}, $G^\adv_gF=G^\adv_{g'}F$ on
$O$. Since $\Psi=\id$ on the open set $O_+$, we conclude
\begin{equation}\label{eq:advid}
G^\adv_{g'}(\Psi_*F)=G^\adv_{g'}F\quad\text{on }O_+,\qquad F\in\E'(O).
\end{equation}

\emph{Step 2. Claim: if $y\in O_+\cap\Ehor^-_{g'}(x)$, then $y\le_{g'}\tilde x$.} Apply Lemma~\ref{lem:exist} with
$\sg=g'$, the open set $O_+$, $p_0=x$ and $y$: there are $b>1$, $t_1\in(0,1)$ and a $g'$-null geodesic
$\sigma\colon[0,b]\to M$ with $\sigma(1)=x$, $\sigma(b)\notin I^+_{g'}(\sigma(0))$, $\sigma([0,t_1])\subset O_+$ and
$y\le_{g'}\sigma(0)$. Fix $t_c\in(0,t_1)$ and put $p_1=\sigma(t_c)\in O_+$. The curve
\[
\rho(t)=\sigma\bigl(b-t(b-t_c)\bigr),\qquad 0\le t\le b':=\frac{b}{b-t_c},
\]
is a past-directed $g'$-null geodesic with $\rho(0)=\sigma(b)$, $\rho(1)=p_1$, $\rho(b')=\sigma(0)\notin I^-_{g'}(\rho(0))$,
and $\rho(t_*)=x$ for $t_*=(b-1)/(b-t_c)\in(0,1)$. Let $\cN_*\subset O$ be an open neighbourhood of $x$ (recall $x\in O$).
By Lemmas~\ref{lem:Q}, \ref{lem:emission} and \ref{lem:onesided} with the time orientation reversed
(Remark~\ref{rem:timereversal}), applied to $\sg=g'$, $q=0$, the geodesic $\rho$, a past-directed timelike curve through
$\rho(0)$ and the point $\rho(t_*)=x$, there are an eikonal function $\varphi$ near $p_1$ with $\varphi(p_1)=0$, a function
$\theta\in C_c^\infty(\cN_*)$, and a neighbourhood $V'$ of $p_1$ such that $F=\theta\,\delta(\varphi)\in\E'(O)$ satisfies
$G^\adv_{g'}F=u_0H(\varphi)$ on $V'$ with $u_0>0$ on $\{\varphi=0\}\cap V'$. Since $d\varphi(p_1)\ne0$, every neighbourhood of
$p_1$ contains points where $u_0H(\varphi)\ne0$; thus $p_1\in\supp G^\adv_{g'}F$. By \eqref{eq:advid} and $p_1\in O_+$,
\[
p_1\in\supp G^\adv_{g'}(\Psi_*F)\subset J^-_{g'}\bigl(\Psi(\supp F)\bigr)\subset J^-_{g'}\bigl(\Psi(\overline{\cN_*})\bigr).
\]
Letting $\cN_*$ run through a basis of neighbourhoods of $x$ with compact closures and using that the relation
$\le_{g'}$ is closed \textup{(F4)}, we get $p_1\le_{g'}\Psi(x)=\tilde x$. As $y\le_{g'}\sigma(0)\le_{g'}p_1$, the claim follows.

\emph{Step 3. Claim: if $y\in O_+\cap\Ehor^-_{g'}(\tilde x)$, then $y\le_{g'}x$.} The hypotheses of the proposition are
symmetric under the exchange of $(g,g',\Psi)$ with $(g',g,\Psi^{-1})$. Step~2 in the exchanged situation says: if
$y\in O_+\cap\Ehor^-_g(x)$, then $y\le_g\Psi^{-1}(x)$. Now let $y\in O_+\cap\Ehor^-_{g'}(\tilde x)$. Since $\Psi$ is an
isometry preserving the time orientation with $\Psi(y)=y$ and $\Psi(x)=\tilde x$, we have $y\in\Ehor^-_g(x)$, hence
$y\le_g\Psi^{-1}(x)$, and applying $\Psi$, $y\le_{g'}x$.

\emph{Step 4. Claim: $O_+\cap\Ehor^-_{g'}(x)=O_+\cap\Ehor^-_{g'}(\tilde x)$.} From now on all causal notions refer to $g'$. Let
$y\in O_+\cap\Ehor^-(x)$. By Step~2, $y\le\tilde x$. Suppose $y\in I^-(\tilde x)$. Let $c\colon[0,T)\to O_+$ be a
future-inextendible timelike curve with $c(0)=y$. The set $\{t\in[0,T):c(t)\le\tilde x\}$ is closed in $[0,T)$
\textup{(F4)}, contains a neighbourhood of $0$ because $I^-(\tilde x)$ is open, is an interval containing $0$, and is not
all of $[0,T)$, since otherwise $c$ would stay in the compact set $J^+(y)\cap J^-(\tilde x)$, contradicting \textup{(F1)}.
Let $t^*>0$ be its maximum and $z=c(t^*)\in O_+$. Then $z\le\tilde x$ and $z\notin I^-(\tilde x)$ (otherwise
$c(t)\le\tilde x$ for some $t>t^*$), so $z\in O_+\cap\Ehor^-(\tilde x)$, and $z\le x$ by Step~3. But $y\ll z$, hence $y\ll x$,
which contradicts $y\in\Ehor^-(x)$. Therefore $y\in\Ehor^-(\tilde x)$. The other inclusion is proved in the same way, with the
roles of Steps~2 and~3 exchanged.

\emph{Step 5 (conclusion).} The following argument is, with the time orientation reversed, the argument used in
\cite[pp.~801--802]{KLU18} to show that a point is determined by its earliest light observation set. Suppose $\tilde x\ne x$. Let $\cV(x)$ be the set of Lemma~\ref{lem:open} for $\sg=g'$, the
open set $O_+$ and $p_0=x$. By Lemma~\ref{lem:reach}(a), applied to the compact set $W_+$, and Lemma~\ref{lem:open},
$\cV(x)$ is a nonempty open subset of the future null cone of $T_xM$. Let $\zeta\in\cV(x)$, and let $\sigma_\zeta$, $b$,
$t_1$ be as in the definition of $\cV(x)$. For $t\in[0,t_1]$ the point $\sigma_\zeta(t)$ belongs to $O_+$, satisfies
$\sigma_\zeta(t)\le x$, and does not belong to $I^-(x)$, because $\sigma_\zeta(0)\le\sigma_\zeta(t)\ll x\le\sigma_\zeta(b)$ would give
$\sigma_\zeta(b)\in I^+(\sigma_\zeta(0))$. Thus $\sigma_\zeta(t)\in O_+\cap\Ehor^-(x)=O_+\cap\Ehor^-(\tilde x)$ for
$t\in[0,t_1]$, by Step~4. Fix $t_a\in(0,t_1]$ and let $y'=\sigma_\zeta(t_a)$; then $y'\ne\tilde x$, since $y'\in O_+$ and
$\tilde x\in W_+$. By \textup{(F5)} and \textup{(F2)} there is a null geodesic $\rho_\zeta$ from $y'$ to $\tilde x$. The curve
$\sigma_\zeta|_{[0,t_a]}$ followed by $\rho_\zeta$ is a causal curve from $\sigma_\zeta(0)$ to $\tilde x$, and
$\sigma_\zeta(0)\in\Ehor^-(\tilde x)$; by \textup{(F2)} it is a null pregeodesic. Hence $\rho_\zeta$ is a reparametrization of
a segment of the maximally extended geodesic $\sigma_\zeta$ which begins at the parameter $t_a$: there is $a_\zeta>t_a$ in
the domain of the maximally extended geodesic, again denoted by $\sigma_\zeta$, with
\[
\tilde x=\sigma_\zeta(a_\zeta).
\]
Since $\sigma_\zeta$ is injective (there are no closed causal curves) and $\tilde x\ne x=\sigma_\zeta(1)$, we have
$a_\zeta\ne1$.

Since $n\ge2$, the future null cone of $T_xM$ is a manifold of dimension $n\ge2$, in which a ray has empty interior;
hence the open set $\cV(x)$ contains two linearly independent vectors $\zeta_1,\zeta_2$. Write $\sigma_i=\sigma_{\zeta_i}$,
$a_i=a_{\zeta_i}$ and $y_i=\sigma_i(0)$; recall that $y_i\in\Ehor^-(x)\cap\Ehor^-(\tilde x)$ and $\tilde x=\sigma_i(a_i)$. We
use the following consequence of \textup{(F2)}: a causal curve consisting of two null geodesic segments whose velocities
at the junction are not proportional is not a null pregeodesic (the image of a reparametrized geodesic is, near each of its
points, an embedded curve to which both one-sided velocities are tangent), so its endpoints are chronologically related.

\emph{Case $a_1>1$.} Then $x\le\tilde x$ and $x\ne\tilde x$, hence $\tilde x\not\le x$, because there are no closed causal
curves; therefore also $a_2>1$. The curve $\sigma_1|_{[0,1]}$ from $y_1$ to $x$ followed by $\sigma_2|_{[1,a_2]}$ from $x$ to
$\tilde x$ is causal, and its velocities at the junction $x$ are $\zeta_1$ and $\zeta_2$. Hence $y_1\ll\tilde x$, which
contradicts $y_1\in\Ehor^-(\tilde x)$.

\emph{Case $a_1<1$.} Then $\tilde x\le x$ and $\tilde x\ne x$, hence $a_2<1$ as well. The curve $\sigma_1|_{[0,a_1]}$ from
$y_1$ to $\tilde x$ followed by $\sigma_2|_{[a_2,1]}$ from $\tilde x$ to $x$ is causal. Its velocities
$\dot\sigma_1(a_1)$, $\dot\sigma_2(a_2)$ at the junction $\tilde x$ are not proportional: otherwise, by the uniqueness of
geodesics, $\sigma_2(t)=\sigma_1(\alpha t+\beta)$ with constants $\alpha>0$ and $\beta$; then
$\sigma_1(\alpha+\beta)=\sigma_2(1)=x=\sigma_1(1)$ and the injectivity of $\sigma_1$ give $\alpha+\beta=1$, so that
$\zeta_2=\dot\sigma_2(1)=\alpha\,\zeta_1$, contradicting the linear independence. Hence $y_1\ll x$, which contradicts
$y_1\in\Ehor^-(x)$.

Both cases are impossible. Hence $\tilde x=x$.
\end{proof}

\section{Proofs of the corollaries}\label{sec:conseq}

\subsection{Proof of Corollary~\ref{cor:Mink}}\label{ssec:proofMink}
The setting \textup{(S)} holds with $M=\R^{1+n}$, and \textup{(D)} holds by assumption. We verify \textup{(H)} by showing that
$W_+$ is compact. Let $T_0,R_0>0$ with $W\subset[-T_0,T_0]\times\overline{B_{R_0}}$, where $B_{R_0}\subset\R^n$ is the open ball
of radius $R_0$. On $O$ the metric is $\gM$ and $\partial_t$ is future-directed.
Points $(t,x)\in O$ with $|x|>R_0$ or $t>T_0$ belong to $O_+$: the curve $s\mapsto(t+s,x)$, $s\ge0$, is timelike,
future-inextendible and contained in $O$. If $|x|\le R_0$ and $t<-T_0-4R_0$, let $e$ be a unit vector with $e\cdot x\ge0$; the
timelike curve $s\mapsto(t+s,x+\frac12se)$, $s\ge0$, is future-inextendible, and $|x+\frac12se|\ge\frac12s$ is nondecreasing
in $s$; so the curve is in $\{t<-T_0\}$ for $s<-T_0-t$ and in $\{|x|>R_0\}$ for $s\ge-T_0-t>4R_0$, hence in $O$. Thus
$W_+\subset[-T_0-4R_0,T_0]\times\overline{B_{R_0}}$, and $W_+$ is compact because it is closed (Lemma~\ref{lem:hull}(a)).
Theorem~\ref{thm:main} gives the diffeomorphism $\Psi$. \qed

\smallskip
The verification of \textup{(H)} uses the time orientation only on the set $\{|x|>R_0\}\cup\{|t|>T_0\}$, which is
connected and contained in $O$, and on which the time orientation of $\gM$ is that of $\partial_t$ or that of
$-\partial_t$. In the second case the same argument, applied after the reflection $t\mapsto-t$, gives
$S_+\subset[-T_0,T_0+4R_0]\times\overline{B_{R_0}}$. Hence \textup{(H)} holds whenever $M=\R^{1+n}$ and $g=g'=\gM$ on $O$.

\subsection{Proof of Corollary~\ref{cor:ORS}}
Let $W=M_0$ and $O=\R^{1+n}\setminus M_0$, which is connected in both cases. On $O$ each of the two metrics equals $\gM$, and
its time orientation is that of $\partial_t$ or the opposite one. Reversing the time orientation of a metric changes
neither its global hyperbolicity nor its Cauchy data set; hence we may assume that $\partial_t$ is future-directed on $O$ for
both metrics. By Corollary~\ref{cor:Mink} and Proposition~\ref{prop:data} it suffices to show that
$C^{\mathrm{Hyp}}_g=C^{\mathrm{Hyp}}_{g'}$ implies $\Lret_g=\Lret_{g'}$ on $C_c^\infty(O)$.

Let $f\in C_c^\infty(O)$ and $u=G^\ret_gf$. Then $u|_{M_0}\in C^\infty(M_0)$ solves $\Box_gu=0$ in $M_0$, so there is
$\tilde u\in C^\infty(M_0)$ with $\Box_{g'}\tilde u=0$ in $M_0$ and with the same Cauchy data
$(\tilde u|_{\partial M_0},\partial_\nu\tilde u|_{\partial M_0})=(u|_{\partial M_0},\partial_\nu u|_{\partial M_0})$ on the smooth
part $\partial^{\mathrm{reg}}M_0$ of $\partial M_0$ (which is all of $\partial M_0$ in the second case, and the complement of the
edges $\{\pm T\}\times\partial B$ in the first case). Since the restriction to $\partial^{\mathrm{reg}}M_0$ determines the
tangential derivatives, the full differentials coincide there: $d\tilde u=du$ on $\partial^{\mathrm{reg}}M_0$. Let $\hat u=u$
on $\R^{1+n}\setminus M_0$ and $\hat u=\tilde u$ on $M_0$; this is a continuous function. We claim that
$\Box_{g'}\hat u=f$ in $\D'(\R^{1+n})$. Let $\vartheta\in C_c^\infty(\R^{1+n})$. For a metric $\sg$, a bounded Lipschitz domain
$D$ with piecewise smooth boundary and functions $w,\vartheta$ which are smooth up to the boundary, the divergence theorem
gives Green's formula
\[
\int_D\bigl(w\,\Box_\sg\vartheta-\vartheta\,\Box_\sg w\bigr)\,dV_\sg
=\int_{\partial D}\bigl(\vartheta\,\sg^{-1}(\mathsf n,dw)-w\,\sg^{-1}(\mathsf n,d\vartheta)\bigr)\,|\det\sg|^{1/2}\,dS,
\]
where $\mathsf n$ is the Euclidean outward unit conormal and $dS$ the Euclidean surface measure. We apply this with
$D=\inte M_0$, $\sg=g'$, $w=\tilde u$, and with $D=B_\varrho\setminus M_0$ for a large ball $B_\varrho\subset\R^{1+n}$
containing $M_0\cup\supp\vartheta$ in its interior, $\sg=\gM$, $w=u$. On $\partial M_0$ we have $g'=\gM$, the two outward
conormals are opposite, and $d\tilde u=du$ on $\partial^{\mathrm{reg}}M_0$, whose complement in $\partial M_0$ has surface
measure zero. Hence the boundary terms cancel, and
\[
\langle\hat u,\Box_{g'}\vartheta\rangle=\int_{M_0}\vartheta\,\Box_{g'}\tilde u\,dV_{g'}+\int_{\R^{1+n}\setminus M_0}\vartheta\,\Box_{\gM}u\,dV_{\gM}
=\langle f,\vartheta\rangle,
\]
since $\Box_{g'}\tilde u=0$ in $M_0$ and $\Box_{\gM}u=\Box_gu=f$ outside $M_0$.

As in the proof of Proposition~\ref{prop:data}, (iii)$\Rightarrow$(i), there is a Cauchy hypersurface $\Sigma\subset O$ of
$(\R^{1+n},g')$ near which both $G^\ret_{g'}f$ and $u$, hence $\hat u$, vanish. By \textup{(F7)} (uniqueness for
distributions), $\hat u=G^\ret_{g'}f$, and therefore $\Lret_{g'}f=\hat u|_O=u|_O=\Lret_gf$. \qed

\begin{remark}\label{rem:apost}
Under the hypotheses of Theorem~\ref{thm:main}, all objects defined by the metrics correspond under $\Psi$: for instance
$G^\ret_g=\Psi^*\circ G^\ret_{g'}\circ(\Psi^{-1})^*$, and the causal relations, null geodesics, conjugate points and null cut
loci of $g$ and $g'$ are mapped to each other. In particular, properties such as directional simplicity
\cite[Definition~3.1]{ORS26} hold for $g$ if and only if they hold for $g'$; this is a consequence, not an ingredient, of the
proof.
\end{remark}

\subsection{Data consisting of global solutions only}\label{ssec:global}
Consider the restrictions to the exterior of the solutions on all of $M$:
\[
C^0_g(O)=\bigl\{u|_O:\ u\in C^\infty(M),\ \Box_gu=0\text{ on }M\bigr\}\subset C_g(O).
\]
These data determine the source-to-solution map for sources in $O$ and observations outside the causal hull of $W$.

\begin{proposition}[Global solutions as data]\label{prop:global}
Assume \textup{(S)} and $W\ne\emptyset$, and let $\widehat W=J^+_g(W)\cap J^-_g(W)$ and $\widehat O=M\setminus\widehat W$.
\begin{itemize}
\item[\textup{(a)}] $J^\pm_g(W)=J^\pm_{g'}(W)$. The set $\widehat W$ is compact and contains $W$, and \textup{(S)} holds for
the pair $(\widehat W,\widehat O)$ in place of $(W,O)$.
\item[\textup{(b)}] \textup{(D)} implies $C^0_g(O)=C^0_{g'}(O)$.
\item[\textup{(c)}] If $C^0_g(O)=C^0_{g'}(O)$, then $G^\ret_gf=G^\ret_{g'}f$ on $\widehat O$ for every $f\in C_c^\infty(O)$; in
particular $C_g(\widehat O)=C_{g'}(\widehat O)$, that is, \textup{(D)} holds for the pair $(\widehat W,\widehat O)$.
\item[\textup{(d)}] Let $n\ge2$, $C^0_g(O)=C^0_{g'}(O)$, and assume that \textup{(H)} holds for the pair
$(\widehat W,\widehat O)$. Then there is a diffeomorphism $\Psi\colon M\to M$ with $\Psi^*g'=g$ which preserves the time
orientation and is the identity on $\widehat O$ and on every connected component of $O$ that meets $\widehat O$. In
particular, $(M,g)$ and $(M,g')$ are isometric, and if $\widehat W=W$ the conclusions of Theorem~\ref{thm:main} hold.
\end{itemize}
\end{proposition}

Hypothesis \textup{(H)} for the pair $(\widehat W,\widehat O)$ holds if $M=\R^{1+n}$ and $g=g'=\gM$ on $O$, by
Section~\ref{ssec:proofMink} applied to the compact set $\widehat W$. We have $\widehat W=W$ if and only if $W$ is causally
convex, that is, if every causal curve with endpoints in $W$ is contained in $W$; the closed cylinder of
Corollary~\ref{cor:ORS} is not causally convex.

\begin{proof}
Let $\vartheta'$ be a Cauchy temporal function of $(M,g')$, $m_-=\min_W\vartheta'$ and $m_+=\max_W\vartheta'$. We use the
following observation, already made in the proof of Proposition~\ref{prop:data}. Let $\rho$ be a $g$-causal curve from $y$ to
$x$. If $\rho$ does not meet $W$, it is $g'$-causal, and $\vartheta'(x)\ge\vartheta'(y)$. If $\rho$ meets $W$, its part after
the last point in $W$ and its part before the first point in $W$ are $g'$-causal (their one-sided velocities at these points
are non-zero limits of future-directed $g'$-causal vectors), hence
\begin{equation}\label{eq:theta}
\vartheta'(x)\ge m_-\qquad\text{and}\qquad\vartheta'(y)\le m_+ .
\end{equation}
Consequently, for compact $K_0\subset M$,
\begin{equation}\label{eq:thetaJ}
J^+_g(K_0)\subset\{\vartheta'\ge\min(m_-,\min\nolimits_{K_0}\vartheta')\},\qquad
J^-_g(K_0)\subset\{\vartheta'\le\max(m_+,\max\nolimits_{K_0}\vartheta')\},
\end{equation}
and if $K_0\subset\{\vartheta'>m_+\}$, then no $g$-causal curve starting in $K_0$ meets $W$, so that
\begin{equation}\label{eq:thetafuture}
J^+_g(K_0)=J^+_{g'}(K_0)\subset\{\vartheta'\ge\min\nolimits_{K_0}\vartheta'\}\subset O
\end{equation}
(a $g'$-causal curve starting in $K_0$ stays in $\{\vartheta'>m_+\}\subset O$ and is $g$-causal).

\textup{(a)} Let $x\in J^+_g(W)\setminus W$ and let $\rho$ be a $g$-causal curve from a point of $W$ to $x$. Its part after the
last point in $W$ is a $g'$-causal curve from a point of $W$ to $x$; hence $x\in J^+_{g'}(W)$. By symmetry
$J^+_g(W)=J^+_{g'}(W)$, and in the same way $J^-_g(W)=J^-_{g'}(W)$. The set $\widehat W$ is compact by \textup{(F4)} and
contains $W$; as $\widehat O\subset O$, the metrics and their time orientations agree on $\widehat O$.

\textup{(b)} Let $u\in C^\infty(M)$ with $\Box_gu=0$ on $M$. By \textup{(D)} there is $\tilde u\in C^\infty(M)$ with
$\tilde u=u$ on $O$ and $\Box_{g'}\tilde u=0$ near $W$. On $O$ we have $\Box_{g'}\tilde u=\Box_gu=0$. Hence
$\Box_{g'}\tilde u=0$ on $M$, and $u|_O\in C^0_{g'}(O)$. The other inclusion is symmetric.

\textup{(c)} Let $f\in C_c^\infty(O)$ and $d=G^\ret_gf-G^\ret_{g'}f\in C^\infty(M)$. On $O$ we have
$\Box_{g'}d=\Box_gG^\ret_gf-f=0$.

\emph{Step 1.} By \eqref{eq:thetaJ}, $d=0$ on $\{\vartheta'<m_0\}$, where $m_0=\min(m_-,\min_{\supp f}\vartheta')$.

\emph{Step 2: $d=0$ on $\{\vartheta'>m_+\}$.} Let $h\in C_c^\infty(M)$ with $\supp h\subset\{\vartheta'>m_+\}$, and let
$b=\max_{\supp h}\vartheta'$. The function $z=G^\ret_{g'}h$ is supported in $J^+_{g'}(\supp h)=J^+_g(\supp h)\subset O$, by
\eqref{eq:thetafuture}. Hence $\Box_gz=\Box_{g'}z=h$ on $O$, and $z=0=h$ on the open set $M\setminus\supp z$, which together with
$O$ covers $M$; so $\Box_gz=h$ on $M$. As $\supp z\subset J^+_g(\supp h)$ is past compact for $g$ \textup{(F4)}, the
distribution $z-G^\ret_gh$ vanishes by \textup{(F7)}:
\[
G^\ret_gh=G^\ret_{g'}h=z\quad\text{on }M .
\]
The function $v=G^\adv_gh-G^\ret_gh$ satisfies $\Box_gv=0$ on $M$. By assumption there is $v'\in C^\infty(M)$ with
$\Box_{g'}v'=0$ on $M$ and $v'=v$ on $O$. Let $w'=G^\adv_{g'}h-G^\ret_{g'}h$. By \eqref{eq:thetaJ}, $G^\adv_gh$ and
$G^\adv_{g'}h$ vanish on $\{\vartheta'>b\}\subset O$, so that $v'=v=-z=w'$ there. Thus the solution $v'-w'$ of the
$g'$-wave equation vanishes on a neighbourhood of the Cauchy hypersurface $\{\vartheta'=b+1\}$ of $(M,g')$, and $v'=w'$ on $M$
by \textup{(F7)}. On $O$ this gives $G^\adv_gh-z=v=v'=w'=G^\adv_{g'}h-z$, that is,
\[
G^\adv_gh=G^\adv_{g'}h\quad\text{on }O .
\]
Since $\supp f\subset O$, $\supp h\subset O$, and the volume densities of $g$ and $g'$ agree on $O$, \textup{(F7)} gives
\[
\int(G^\ret_gf)\,h\,dV=\int f\,(G^\adv_gh)\,dV=\int f\,(G^\adv_{g'}h)\,dV=\int(G^\ret_{g'}f)\,h\,dV .
\]
Hence $\int d\,h\,dV=0$ for all such $h$, and $d=0$ on $\{\vartheta'>m_+\}$.

\emph{Step 3: $d=0$ on $\widehat O$.} Let $x\in\widehat O$. Then $x\in O$, and $x\notin J^-(W)$ or $x\notin J^+(W)$; by
\textup{(a)} these sets are the same for $g$ and $g'$. Assume first $x\notin J^-_{g'}(W)$. There is an open neighbourhood $B$
of $x$ with compact closure such that $J^+_{g'}(\overline B)\cap W=\emptyset$: otherwise there are $x_k\to x$ and $w_k\in W$
with $x_k\le_{g'}w_k$, and a limit point $w\in W$ of the $w_k$ satisfies $x\le_{g'}w$ by \textup{(F4)}. Let
$\phi\in C_c^\infty(B)$ and $\zeta=G^\ret_{g'}\phi$, so that $\supp\zeta\subset J^+_{g'}(\overline B)$. Choose
$c>\max(m_+,\max_{\overline B}\vartheta')$. The set $L=J^+_{g'}(\overline B)\cap\{\vartheta'\le c\}$ is compact
\textup{(F4)} and contained in $O$. Choose $\chi\in C_c^\infty(O)$ with $\chi=1$ on a neighbourhood of $L$. Every point of
$\supp\zeta\setminus L$ lies in $\{\vartheta'>c\}$, where $d=0$ by Step~2. Therefore $d\,\Box_{g'}\zeta=(\chi d)\,\Box_{g'}\zeta$ on
$M$, and $\Box_{g'}(\chi d)=0$ on a neighbourhood of $\supp\zeta$: near $L$ it equals $\Box_{g'}d=0$, and on $\{\vartheta'>c\}$
the function $\chi d$ vanishes. Since $\chi d\in C_c^\infty(M)$ and $\Box_{g'}$ is formally self-adjoint,
\[
\int d\,\phi\,dV_{g'}=\int(\chi d)\,\Box_{g'}\zeta\,dV_{g'}=\int\Box_{g'}(\chi d)\,\zeta\,dV_{g'}=0 .
\]
As $\phi\in C_c^\infty(B)$ is arbitrary, $d=0$ on $B$. If $x\notin J^+_{g'}(W)$, the same argument applies with the time
orientation reversed: with a neighbourhood $B$ such that $J^-_{g'}(\overline B)\cap W=\emptyset$, with
$\zeta=G^\adv_{g'}\phi$, $c<\min(m_0,\min_{\overline B}\vartheta')$, $L=J^-_{g'}(\overline B)\cap\{\vartheta'\ge c\}$, and with
Step~1 in place of Step~2.

Thus $\Lret_g=\Lret_{g'}$ for sources and observations in $\widehat O$, and Proposition~\ref{prop:data}, applied to the
pair $(\widehat W,\widehat O)$, gives $C_g(\widehat O)=C_{g'}(\widehat O)$.

\textup{(d)} By \textup{(a)} and \textup{(c)}, the hypotheses \textup{(S)}, \textup{(D)} and \textup{(H)} hold for the pair
$(\widehat W,\widehat O)$, and Theorem~\ref{thm:main} gives a diffeomorphism $\Psi$ with $\Psi^*g'=g$ and $\Psi=\id$ on
$\widehat O$, preserving the time orientation. Let $O_1$ be a connected component of $O$ which meets $\widehat O$. The
restriction of $\Psi$ to $O_1$ and the inclusion $O_1\to M$ are smooth maps $F$ with $F^*g'=g$ on $O_1$ (because $g=g'$ on
$O$), and they agree on the nonempty open set $O_1\cap\widehat O$. By Lemma~\ref{lem:rigid}, $\Psi=\id$ on $O_1$.
\end{proof}

\section{Proof of Theorem~\ref{thm:pot}}\label{sec:pot}

In this section $(M,g)$, $W$, $O$, $q$, $q'$ are as in Theorem~\ref{thm:pot}, and $P=\Box_g+q$, $P'=\Box_g+q'$. The setting
\textup{(S)} holds with $g'=g$ and any $n\ge1$, so that Proposition~\ref{prop:data} applies: the hypothesis
$C_{g,q}(O)=C_{g,q'}(O)$ is equivalent to
\begin{equation}\label{eq:potdata}
(G^\ret_PF)|_O=(G^\ret_{P'}F)|_O\qquad\text{for all }F\in\E'(O),
\end{equation}
and to the same statement for the advanced Green operators.

\subsection{Condition \textup{(N)}}
\begin{lemma}\label{lem:N}
Condition \textup{(N)} of Theorem~\ref{thm:pot} holds if the Cauchy hypersurfaces of $(M,g)$ are not compact, and it holds
if $S_+$ or $S_-$ is relatively compact in $M$.
\end{lemma}
\begin{proof}
If the Cauchy hypersurfaces are not compact, then $O\cap\Ehor^-(p)\ne\emptyset$ for every $p\in W$ by
Lemma~\ref{lem:reach}(b). If $S_+$ is relatively compact, then $W_+$ is compact and \textup{(E)} holds for the pair
$(W_+,O_+)$ (Lemma~\ref{lem:hull}); by Lemma~\ref{lem:reach}(a), applied to $W_+$, $O_+\cap\Ehor^-(p)\ne\emptyset$ for every
$p\in W\subset W_+$, and $O_+\subset O$. If $S_-$ is relatively compact, the same argument with the time orientation reversed
gives $O\cap\Ehor^+(p)\ne\emptyset$ for every $p\in W$.
\end{proof}

The hypotheses and the conclusion of Theorem~\ref{thm:pot} are invariant under reversal of the time orientation, which
exchanges the two alternatives in \textup{(N)}. Hence we assume from now on:
\begin{equation}\label{eq:N}
O\cap\Ehor^-(p)\ne\emptyset\qquad\text{for every }p\in W .
\end{equation}

\subsection{The equations for the difference of the amplitudes}

\begin{lemma}\label{lem:potfront}
Let $V\subset M$ be open, $\varphi\in C^\infty(V)$ eikonal for $g$, $Z=Z_{g,\varphi}$, $\cJ$ an open interval with
$\varphi(V)\subset\cJ$, and let $u,u'\in C^\infty(\cJ\times V)$ be such that, for all $s\in\cJ$,
\[
P\bigl(u_sH(\varphi-s)\bigr)=0,\qquad P'\bigl(u'_sH(\varphi-s)\bigr)=0\quad\text{in }\D'(V),\qquad
u_s=u'_s\ \text{ on }\{\varphi=s\}.
\]
Let $w_s=u_s-u'_s$ and $\omega_s=\partial_sw_s$. Then, for all $s\in\cJ$,
\begin{itemize}
\item[\textup{(a)}] $P\omega_s=-(q-q')\,\partial_su'_s$ on $\{\varphi\ge s\}$;
\item[\textup{(b)}] $2Z\omega_s+(\Box_g\varphi)\,\omega_s=(q-q')\,u'_s$ on $\{\varphi=s\}$.
\end{itemize}
\end{lemma}
\begin{proof}
Write $\Gamma_s=\{\varphi=s\}$. By Lemma~\ref{lem:transport}(a), $Pu_s=0$ and $P'u'_s=0$ on $\{\varphi\ge s\}$; hence
$Pw_s=-(P'+(q-q'))u'_s=-(q-q')u'_s$ on $\{\varphi\ge s\}$. Since $w_s=0$ on $\Gamma_s$ and $Z$ is tangent to $\Gamma_s$
(because $Z\varphi=0$), also $Zw_s=0$ on $\Gamma_s$. By \eqref{eq:calcH},
\begin{equation}\label{eq:pot1}
P\bigl(w_sH(\varphi-s)\bigr)=H(\varphi-s)\,Pw_s+(2Zw_s+w_s\Box_g\varphi)\,\delta(\varphi-s)=-(q-q')\,u'_s\,H(\varphi-s)
\quad\text{in }\D'(V).
\end{equation}
We differentiate \eqref{eq:pot1} with respect to $s$. Let $\chi\in C_c^\infty(V)$. For a function $f\in C^\infty(\cJ\times V)$,
$f_s=f(s,\cdot)$, we have
$\langle f_sH(\varphi-s),\chi\rangle=\int_s^\infty\bigl(\int_{\Gamma_r}f_s\chi\,d\mu_r\bigr)dr$, and this is a $C^1$ function of
$s$ with derivative
\[
\frac{d}{ds}\langle f_sH(\varphi-s),\chi\rangle=\langle(\partial_sf_s)H(\varphi-s),\chi\rangle-\int_{\Gamma_s}f_s\chi\,d\mu_s ,
\]
because $I(s,r)=\int_{\Gamma_r}f_s\chi\,d\mu_r$ and $\partial_sI$ are continuous in $(s,r)$: $f\chi$ is smooth in $(s,x)$ with
support in $\cJ\times\supp\chi$, and with a partition of unity and flow boxes of a vector field $N$ with $N\varphi=1$, $I(s,r)$
becomes an integral of a jointly smooth compactly supported function over a fixed slice. For $f=w$ the last term vanishes, and
for $f=(q-q')u'$ it equals $\langle(q-q')u'_s\delta(\varphi-s),\chi\rangle$. Since $P$ is formally self-adjoint,
\eqref{eq:pot1} says $\langle w_sH(\varphi-s),P\chi\rangle=-\langle(q-q')u'_sH(\varphi-s),\chi\rangle$ for all $s$;
differentiating in $s$ we obtain
\[
P\bigl(\omega_sH(\varphi-s)\bigr)=-(q-q')\,(\partial_su'_s)\,H(\varphi-s)+(q-q')\,u'_s\,\delta(\varphi-s)\quad\text{in }\D'(V).
\]
By \eqref{eq:calcH} the left-hand side equals $H(\varphi-s)P\omega_s+(2Z\omega_s+\omega_s\Box_g\varphi)\delta(\varphi-s)$.
Comparing the locally bounded functions and the smooth densities on $\Gamma_s$ on both sides, as in the proof of
Lemma~\ref{lem:transport}, gives \textup{(a)} on $\{\varphi>s\}$, hence on $\{\varphi\ge s\}$ by continuity, and
\textup{(b)}.
\end{proof}

\subsection{The continuity argument}
Let $\psi$ be a Cauchy temporal function of $(M,g)$ \textup{(F6)}, $A_\tau=\{\psi>\tau\}$, $\Sigma_\tau=\{\psi=\tau\}$, and
consider the statement
\begin{itemize}
\item[$\mathsf Q(\tau)$:] $q=q'$ on $A_\tau$.
\end{itemize}
$\mathsf Q(\tau)$ holds for $\tau\ge\max_W\psi$, and if it holds for all $\tau>\tau_\bullet$ it holds for $\tau_\bullet$. As
in Section~\ref{ssec:proofmain}, Step~C, it therefore suffices to show: \emph{if $\mathsf Q(\tau)$ holds, then
$\mathsf Q(\tau-\delta)$ holds for some $\delta>0$.} Assume $\mathsf Q(\tau)$. If $\Sigma_\tau\cap W=\emptyset$, then
$W\cap\{\tau-\delta\le\psi\le\tau\}=\emptyset$ for small $\delta>0$ and $\mathsf Q(\tau-\delta)$ holds. Assume
$\Sigma_\tau\cap W\ne\emptyset$ and fix $q_0\in\Sigma_\tau\cap W$.

\emph{Step 1 (the waves).} By \eqref{eq:N} and Lemma~\ref{lem:exist} (for $\sg=g$, the open set $O$ and $p_0=q_0$) there are
$b>1$, $t_1\in(0,1)$ and a null geodesic $\sigma\colon[0,b]\to M$ with $\sigma(1)=q_0$, $\sigma(b)\notin I^+(\sigma(0))$ and
$\sigma([0,t_1])\subset O$. Let $\mu$ be a timelike curve through $\sigma(0)$, choose $0<t'_1<t_*<t_1$ and $t_2\in(1,b)$, and
let $\eta$, $\cT$, $\varphi$ be given by Lemma~\ref{lem:emission} for $\sigma$, $\mu$ and $[t'_1,t_2]$. Apply
Lemma~\ref{lem:onesided} with $\cN_*=O$ to the operators $P$ and $P'$. Since $\theta$, $V'$ and $b_0$ do not depend on the
potential, we obtain $\theta\in C_c^\infty(O)$, an open neighbourhood $V'\subset\cT$ of $q_0$ with $V'\cap\supp\theta=\emptyset$,
a function $b_0>0$ on $V'$, and $u,u'\in C^\infty((-\eta,\eta)\times V')$ such that, with
$F_s=\theta\,\delta(\varphi-s)\in\E'(O)$,
\[
U_s:=G^\ret_PF_s=u_sH(\varphi-s),\qquad U'_s:=G^\ret_{P'}F_s=u'_sH(\varphi-s)\quad\text{on }V',
\]
and $u_s=u'_s=b_0$ on $\{\varphi=s\}\cap V'$.
As $F_s=0$ on $V'$, the hypotheses of Lemma~\ref{lem:potfront} hold on $V=V'$ with $\cJ=(-\eta,\eta)$.

\emph{Step 2 (the waves coincide above $\Sigma_\tau$).} Let $z=U_s-U'_s\in\D'(M)$. Then
$Pz=F_s-P'U'_s-(q-q')U'_s=-(q-q')U'_s$, which vanishes on $A_\tau$ by $\mathsf Q(\tau)$, and $z=0$ on $O$ by
\eqref{eq:potdata}. Let $\vartheta\in C_c^\infty(A_\tau)$ and $\chi=G^\ret_P\vartheta$. Then
$\supp\chi\subset J^+(\supp\vartheta)\subset A_\tau$, and $J^+(\supp\vartheta)\cap W$ is a compact subset of $A_\tau$
\textup{(F4)}. Choose $\zeta\in C_c^\infty(A_\tau)$ with $\zeta=1$ near this set. Then $(1-\zeta)\chi$ vanishes on a
neighbourhood of $W\cap A_\tau\supset\supp z\cap A_\tau$, so the compactly supported function
$\vartheta-P(\zeta\chi)=P((1-\zeta)\chi)$ vanishes near $\supp z$, and
$\langle z,\vartheta\rangle=\langle z,P(\zeta\chi)\rangle=\langle Pz,\zeta\chi\rangle=0$. Hence $z=0$ on $A_\tau$, that is,
\begin{equation}\label{eq:potw0}
w_s:=u_s-u'_s=0\quad\text{on }V'\cap A_\tau\cap\{\varphi>s\},\qquad |s|<\eta .
\end{equation}

\emph{Step 3 (Cauchy data of $\omega_s=\partial_sw_s$).} The set of all $(s,x)\in(-\eta,\eta)\times(V'\cap A_\tau)$ with
$\varphi(x)>s$ is open, and $w$ vanishes on it by \eqref{eq:potw0}. Hence $\omega$ and its first derivatives vanish on the
closure of this set in $(-\eta,\eta)\times V'$. This closure contains every $(s,x)$ with $x\in\Sigma_\tau\cap V'$ and
$\varphi(x)\ge s$, because $d\psi$ and $d\varphi$ are linearly independent ($d\psi$ is timelike and $d\varphi$ is null). Thus
\begin{equation}\label{eq:potcauchy}
\omega_s=0\ \text{ and }\ d\omega_s=0\quad\text{on }\Sigma_\tau\cap V'\cap\{\varphi\ge s\},\qquad |s|<\eta .
\end{equation}

\emph{Step 4 (the estimate on a lens).} As in Step~0 of the proof of Proposition~\ref{prop:local}, choose coordinates
$y=(y^0,y')$ on a neighbourhood $V_2\subset V'$ of $q_0$ with $y(q_0)=0$, $y^0=\psi-\tau$, and $\mu_0>0$ such that
$\tilde\psi=y^0-\mu_0|y'|^2$ is temporal on $V_2$, and let, for small $r>0$,
\[
L=\{y\in V_2:\ y^0\le0,\ \tilde\psi\ge-\mu_0r^2\},
\]
a compact subset of $V_2$ such that $L\cup\{y^0\ge0\}$ contains a neighbourhood of $q_0$. Let
$[s_-,s_+]=\varphi(L)\subset(-\eta,\eta)$ and write $\Gamma_s=\{\varphi=s\}$. In the following $C$ denotes constants
independent of $\sigma\ge1$ and of $s\in[s_-,s_+]$. By \eqref{eq:potcauchy}, the inequality \eqref{eq:energy} of
Lemma~\ref{lem:energy} (on $V_2$, with $\psi$, $\tilde\psi$, $\varphi$, $\tau$, $c=-\mu_0r^2$) applies to $\omega_s$:
\[
\sigma\int_{\Gamma_s\cap L}e^{2\sigma\psi}\bigl(|Z\omega_s|^2+\sigma^2\omega_s^2\bigr)d\mu_s
+\sigma^4\int_{L\cap\{\varphi>s\}}e^{2\sigma\psi}\omega_s^2\,dV_g\le C\int_{L\cap\{\varphi>s\}}e^{2\sigma\psi}|\Box_g\omega_s|^2dV_g .
\]
By Lemma~\ref{lem:potfront}(a), $\Box_g\omega_s=-q\,\omega_s-(q-q')\partial_su'_s$ on $\{\varphi\ge s\}$, hence
$|\Box_g\omega_s|^2\le C(\omega_s^2+|q-q'|^2)$ on $L\cap\{\varphi\ge s\}$. For $\sigma$ large the term with $\omega_s^2$ is
absorbed by the left-hand side, and we get
\[
\sigma\int_{\Gamma_s\cap L}e^{2\sigma\psi}\bigl(|Z\omega_s|^2+\omega_s^2\bigr)d\mu_s\le C\int_Le^{2\sigma\psi}|q-q'|^2dV_g .
\]
By Lemma~\ref{lem:potfront}(b) and $u'_s=b_0\ge\min_Lb_0>0$ on $\Gamma_s\cap L$, we have
$|q-q'|^2\le C(|Z\omega_s|^2+\omega_s^2)$ on $\Gamma_s\cap L$. Therefore
\[
\sigma\int_{\Gamma_s\cap L}e^{2\sigma\psi}|q-q'|^2d\mu_s\le C\int_Le^{2\sigma\psi}|q-q'|^2dV_g ,\qquad s\in[s_-,s_+].
\]
Integrating over $s\in[s_-,s_+]$ and using $\int_LF\,dV_g=\int_{s_-}^{s_+}\bigl(\int_{\Gamma_s\cap L}F\,d\mu_s\bigr)ds$ we obtain
$\sigma\int_Le^{2\sigma\psi}|q-q'|^2dV_g\le C(s_+-s_-)\int_Le^{2\sigma\psi}|q-q'|^2dV_g$. For $\sigma$ large this gives
$q=q'$ on $L$.

\emph{Step 5 (conclusion).} Let $\cN(q_0)$ be the interior of $L\cup(V_2\cap\{\psi\ge\tau\})$; it is an open neighbourhood
of $q_0$, and $q=q'$ on $\cN(q_0)$ by Step~4 and $\mathsf Q(\tau)$. Finitely many of the sets $\cN(q_0)$,
$q_0\in\Sigma_\tau\cap W$, cover the compact set $\Sigma_\tau\cap W$. Since the compact sets
$W\cap\{\tau-\delta\le\psi\le\tau\}$ decrease to $W\cap\Sigma_\tau$ as $\delta\downarrow0$, there is $\delta>0$ such that
$W\cap\{\tau-\delta\le\psi\le\tau\}$ is contained in the union of these finitely many sets. As $q=q'$ on $O$,
$\mathsf Q(\tau-\delta)$ holds.

Hence $\mathsf Q(\tau)$ holds for all $\tau$, that is, $q=q'$ on $M$. Together with Lemma~\ref{lem:N} this proves
Theorem~\ref{thm:pot}. \qed

\begin{remark}\label{rem:potremarks}
Steps~1--4 show the following local statement: if $\mathsf Q(\tau)$ holds and $q_0\in\Sigma_\tau\cap W$ satisfies
$O\cap\Ehor^-(q_0)\ne\emptyset$, then $q=q'$ in a neighbourhood of $q_0$. Condition \textup{(N)} is used only to reach every
point of $W$.
\end{remark}

\section{Examples for the condition on $W$ and the hypotheses  \textup{(E)}, \textup{(H)} and \textup{(N)}}\label{sec:remarks}\label{ssec:examplesH}

In the following, we give several examples of spacetimes that illustrate the hypotheses \textup{(E)}, \textup{(H)} and \textup{(N)} and show that the compactness assumption on $W$ cannot be removed.

\begin{example}[A counterexample with non-compact $W$]\label{ex:invisible-pocket} 
Next, we construct  a counterexample   when $W$ is a non-compact subset of the spacetime.
As inverse problems where the metric is unknown  in a cylindrical subset have been extensively studied under various assumptions,  see e.g. \cite{AFO22} and references therein, we consider the 
case when $W$ is a cylindrical subset of the spacetime $\R^{1+3}$ with the Minkowski metric tensor that 
is perturbed in $W$.

Let $M=\R^{1+3}$, $W=\R\times\overline{B_1}$, where $B_R\subset \R^3$ is a ball centered at zero of radius $R>0$. Moreover, let $O=M\setminus W$ and $U=\R\times B_{1/4}$.
Choose $a\in C^\infty([0,\infty);[0,2])$ with $a=0$ on $[0,1/4]\cup[3/4,\infty)$
and $a=2$ on $[3/8,5/8]$.
Put $v(x)=-a(|x|)x/|x|$ for $x\ne0$, $v(0)=0$, and, for a real $\phi\in C_c^\infty(U)$ to be chosen below, set
\[
g=-dt^2+\sum_{j=1}^3(dx^j-v^j(x)\,dt)^2,\qquad g'=e^{2\phi}g.
\]
These metrics are smooth and Lorentzian, and both equal to the Minkowski metric $\gM$ for $|x|\ge3/4$.
Time-orient them by $\partial_t+v\cdot\partial_x$.
Since $g^{-1}(dt,dt)=-1$, every future causal curve $\gamma(t)$ can be parametrized as $(t,x(t))$, and $g(\dot{\gamma}, \dot{\gamma}) \leq 0$ gives 
\[
|\dot x-v(x)|\le1,\qquad |\dot x|\le3,
\]
where $\dot x(t)=\frac d{dt}x(t)$.
A finite endpoint of its $t$-range would therefore give a spacetime endpoint and allow extension.
Thus every slice $t=\mathrm{constant}$ is a Cauchy surface, and both metrics are globally hyperbolic.  Moreover, their causal cones coincide.
On $3/8\le r=|x|\le5/8$ we have $\dot r\le-a(r)+1=-1$.
No future causal curve can cross the annulus $\{(t,x):\ 3/8\le |x|\le5/8\}$ outward, so
\[
J_g^+(U)\cap O=J_{g'}^+(U)\cap O=\emptyset.
\]

For any $u\in C^\infty(M)$, the function $F=(\Box_g-\Box_{g'})u$ has compact support contained in $\supp\phi\subset U$.
By \textup{(F7)}, $u'=u+G_{g'}^\ret F$ satisfies $\Box_{g'}u'=\Box_g u$ and $u'=u$ on $O$.
Applying this to solutions near $W$, and then interchanging the metrics, gives $C_{g'}(O)=C_g(O)$ directly.
For $u=G_g^\ret f$ with $f\in C_c^\infty(O)$, we also have $\supp F\subset J_g^+(\supp f)$.
As the causal cones for $g$ and $g'$ are the same, 
the uniqueness of the Cauchy problem for the wave equation gives
\[
\Lret_{g'}f=\Lret_gf\qquad(f\in C_c^\infty(O)).
\]

Finally, $C_0:=\sup_M|\operatorname{Scal}(g)|<\infty$, since $g$ is stationary and Minkowskian outside a spatially compact set.
Choose $\chi\in C_c^\infty(U)$ equal to $1$ near $p=(0,0)$ and take $\phi(t,x)=At^2\chi(t,x)$ with $12A>C_0$.
Since $g=\gM$ near $p$ and $\phi(p)=d\phi(p)=0$, the conformal scalar-curvature formula
\cite[Appendix~D]{Wald} gives
\[
\operatorname{Scal}(g')(p)=6\Box_g\phi(p)=12A>C_0.
\]
Thus $g$ and $g'$ are not isometric, even without requiring the isometry to fix $O$.
The exterior satisfies \textup{(E)} by vertical timelike rays, but $W$ is noncompact and the pocket $U$ cannot send signals to $O$. Other, related examples with non-compact unknown sets $W$ are discussed in \cite{OS26}.
\end{example}

\begin{example}[Conformal invariance in spacetime dimension two]\label{ex: 2D}
Let $M=\R^{1+1}$, $g=\gM$ be the Minkowski metric, $W=\{(t,x):|t|+|x|\le1\}$ and $O=M\setminus W$.
Choose $0\ne\phi\in C_c^\infty(\inte W;\R)$ and set $g'=e^{2\phi}g$, with future direction $\partial_t$.
The causal structure is Minkowskian, so both metrics are globally hyperbolic and
$M=I^+(O)\cap I^-(O)$.
Every exterior point admits a future-inextendible timelike ray in $O$ with outward speed sufficiently close to one;
thus \textup{(E)} and \textup{(H)} hold.
In dimension two,
\[
\Box_{g'}=e^{-2\phi}\Box_g,\qquad
G_{g'}^\ret f=G_g^\ret f\quad(f\in C_c^\infty(O)).
\]
The first identity gives $C_{g'}(O)=C_g(O)$; the second follows from $e^{2\phi}f=f$ and the uniqueness of the Cauchy problem for the wave equation.
However, $\operatorname{Scal}(g')=2e^{-2\phi}\Box_g\phi$ is not identically zero.
Thus $g'$ is not isometric to the flat metric $g$.
\end{example}

\begin{example}[\textup{(H)} holds, \textup{(E)} fails]\label{ex:ball}
Let $M=\R^{1+n}$ with the Minkowski metric and let $W=\{(t,x):t^2+|x|^2\le1\}$. The point $p=(t_0,0)$ with
$-\sqrt2<t_0<-1$ belongs to $S_+$: at the time $t=-1/\sqrt2$ every timelike curve starting at $p$ is at a point $(t,x)$ with
$|x|<t-t_0<1/\sqrt2=\sqrt{1-t^2}$, which lies in $W$. Thus \textup{(E)} fails, while \textup{(H)} holds by
Section~\ref{ssec:proofMink}. More generally \textup{(E)} fails whenever $W$ has a cavity, that is, a relatively compact
connected component of $M\setminus W$.
\end{example}

\begin{example}[Compact Cauchy hypersurfaces; \textup{(H)} holds]\label{ex:sphere}
Let $M=\R\times S^n$ with $g=-dt^2+g_{S^n}$, let $D\subset S^n$ be a closed geodesic ball of radius $\rho<\pi$ and
$W=[-1,1]\times D$. A point $(t,x)\in O$ with $x\notin D$ or $t>1$ belongs to $O_+$ (use the curve $s\mapsto(t+s,x)$). A
point $(t,x)$ with $x\in D$ and $t<-1-\rho$ belongs to $O_+$: move radially away from the centre of $D$ with a constant
speed smaller than $1$ until a point outside $D$ is reached, and then stay at this point of $S^n$; since the distance to
$\partial D$ is at most $\rho<-1-t$, the speed can be chosen so that this happens before the time $-1$. Hence
$S_+\subset[-1-\rho,-1]\times D$ is relatively compact, and \textup{(H)} holds.
\end{example}

\begin{example}[\textup{(H)} fails because $W$ contains a Cauchy hypersurface]\label{ex:cauchy}
Let $M=\R\times S^n$ with $g=-dt^2+g_{S^n}$ and $W=[-T,T]\times S^n$. Then $O_+=\{t>T\}$ and $O_-=\{t<-T\}$, so that
$S_+=\{t<-T\}$ and $S_-=\{t>T\}$ are not relatively compact and \textup{(H)} fails. The null geodesics through a point
$p=(0,x)$ are $s\mapsto(\pm s,\gamma(s))$ with unit speed geodesics $\gamma$ of $S^n$ starting at $x$; they all meet again at
the antipodal point at $s=\pi$, and $\Ehor^\pm(p)=\{(\pm s,y):d(x,y)=s,\ 0\le s\le\pi\}$; similarly for
$p=(t_p,x)$. Thus $\Ehor^-(p)$ meets $O$ if and only if $t_p-\pi<-T$, and $\Ehor^+(p)$ meets $O$ if and only if
$t_p+\pi>T$. Hence condition \textup{(N)} holds if and only if $T<\pi/2$. For $T<\pi/2$ Theorem~\ref{thm:pot} applies and
Theorem~\ref{thm:main} does not; for $T\ge\pi/2$ neither applies.
\end{example}

\begin{example}[\textup{(H)} fails although the Cauchy hypersurfaces are not compact]\label{ex:slab}
Let $M=(0,3)\times\R^n$ with the Minkowski metric; $(M,g)$ is globally hyperbolic with Cauchy hypersurfaces $\{t=c\}$. Let
$W=[1,2]\times\overline{B_4}$, where $B_4\subset\R^n$ is the ball of radius $4$. Every point $(t,x)$ with $0<t<1$ and
$|x|\le3+t$ belongs to $S_+$, since a timelike curve starting there is at the time $1$ at a point with $|x|<4$; and every
point $(t,x)$ with $2<t<3$ and $|x|\le6-t$ belongs to $S_-$. These sets are not relatively compact in $M$. Hence
\textup{(H)} fails, while \textup{(N)} holds by Lemma~\ref{lem:N}. As the sets $S_\pm$ depend only on the conformal class of
the metric, the same holds for the metrics $a(t)^2(-dt^2+|dx|^2)$ on $M$, with $a>0$ smooth.
\end{example}

\begin{example}[Condition \textup{(N)} cannot be dropped in Theorem~\ref{thm:pot}]\label{ex:nonunique}
Let $M=\R\times S^3$ with $g=-dt^2+g_{S^3}$, where $S^3\subset\R^4$ is the unit sphere, let $T>\pi/2$,
$W=[-T,T]\times S^3$ and $O=\{|t|>T\}$; by Example~\ref{ex:cauchy}, \textup{(N)} fails. Choose $t_0<t_1$ with
$-T<t_0$ and $t_1<T-\pi$, a real-valued $\mathsf q\in C_c^\infty((t_0,t_1)\times S^3)$, $\mathsf q\not\equiv0$, and put
\[
q=1+\mathsf q,\qquad q'=1+\mathsf q',\qquad \mathsf q'(t,x)=\mathsf q(t-\pi,-x).
\]
Then $q=q'=1$ on $O$, $q\ne q'$ (if $\mathsf q=\mathsf q'$, then $\mathsf q(t,x)=\mathsf q(t-2\pi,x)$ for all $(t,x)$, which is impossible for a
nonzero function with compact support), and
\[
C_{g,q}(O)=C_{g,q'}(O).
\]
Thus the conclusion of Theorem~\ref{thm:pot} fails for every $T>\pi/2$, while it holds for $T<\pi/2$, where \textup{(N)}
holds.

\emph{Proof.} Let $P_1=\Box_g+1=\partial_t^2-\Delta_{S^3}+1$, $P=\Box_g+q$ and $P'=\Box_g+q'$. The eigenvalues of
$-\Delta_{S^3}$ are $k(k+2)$, $k=0,1,2,\dots$, and the eigenfunctions $Y$ with eigenvalue $k(k+2)$ are the restrictions of
homogeneous harmonic polynomials of degree $k$, so that $Y(-x)=(-1)^kY(x)$. If $u\in C^\infty(M)$ solves $P_1u=0$, the
coefficient $c(t)$ of $u(t,\cdot)$ with respect to such an eigenfunction solves $c''+(k+1)^2c=0$, hence
$c(t+\pi)=(-1)^{k+1}c(t)$. Therefore all coefficients of the function $u(t+\pi,-x)+u(t,x)$ vanish:
\begin{equation}\label{eq:antipodal}
u(t+\pi,-x)=-u(t,x)\qquad\text{for every }u\in C^\infty(M)\text{ with }P_1u=0 .
\end{equation}
For a function $u$ on an open set of $M$ let $(\mathsf R u)(t,x)=-u(t-\pi,-x)$. Since $(t,x)\mapsto(t-\pi,-x)$ is an isometry of
$(M,g)$, we have $P'\mathsf R u=\mathsf R(Pu)$, and $\mathsf R u=u$ if $P_1u=0$ on $M$, by \eqref{eq:antipodal}.

By Proposition~\ref{prop:data} it suffices to show $\Lret_P=\Lret_{P'}$. Let $f\in C_c^\infty(O)$, $f=f_-+f_+$ with
$\supp f_-\subset\{t<-T\}$ and $\supp f_+\subset\{t>T\}$. The function $G^\ret_{P_1}f_+$ is supported in $\{t>T\}$, where
$P=P'=P_1$; hence $G^\ret_Pf_+=G^\ret_{P'}f_+=G^\ret_{P_1}f_+$. Let $u=G^\ret_Pf_-$ and $u_1=G^\ret_{P_1}f_-$. Then $u=u_1$ on
$\{t<t_0\}$, where $P=P_1$. Let $u_-$ and $u_+$ be the solutions of $P_1u_\pm=0$ on $M$ with $u_-=u_1$ on $\{t>-T\}$ and
$u_+=u$ on $\{t>t_1\}$ (on these sets $P_1u_1=0$ and $P_1u=0$, respectively). Define
\[
u'=u_1\ \text{ on }\{t<t_0+\pi\},\qquad u'=\mathsf R u\ \text{ on }\{t>-T+\pi\}.
\]
On the overlap $\{-T+\pi<t<t_0+\pi\}$ both definitions give $u_-$: indeed $u_1=u_-$ there, and
$(\mathsf R u)(t,x)=-u(t-\pi,-x)=-u_-(t-\pi,-x)=u_-(t,x)$, because $u=u_1=u_-$ on $\{-T<t<t_0\}$. We have $P'u'=P_1u_1=f_-$ on
$\{t<t_0+\pi\}$, since $\mathsf q'=0$ there, and $P'u'=\mathsf R(Pu)=0=f_-$ on $\{t>-T+\pi\}$. As $u'$ vanishes for $t\ll0$,
$u'=G^\ret_{P'}f_-$. Finally $u'=u_1=u$ on $\{t<-T\}$, and for $t>T$, where $t-\pi>t_1$, we get
$u'(t,x)=-u_+(t-\pi,-x)=u_+(t,x)=u(t,x)$. Hence $\Lret_{P'}f=\Lret_Pf$. \qed
\end{example}

\begin{example}[Inextendibility refers to $M$; first arrivals on the Einstein cylinder]\label{ex:ambient}
Let $M=\R\times S^n$, $n\ge1$, with $g=-dt^2+g_{S^n}$, and recall that $(t_1,x_1)\le(t_2,x_2)$ if and only if
$d_{S^n}(x_1,x_2)\le t_2-t_1$, and $(t_1,x_1)\ll(t_2,x_2)$ if and only if $d_{S^n}(x_1,x_2)<t_2-t_1$.

\textup{(a)} Let $W=[-\pi,0]\times S^n$, which is the set of Example~\ref{ex:cauchy} with $T=\pi/2$, translated in time. Then
$S_+=\{t<-\pi\}$, $S_-=\{t>0\}$, and \textup{(H)} fails. Every point $(t,x)$ with $t<-\pi$ is the initial point of the
timelike curve $s\mapsto(t+s,x)$, $0\le s<-\pi-t$, which lies in $O$ and cannot be continued within $O$; but it converges to
the point $(-\pi,x)\in W$ and is not future-inextendible in the sense of Definition~\ref{def:shadow}. If inextendibility
were understood within $O$, hypothesis \textup{(E)} would hold in this example, while the conclusion of
Lemma~\ref{lem:reach}(a) fails: for $p=(0,N)$, $N\in S^n$,
\[
\Ehor^-(p)=\{(-s,x):0\le s\le\pi,\ d_{S^n}(x,N)=s\}\subset W,
\]
because $d_{S^n}\le\pi$. The past-directed null geodesics from $p$ meet again at the point $(-\pi,-N)$ of $W$ and
enter $I^-(p)$ afterwards. The proof of Lemma~\ref{lem:reach}(a) uses the inextendibility in $M$ through \textup{(F1)}.

\textup{(b)} The same space-time illustrates why Lemma~\ref{lem:exist} moves the initial point. Let $\gamma(r)=(t_0+r,x(r))$ be
a null geodesic, where $x$ is a unit speed geodesic of $S^n$. The point $\gamma(r)$ belongs to
$\Ehor^+(\gamma(0))$ for $0\le r\le\pi$ and to $I^+(\gamma(0))$ for $r>\pi$. If $p_0=\gamma(\pi)$, then
$\gamma(0)\in\Ehor^-(p_0)$, but no extension of $\gamma$ beyond $p_0$ is a first arrival from $\gamma(0)$, and the
first-arrival condition \eqref{eq:firstarr} cannot be satisfied with $\sigma(0)=\gamma(0)$ and $b>1$. For $0<a<\pi$ and
$0<\epsilon\le a$, however, $\gamma(\pi+\epsilon)\in\Ehor^+(\gamma(a))$: starting from the later point $\gamma(a)$, the
geodesic is a first arrival up to a point beyond $p_0$. This is the geodesic $\sigma$ of Lemma~\ref{lem:exist}, with
$\sigma(0)=\gamma(a)$, $\sigma(1)=p_0$ and $\sigma(b)=\gamma(\pi+\epsilon)$ (for instance with $W$ as in \textup{(a)},
$-2\pi\le t_0<-\pi$ and $a<-\pi-t_0$, so that $p_0\in W$ and $\gamma([0,a])\subset O$).
\end{example}

\begin{remark}[A gauge for the joint problem of metric and potential]\label{rem:gauge}
Let $n\ge2$, let $M$, $W$, $O$ be as in \textup{(S)}, let $g$ be a globally hyperbolic metric on $M$ and
$q\in C^\infty(M)$ real-valued. Let $\Omega\in C^\infty(M)$ be positive with $\Omega=1$ on $O$, and put
\begin{equation}\label{eq:gauge}
h=\Omega^{\frac4{n-1}}g,\qquad q_h=\Omega^{-\frac4{n-1}}\bigl(q+\Omega^{-1}\,\Box_g\Omega\bigr).
\end{equation}
Then
\begin{equation}\label{eq:gaugeid}
(\Box_h+q_h)(\Omega^{-1}u)=\Omega^{-\frac{n+3}{n-1}}\,(\Box_g+q)u\qquad\text{for all }u\in C^\infty(M).
\end{equation}
Indeed, for $h=e^{2\omega}g$ in dimension $1+n$ one has $\Box_hv=e^{-2\omega}\bigl(\Box_gv-(n-1)g(d\omega,dv)\bigr)$ (this is
the formula used in Step~5 of the proof of Proposition~\ref{prop:local}, with $c=e^{2\omega}$); here
$e^{\omega}=\Omega^{2/(n-1)}$, so that $(n-1)\,d\omega=2\Omega^{-1}d\Omega$. By the product rule
$\Box_g(fv)=f\,\Box_gv+v\,\Box_gf-2g(df,dv)$ and by $\Box_g(\Omega^{-1})=-\Omega^{-2}\Box_g\Omega-2\Omega^{-3}g(d\Omega,d\Omega)$,
\[
\Box_g(\Omega^{-1}u)-2\Omega^{-1}g\bigl(d\Omega,d(\Omega^{-1}u)\bigr)=\Omega^{-1}\Box_gu-\Omega^{-2}(\Box_g\Omega)\,u ,
\]
and multiplication by $e^{-2\omega}=\Omega^{-4/(n-1)}$ gives
$\Box_h(\Omega^{-1}u)=\Omega^{-\frac{n+3}{n-1}}\bigl(\Box_gu-\Omega^{-1}(\Box_g\Omega)u\bigr)$, which is \eqref{eq:gaugeid}.
For $q_h=0$ this is the gauge transformation by which the determination of a conformal factor is reduced to that of a
potential; it is used in this way in \cite[Remark~1.8]{FO26}, where it is attributed to \cite[Section~1]{AFO22}.

Consequences. \textup{(1)} The metric $h$ has the same causal structure as $g$, so it is globally hyperbolic, and
$h=g$, $q_h=q$ on $O$. By \eqref{eq:gaugeid}, $u\mapsto\Omega^{-1}u$ maps the solutions of $(\Box_g+q)u=0$ near $W$ onto
the solutions of $(\Box_h+q_h)v=0$ near $W$ without changing them on $O$. Hence
\[
C_{h,q_h}(O)=C_{g,q}(O).
\]
\textup{(2)} If $q=0$ and $\Omega\not\equiv1$, there is no diffeomorphism $\Psi$ of $M$ with $\Psi=\id$ on $O$,
$\Psi^*h=g$ and $q_h\circ\Psi=q$: the last condition would give $q_h=0$, that is, $\Box_g\Omega=0$, and $\Omega-1$ has
compact support, so that $\Omega=1$ by \textup{(F7)}. Thus $(g,0)$ and $(h,q_h)$ have the same exterior data and are not
related by a diffeomorphism fixing $O$. \textup{(3)} For $q=q_h=0$ the same argument shows that the transformation
\eqref{eq:gauge} is the identity, in accordance with Theorem~\ref{thm:main}; and in Theorem~\ref{thm:pot}, where the metric is
fixed, $h=g$ forces $\Omega=1$. \textup{(4)} For $q=\frac{n-1}{4n}R_g$ the transformation law of the scalar curvature under
conformal changes of the metric \cite[Appendix~D]{Wald} gives $q_h=\frac{n-1}{4n}R_h$: the exterior data of the conformal
wave operator are the same for all metrics $\Omega^{4/(n-1)}g$ with $\Omega=1$ on $O$, and at most the conformal class
of the metric can be determined from them.
\end{remark}


\begin{lemma}[\textup{(H)} holds for suitable exteriors] \label{lem:product}
Let $n\ge1$, $M=\R^{1+n}$ with coordinates $(t,x)$, $W\subset M$ compact and $O=M\setminus W$. Let $\sg$ be a
time-oriented Lorentzian metric on $M$ such that
\[
\sg=-dt^2+g_0(t,x)\quad\text{on }O,\qquad g_0(t,x)=\sum_{j,k=1}^ng_{0,jk}(t,x)\,dx^j\,dx^k,
\]
where the $g_{0,jk}$ are smooth functions on $O$ and the matrices $(g_{0,jk}(t,x))$ are positive definite, and such that
$\partial_t$ is future-directed on $O$. Let $T_0,R_0>0$ with $W\subset[-T_0,T_0]\times\overline{B_{R_0}}$, let $R_1>R_0$,
and assume that there is a continuous function $A\colon(-\infty,-T_0]\to(0,\infty)$ such that
\begin{gather}
g_0(t,x)(v,v)\le A(t)^2\,|v|^2\qquad\text{for }t\le-T_0,\ |x|\le R_1,\ v\in\R^n,\label{eq:prodbound}\\
\int_{-\infty}^{-T_0}\frac{dt}{A(t)}>R_1 .\label{eq:prodhorizon}
\end{gather}
Then there is $t_*<-T_0$ such that
\[
S_+\subset[t_*,T_0]\times\overline{B_{R_0}} .
\]
In particular $S_+$ is relatively compact in $M$, and hypothesis \textup{(H)} holds. This is the case if
$g_0(t,x)(v,v)\le C|v|^2$ for $t\le-T_0$, $|x|\le R_1$ and $v\in\R^n$, with a constant $C>0$. The same holds with the
time direction reversed: if \eqref{eq:prodbound} holds for $t\ge T_0$, $|x|\le R_1$, with a continuous
$A\colon[T_0,\infty)\to(0,\infty)$ such that $\int_{T_0}^\infty dt/A(t)>R_1$, then
$S_-\subset[-T_0,t^*]\times\overline{B_{R_0}}$ for some $t^*>T_0$.
\end{lemma}

\begin{proof}
\emph{Step 0 (a criterion).} Let $(t,x)\in O$ and let $c(s)=(t+s,y(s))$, $s\in[0,\infty)$, be a continuous, piecewise
smooth curve contained in $O$ such that $g_0(c(s))(\dot y(s),\dot y(s))<1$ for all $s$, with one-sided derivatives at
the break points. Then $\sg(\dot c,\dot c)=-1+g_0(\dot y,\dot y)<0$ and $\sg(\dot c,\partial_t)=-1<0$, so $\dot c$ is
timelike and lies in the same time cone as the future-directed vector $\partial_t$. Moreover the $t$-coordinate of
$c(s)$ tends to $\infty$, so $c(s)$ has no limit in $M$ as $s\to\infty$. Hence $c$ is a future-inextendible timelike
curve in $O$ in the sense of Definition~\ref{def:shadow}, and $(t,x)\in O_+$.

\emph{Step 1 (points outside the cylinder).} Let $(t,x)\in O$ with $|x|>R_0$ or $t>T_0$. The curve $c(s)=(t+s,x)$,
$s\ge0$, does not meet $W\subset[-T_0,T_0]\times\overline{B_{R_0}}$, and $\dot y=0$. By Step~0, $(t,x)\in O_+$.

\emph{Step 2 (a speed profile).} By \eqref{eq:prodhorizon} and monotone convergence there is $t_*<-T_0$ with
$\int_{t_*}^{-T_0}dt/A(t)>R_1$. The function $1/A$ is continuous and positive on $[t_*,-T_0]$, so its lower Darboux
sums converge to its integral: there is a partition $t_*=\tau_0<\tau_1<\dots<\tau_N=-T_0$ such that
\[
\sum_{i=1}^Nm_i\,(\tau_i-\tau_{i-1})>R_1,\qquad m_i=\min_{[\tau_{i-1},\tau_i]}\frac1A .
\]
Choose $\theta\in(0,1)$ such that the left-hand side multiplied by $\theta$ is still larger than $R_1$, and let
$\rho\colon[t_*,-T_0]\to[0,\infty)$ be the continuous function with $\rho(t_*)=0$ which is affine with slope $\theta m_i$
on $[\tau_{i-1},\tau_i]$, $i=1,\dots,N$. Then $\rho$ is nondecreasing, $\rho(-T_0)>R_1$, and on each interval
$[\tau_{i-1},\tau_i]$
\begin{equation}\label{eq:prodspeed}
0\le\rho'=\theta m_i\le\frac{\theta}{A}.
\end{equation}

\emph{Step 3 (points below the cylinder).} Let $(t,x)\in M$ with $t<t_*$ and $|x|\le R_0$; then $(t,x)\in O$, since
$t<-T_0$. Let $e=x/|x|$ if $x\ne0$, and let $e$ be any unit vector if $x=0$; then $|x+re|=|x|+r$ for $r\ge0$. The
continuous function $\tau\mapsto|x|+\rho(\tau)$ is at most $R_0<R_1$ at $\tau=t_*$ and larger than $R_1$ at $\tau=-T_0$.
Let $\tau_x\in(t_*,-T_0)$ be the smallest $\tau$ with $|x|+\rho(\tau)=R_1$. Define $c(s)=(t+s,y(s))$, $s\ge0$, by
\[
y(s)=\begin{cases}x,& t+s\le t_*,\\ x+\rho(t+s)\,e,& t_*\le t+s\le\tau_x,\\ x+\rho(\tau_x)\,e,& t+s\ge\tau_x.\end{cases}
\]
This curve is continuous and piecewise smooth. It is contained in $O$: for $t+s\le\tau_x$ its $t$-coordinate is smaller
than $-T_0$, and for $t+s\ge\tau_x$ we have $|y(s)|=|x|+\rho(\tau_x)=R_1>R_0$. On the first and on the last part
$\dot y=0$. On the middle part $t+s\le-T_0$ and $|y(s)|=|x|+\rho(t+s)\le R_1$, so \eqref{eq:prodbound} and
\eqref{eq:prodspeed} give
\[
g_0(c(s))(\dot y,\dot y)=\rho'(t+s)^2\,g_0(c(s))(e,e)\le\frac{\theta^2}{A(t+s)^2}\,A(t+s)^2=\theta^2<1 .
\]
By Step~0, $(t,x)\in O_+$.

\emph{Step 4 (conclusion).} By Steps~1 and~3, every point of $O$ which is not in $[t_*,T_0]\times\overline{B_{R_0}}$
belongs to $O_+$. Hence $S_+=O\setminus O_+\subset[t_*,T_0]\times\overline{B_{R_0}}$, which is compact. If
$g_0(t,x)(v,v)\le C|v|^2$, then \eqref{eq:prodbound} holds with the constant function $A=\sqrt C$, for which the integral
in \eqref{eq:prodhorizon} is infinite.

\emph{Time reversal.} Let $\mathsf R(t,x)=(-t,x)$. On $\mathsf R^{-1}(O)=M\setminus\mathsf R(W)$ the metric
$\mathsf R^*\sg$ equals $-dt^2+g_0(-t,x)$, and we give it the time orientation in which $\partial_t$ is
future-directed there; then $\mathsf R$ is an isometry from $(M,\mathsf R^*\sg)$ onto $(M,\sg)$ which reverses the time
orientation. It maps the future-inextendible timelike curves of $(M,\mathsf R^*\sg)$ contained in $\mathsf R^{-1}(O)$
onto the past-inextendible past-directed timelike curves of $(M,\sg)$ contained in $O$, so that
$S_-=\mathsf R(\tilde S_+)$, where $\tilde S_+$ is the future-trapped part of the exterior of $\mathsf R(W)$ for
$\mathsf R^*\sg$. The assumptions for $t\ge T_0$ are the assumptions \eqref{eq:prodbound}, \eqref{eq:prodhorizon} for
$\mathsf R^*\sg$, $\mathsf R(W)\subset[-T_0,T_0]\times\overline{B_{R_0}}$ and the function $t\mapsto A(-t)$. The first part
gives $\tilde S_+\subset[t_*,T_0]\times\overline{B_{R_0}}$, hence $S_-\subset[-T_0,-t_*]\times\overline{B_{R_0}}$.
\end{proof}

\begin{remark}\label{rem:product}
\textup{(1)} For $g_0=|dx|^2$ and $A=1$, Lemma~\ref{lem:product} contains the verification of \textup{(H)} in
Section~\ref{ssec:proofMink}. Global hyperbolicity is not used in the lemma. In the setting \textup{(S)} the sets $S_\pm$
depend only on the metric and its time orientation on $O$, so it suffices that $g=g'=-dt^2+g_0$ on $O$ with $g_0$ as in
the lemma.

\textup{(2)} Only an upper bound for $g_0$ enters. Condition \eqref{eq:prodhorizon} says that in the metric
$-dt^2+A(t)^2|dx|^2$ light emitted at sufficiently early times travels a Euclidean distance larger than $R_1$ before the
time $-T_0$, that is, that there is no particle horizon of size at most $R_1$ in the past of $W$. Condition \textup{(H)} can fail without such an upper bound (Example~\ref{ex:horizon}).
\end{remark}

\begin{example}[\textup{(H)} can fail if $g_0$ grows in time]\label{ex:horizon}
Let $M=\R^{1+n}$, $n\ge1$, with the metric $\sg=-dt^2+(1+t^2)^2|dx|^2$ on all of $M$, time-oriented so that
$\partial_t$ is future-directed, and let $W=[-1,1]\times\overline{B_3}$. Here $g_0=(1+t^2)^2|dx|^2\ge|dx|^2$. Then
$(M,\sg)$ is globally hyperbolic, its Cauchy hypersurfaces are not compact, and
\[
(-\infty,-1)\times\overline{B_2}\subset S_+,\qquad(1,\infty)\times\overline{B_2}\subset S_- .
\]
Thus \textup{(H)} fails, while \textup{(N)} holds by Lemma~\ref{lem:N}. This is consistent with
Lemma~\ref{lem:product}: any admissible choice there has $R_0\ge3$, $T_0\ge1$ and $A(t)\ge1+t^2$, so that
$\int_{-\infty}^{-T_0}dt/A(t)\le\int_{-\infty}^{-1}dt/(1+t^2)=\pi/4<R_1$, and likewise for $t\ge T_0$.

\emph{Proof.} The map $\Phi(t,x)=(\arctan t,x)$ is a diffeomorphism of $M$ onto $N=(-\pi/2,\pi/2)\times\R^n$. With
$\tau=\arctan t$ we have $d\tau=dt/(1+t^2)$, hence
\[
\sg=(1+t^2)^2\bigl(-d\tau^2+|dx|^2\bigr).
\]
Thus $\Phi$ is a conformal diffeomorphism of $(M,\sg)$ onto the open subset $N$ of Minkowski space with coordinates
$(\tau,x)$, and it preserves the time orientations. Causal and timelike curves depend only on the conformal class and
the time orientation. Since $\tau$ is nondecreasing along causal curves, $N$ is causally convex in Minkowski space;
hence for $p,q\in N$ the causal diamond of $p,q$ in $N$ is the Minkowski diamond, which is compact, and $N$ is strongly
causal as an open subset of Minkowski space. So $N$, and with it $(M,\sg)$, is globally hyperbolic. The function $t$ is
temporal, and the hypersurface $\{t=c\}$ corresponds to $\{\tau=\arctan c\}$: an inextendible timelike curve in $N$ is,
as a function of $\tau$, a curve $x(\tau)$ with $|dx/d\tau|<1$, and if its $\tau$-range had an endpoint
$\tau_1\in(-\pi/2,\pi/2)$, then $x(\tau)$ would converge as $\tau\to\tau_1$ and the curve would have a limit in $N$.
Hence $\{t=c\}$ is a non-compact Cauchy hypersurface.

Let $t_0<-1$ and $|x_0|\le2$; then $(t_0,x_0)\in O$. Let $c$ be a future-inextendible timelike curve starting at
$(t_0,x_0)$. It meets the Cauchy hypersurface $\{t=-1\}$; let $(-1,x_1)$ be its first point there. Before this point, in
the coordinates $(\tau,x)$, $c$ is a future-directed timelike curve of Minkowski space, so $\tau$ increases strictly
along it and, as a function of $\tau$, $|dx/d\tau|<1$. Hence
\[
|x_1-x_0|\le\arctan(-1)-\arctan t_0<-\frac\pi4+\frac\pi2=\frac\pi4,
\]
and $|x_1|<2+\pi/4<3$. Thus $(-1,x_1)\in W$, so every future-inextendible timelike curve from $(t_0,x_0)$ meets $W$, and
$(t_0,x_0)\in S_+$. The metric and $W$ are invariant under $(t,x)\mapsto(-t,x)$, which gives the statement for $S_-$.
In the coordinates $(\tau,x)$ this is a situation of the type of Example~\ref{ex:slab}: the sets $S_\pm$ depend only on
the conformal class, and $(M,\sg)$ is conformal to a slab of Minkowski space. \qed
\end{example}

\medskip

\noindent
{\bf AI statement.} We have used  ChatGPT 6.2 and Claude Fable 5.2. These models were given results  
from our published work, and from unpublished documents on the Lorentzian travel time problem and focusing techniques for linear waves. In discussion with the authors, they were guided to produce a layer stripping type proof 
to recover the metric tensor or the potential from its exterior data set. This resulted in the first draft of this article.  
Sections 1 and 2 include material written by the authors, and all sections have been edited by the authors. 
The AI models have also been used in language processing.
Claude Opus 5.5 was used for the comparator challenge to produce the Lean code that was used for the verification
of Corollary \ref{cor:Mink}. The Lean comparator challenge file has been human curated.

\subsection*{Funding information}
M.L.\ was partially supported by AdG project 101097198 (Inverse-PDE) of the European Research Council.
L.O. was supported by the European Research Council
of the European Union, grant 101086697 (LoCal),
and the Research Council of Finland, grant 347715.
M.S.\ was partially supported by the European Research Council (ERC AdG 101266232, NETCaP). All authors are also supported by the Research Council of Finland, grants
353096 (Centre of Excellence of Inverse Modelling and Imaging)
and 359182, 359208 (Flagship of Advanced Mathematics for Sensing Imaging and Modelling).
Views and opinions expressed are those of the authors only and do not
necessarily reflect those of the European Union or the other funding
organizations.
Neither the European Union nor the granting authority can be held responsible for them.

\end{document}